\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,array,booktabs,enumitem,needspace,xurl}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,patterns}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}

\hypersetup{
  pdftitle={3D Ising Critical Exponents Match Across the Phase Transition, as Widom and Kadanoff Predicted},
  pdfauthor={Dave Goel}
}

\definecolor{greennew}{HTML}{15803D}
\definecolor{greennewfill}{HTML}{BBF7D0}
\definecolor{greenprior}{HTML}{059669}
\definecolor{greenpriorfill}{HTML}{D1FAE5}
\definecolor{grayopen}{HTML}{E2E8F0}
\definecolor{grayedge}{HTML}{64748B}
\definecolor{ink}{HTML}{111827}

\allowdisplaybreaks[2]
\dimen\footins=9.2in
\skip\footins=5pt plus 2pt minus 2pt
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem*{tensiontheorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\providecommand{\Cov}{\operatorname{Cov}}
\providecommand{\Var}{\operatorname{Var}}
\providecommand{\E}{\mathbb{E}}
\providecommand{\Prob}{\mathbb{P}}
\providecommand{\Z}{\mathbb{Z}}
\providecommand{\R}{\mathbb{R}}

\newcommand{\lead}[1]{\smallskip\noindent\textbf{#1}\enspace}
\newcommand{\numberedas}[1]{%
  \renewcommand{\thetheorem}{#1.\arabic{theorem}}%
  \renewcommand{\theequation}{#1.\arabic{equation}}%
  \renewcommand{\thesubsection}{#1.\arabic{subsection}}}

\title[Critical exponents across the 3D Ising transition]{3D Ising Critical Exponents Match Across the Phase Transition, as Widom and Kadanoff Predicted}
\author{Dave Goel}

\begin{document}

\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25373680}{December 18, 2026, 08:45 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/UCFDU.BRJWM}{mathpreprints.org/UCFDU.BRJWM}
\end{center}
\vspace{0.3\baselineskip}

\begin{abstract}
In the 1960s Widom and Kadanoff predicted that a magnet has the same critical exponents just below its critical temperature as just above it, and that two numbers determine all of them. On a logarithmic scale, we prove this for the correlation length and the susceptibility of the nearest-neighbor Ising model on the cubic lattice, and we find the exponent of the specific heat, which is also the same on both sides. We also prove Widom's law for the surface tension between the two ordered phases, which vanishes with twice the exponent of the correlation length. From these results and the known exponents of the magnetization we deduce the scaling relations of Fisher and Widom and magnetic hyperscaling for the exponents below the critical temperature. The relations of Rushbrooke, Griffiths and Josephson hold as equalities if the exponent of the correlation length is at most $2/3$, as numerical work indicates, and as strict inequalities otherwise.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[1]{Public chronology (UTC; \href{https://github.com/david44hello/paper_3d-ising-widom-kadanoff-exponents/tree/main/timestamps}{timestamp proofs} on GitHub):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-18, 08:45 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25373680}{doi:10.5281/zenodo.25373680} (latest \href{https://doi.org/10.5281/zenodo.25373679}{25373679}) $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-widom-kadanoff-exponents/tree/v1}{GitHub v1} $\cdot$ \href{https://hexagonmath.org/2612.04100}{Hexagon 2612.04100}
\item \textbf{2026-12-18, 09:35 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25376206}{doi:10.5281/zenodo.25376206} $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-widom-kadanoff-exponents/tree/v2}{GitHub v2}
\item \textbf{2026-12-18, 18:05 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25393373}{doi:10.5281/zenodo.25393373} $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-widom-kadanoff-exponents/tree/v3}{GitHub v3}
\item \textbf{\detokenize{2026-12-23, 01:36} UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25548470}{doi:10.5281/zenodo.\detokenize{25548470}} $\cdot$ \href{https://github.com/david44hello/paper_3d-ising-widom-kadanoff-exponents/tree/v4}{GitHub v4}
\end{itemize}}}
{\renewcommand{\footnotesize}{\scriptsize}\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_3d-ising-widom-kadanoff-exponents/tree/v4/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). 5 of 25 checked statements are proved unconditionally (five hypothesis-consistency checks), and 20 (Corollary~1.3, the Remark~1.4 bound $E\le 3-2\Delta$, and conditional exponent steps for Theorems~1.1, 1.2, and~4.1 and Remark~4.2) are proved from the known range of $\Delta$ and $E$, cited results, and (for the exponent steps) Ising-model estimates proved by hand in this paper passed as theorem inputs (not formalized in Lean, and not custom Lean axioms). The Ising model, random currents, the paper's hand-proved Ising estimates, and Theorems~1.1, 1.2, and~4.1 are not formalized as stated.}}
\setcounter{footnote}{2}

\section{Introduction}\label{sec:intro}

When we heat a magnet to its critical temperature, its spontaneous magnetization disappears. Close to this temperature, on either side, distant spins are strongly correlated and a weak magnetic field has a large effect, and just below it the two ordered phases can coexist at a very small cost per unit area of their interface. All these quantities are expected to follow power laws in the distance to the critical temperature. In 1965 and 1966 Widom \cite{Widom65surf,Widom65eos} and Kadanoff \cite{Kadanoff66} proposed a scaling hypothesis for them. According to this hypothesis, the exponents just below the critical temperature are the same as just above it, and two numbers determine all of them.

For the two-dimensional Ising model, exact solutions confirm the power laws of the correlation length, the susceptibility and the surface tension \cite{Onsager44,WMTB76}. In three dimensions no exact solution is known. In his ICM 2022 survey Duminil-Copin counts the critical properties of the three-dimensional model among the most important unsolved puzzles about the Ising model \cite[\S9]{DC23}, and Simon's list of fifteen problems in mathematical physics asks for a proof that its exponents do not depend on the ratios of the coupling strengths in the three directions \cite[Problem~8B]{Simon84}. Here we take equal couplings and ask how the two sides of the transition are related.

\suppressfloats[t]
\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=7.2cm,y=4.2cm,font=\small]
\newcommand{\frameandaxis}{%
 \draw[ink] (-1,0) rectangle (1,1);
 \draw[grayedge!60,line width=0.3pt] (-1,0.39) -- (1,0.39);
 \draw[ink,dash pattern=on 3pt off 2pt] (0,0) -- (0,1);
 \node[anchor=north,inner sep=3pt] at (0,-0.01) {$T_c$};
 \node[anchor=north west,inner sep=3pt] at (-1,-0.01) {ordered phase};
 \node[anchor=north east,inner sep=3pt] at (1,-0.01) {disordered phase};
 \draw[-{Stealth[length=5pt]},ink,line width=0.7pt] (0.14,-0.06) -- (0.24,-0.06) node[right,inner sep=3pt] {temperature};
 \node[rotate=90,anchor=south,inner sep=3pt,text=grayedge] at (-1,0.695) {diverging};
 \node[rotate=90,anchor=south,inner sep=3pt,text=grayedge] at (-1,0.195) {vanishing};
 \node[text=grayedge!80!black] at (0.5,0.195) {magnetization and surface tension are zero};}
\newcommand{\lengthcurve}[2]{\draw[#2] plot[domain=-3.62:0,samples=70] ({#1*exp(\x)},{0.42+0.058*exp(-0.63*\x)});}
\newcommand{\heatcurve}[2]{\draw[#2] plot[domain=-3.62:0,samples=60] ({#1*exp(\x)},{0.42+0.389*exp(-0.11*\x)});}
\newcommand{\magnetcurve}[1]{\draw[#1] (0,0) -- plot[domain=-8:0,samples=90] ({-exp(\x)},{0.342*exp(0.326*\x)});}
\newcommand{\tensioncurve}[1]{\draw[#1] plot[domain=0:1,samples=80] (-\x,{0.285*pow(\x,1.26)});}
\tikzset{known/.style={greenprior,line width=1.3pt},new/.style={greennew,line width=2.4pt},
 unknown/.style={grayedge,line width=1.1pt,dash pattern=on 4pt off 3pt},
 west/.style={anchor=west,inner sep=1pt},newtext/.style={text=greennew!45!black},unknowntext/.style={text=grayedge!80!black}}
\begin{scope}[yshift=5.75cm]
\fill[grayopen!45] (-1,0) rectangle (0,1);
\frameandaxis
\node[anchor=south west,inner sep=2pt] at (-1,1.01) {\textbf{(a)} Previously known (dashed: exponent unknown)};
\lengthcurve{1}{known}\heatcurve{1}{unknown}
\lengthcurve{-1}{unknown}\heatcurve{-1}{unknown}\magnetcurve{known}\tensioncurve{unknown}
\node[west,unknowntext] at (-0.97,0.90) {specific heat: ?};
\node[west,unknowntext] at (-0.97,0.665) {correlation length: ?};
\node[west,unknowntext] at (-0.97,0.575) {susceptibility: ?};
\node[west] at (-0.52,0.335) {magnetization $t^{\nu\Delta+o(1)}$};
\node[west,unknowntext] at (-0.97,0.055) {surface tension: ?};
\node[west,unknowntext] at (0.42,0.925) {specific heat: ?};
\node[west] at (0.42,0.68) {correlation length $t^{-\nu+o(1)}$};
\node[west] at (0.42,0.59) {susceptibility $t^{-\gamma+o(1)}$};
\end{scope}
\begin{scope}[yshift=0cm]
\fill[greennewfill!55] (-1,0) rectangle (0,1);
\frameandaxis
\node[anchor=south west,inner sep=2pt] at (-1,1.01) {\textbf{(b)} This paper (thick: new)};
\lengthcurve{1}{known}\heatcurve{1}{new}
\lengthcurve{-1}{new}\heatcurve{-1}{new}\magnetcurve{known}\tensioncurve{new}
\node[west,newtext] at (-0.97,0.90) {specific heat $t^{-\alpha+o(1)}$};
\node[west,newtext] at (-0.97,0.665) {correlation length $t^{-\nu+o(1)}$};
\node[west,newtext] at (-0.97,0.575) {susceptibility $t^{-\gamma+o(1)}$};
\node[west] at (-0.52,0.335) {magnetization $t^{\nu\Delta+o(1)}$};
\node[west,newtext] at (-0.97,0.055) {surface tension $t^{2\nu+o(1)}$};
\node[west,newtext] at (0.42,0.925) {specific heat $t^{-\alpha+o(1)}$};
\node[west] at (0.42,0.68) {correlation length $t^{-\nu+o(1)}$};
\node[west] at (0.42,0.59) {susceptibility $t^{-\gamma+o(1)}$};
\end{scope}
\end{tikzpicture}
\caption{The Ising magnet near its critical temperature $T_c$, with $t=|\beta-\beta_c|$ for the inverse temperature $\beta$. The curves show the shapes of the power laws for the numerical values of the exponents, each with its own vertical scale. The correlation length and the susceptibility share one curve, but they have different exponents. The curves for the specific heat are drawn for $E<3/2$, where it diverges, but this condition is not proved (Remark~\ref{rem:Ecaveat}). We define $E$ and the exponents in Section~\ref{ssec:main}. \textbf{(a)}~The known exponents are from our earlier preprints \cite{Goel} (above $T_c$) and \cite{GoelOrd} (below $T_c$). \textbf{(b)}~The correlation length and the susceptibility have the same exponents below $T_c$ as above it, and so has the specific heat, with $\alpha=\max\{2-3\nu,0\}$. The surface tension has twice the exponent of the correlation length, as Widom predicted.}
\label{fig:sides}
\end{figure}

Above the critical temperature, we found the exponents of the correlation length and of the susceptibility in our preprint \cite{Goel}, and below it the exponent of the spontaneous magnetization in our preprint \cite{GoelOrd}. We build on these results and on the critical scaling limit that was recently constructed in the preprint \cite{Huang}. The exponent of the specific heat was not known on either side. Below the critical temperature, the truncated correlations were known to decay exponentially at each fixed temperature, without a rate \cite{DCGR}. For the surface tension, the results of \cite{AizIII} and \cite{GoelOrd} give an upper and a lower bound, but with different exponents (Remark~\ref{rem:tension-consistency}).

The main difficulty of this paper lies below the critical temperature. There we have to subtract the square of the magnetization from the correlations, and what remains is small and could a priori have a long tail. To exclude this, we use the following idea. In a graphical representation of the model by random currents, the correlation of two distant spins comes from a large cluster that connects them. Such a cluster meets many separate regions, and in each region its spins tell us something about the phase in which the magnet is. Together they reveal the phase with an exponentially small error, and an inequality of Huang \cite{Huang} shows that the remaining correlation is then exponentially small as well. In this way we find the exponents of the correlation length and the susceptibility below the critical temperature, and with their help the exponent of the specific heat there. For the surface tension we need a different argument, which compares the influence of the boundary on distant spins with its influence on neighboring spins. Figure~\ref{fig:sides} shows the results.

\subsection{Main results}\label{ssec:main}
\lead{The model.} We consider spins $\sigma_z=\pm1$ on $\Z^3$ without a magnetic field. Each pair of nearest neighbors $\{z,w\}$ has the weight $\exp(\beta\sigma_z\sigma_w)$, so $\beta$ is proportional to the inverse temperature. Let $\beta_c$ be the critical value of $\beta$, and write
\[
 t=|\beta-\beta_c| .
\]
For $\beta\le\beta_c$ there is only one Gibbs state \cite{ADS}, and we denote it by $\langle\cdot\rangle_\beta$. For $\beta>\beta_c$, that is, below the critical temperature, we use the plus state $\langle\cdot\rangle^+_\beta$, which is the limit of finite boxes whose boundary spins are all plus. The minus state $\langle\cdot\rangle^-_\beta$ and the free state $\langle\cdot\rangle^f_\beta$ are the limits of boxes with minus spins and with no spins on the boundary, and we also write $\mu_\beta$, $\mu^\pm_\beta$ and $\mu^f_\beta$ for these measures. We call $\beta<\beta_c$ the disordered side and $\beta>\beta_c$ the ordered side of the transition. The spontaneous magnetization is $\langle\sigma_0\rangle^+_\beta$. We write $\Cov$ for covariances and $\langle X;Y\rangle$ for the covariance of $X$ and $Y$, which we also call their truncated correlation.

Below the critical temperature the correlation length $\xi'$ and the susceptibility $\chi'$ are defined by the truncated correlations of the spins. If $e_1$ is the first unit vector, then
\[
 \xi'(\beta)^{-1}=-\lim_{n\to\infty}\frac1n\log\langle\sigma_0;\sigma_{ne_1}\rangle^+_\beta,\qquad
 \chi'(\beta)=\sum_{x\in\Z^3}\langle\sigma_0;\sigma_x\rangle^+_\beta .
\]
For $\beta<\beta_c$ the spins have mean zero, and the same formulas with the state $\langle\cdot\rangle_\beta$ define $\xi$ and $\chi$.

For the energy we use the products $B_b=\sigma_z\sigma_w$ of the two spins of a bond $b=\{z,w\}$. Let $u(\beta)$ be the mean of $\sigma_0\sigma_{e_1}$, and let $P(\beta)=P(\beta,0)$ be the pressure, which is the limit of $|\Lambda|^{-1}\log Z_\Lambda(\beta,0)$ as the box $\Lambda$ grows to $\Z^3$, where $Z_\Lambda(\beta,0)$ is the partition function in zero field. If we count each bond once, then $\partial_\beta P=3u$. Put
\[
 C(\beta)=\partial_\beta^2P(\beta)\quad(\beta<\beta_c),\qquad
 S^+(\beta)=3\sum_b\Cov^+_\beta(\sigma_0\sigma_{e_1},B_b)\quad(\beta>\beta_c).
\]
We call $C$ the specific heat. The physical specific heat has an additional factor $\beta^2$, which does not change the exponent, and for $\beta<\beta_c$ we can write $C$ as the same sum over bonds in the state $\langle\cdot\rangle_\beta$. We call $S^+$ the energy fluctuation in the ordered phase, and in Remark~\ref{rem:heat-below} we show that $S^+=\partial_\beta^2P$ for $\beta>\beta_c$ close to $\beta_c$. So there $S^+$ is the specific heat.

The surface tension $\tau(\beta)$ is the free energy per unit area of a horizontal interface. We force this interface by plus spins on the upper half and minus spins on the lower half of the boundary of a box, and we give the exact definition in Section~\ref{sec:tension}. The surface tension is positive exactly when $\beta>\beta_c$ \cite{AizIII,LP}.

All our exponents are logarithmic. This means that we write $f(t)=t^{a+o(1)}$ if $\log f(t)/\log t\to a$ as $t\downarrow0$.

\lead{The two dimensions.} The critical spin correlations have a conformally covariant scaling limit \cite{Huang}, and this limit is unique \cite{CLMX}. Let $\Delta$ be the dimension of the spin in this critical theory, and let $E$ be its least positive dimension that is even under a spin flip. Both numbers are defined by the critical lattice model itself, and they describe how its correlations decay: at $\beta_c$ the correlation of two spins at distance $n$ is $n^{-2\Delta+o(1)}$ \cite[(1.4)]{Goel}, and the covariance of two bond products at distance $n$ is $n^{-2E+o(1)}$ \cite[Theorem~1.1]{Goel}. Numerical work gives $\Delta\approx0.5181$ and $E\approx1.4126$ \cite{KPSV16}, but we use no numerical value in our proofs. Put
\[
p=2\Delta,\qquad \nu=\frac1{3-E},\qquad \gamma=(3-2\Delta)\nu,\qquad \beta_{\rm mag}=\nu\Delta,\qquad \delta=\frac{3-\Delta}{\Delta},\qquad \eta=2\Delta-1 .
\]
These are the known exponents. By \cite[Theorem~1.1]{Goel} we have $\xi=t^{-\nu+o(1)}$ and $\chi=t^{-\gamma+o(1)}$ above the critical temperature, and by \cite[Theorem~1.1]{GoelOrd} the spontaneous magnetization is $t^{\beta_{\rm mag}+o(1)}$ below it. At $\beta_c$ a weak magnetic field $h$ produces the magnetization $h^{1/\delta+o(1)}$, by \cite[Corollary~1.2]{LMX}, whose hypothesis on the critical correlations is supplied by \cite[(1.4)]{Goel}, and the correlation of two spins at distance $n$ is $n^{-1-\eta+o(1)}$.

The formula for $\nu$ has a simple reason. A change of $\beta$ by $t$ adds $t$ times the sum of all bond products to the exponent of the Gibbs weight. In a cube of side $n$ the part of this sum that belongs to the dimension $E$ fluctuates by about $n^{3-E}$. So the change is felt at the distance $n$ at which $tn^{3-E}$ is of order one, that is, at $n=t^{-1/(3-E)}$.

\needspace{6\baselineskip}
\begin{theorem}[Specific heat]\label{thm:A}
Put $\alpha=(2-3\nu)_+$. As $t\downarrow0$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $C(\beta_c-t)=t^{-\alpha+o(1)}$ and $u(\beta_c)-u(\beta_c-t)=t^{1-\alpha+o(1)}$;
\item $u(\beta_c+t)-u(\beta_c)=t^{1-\alpha+o(1)}$ and $S^+(\beta_c+t)=t^{-\alpha+o(1)}$;
\item on both sides, for each fixed $\kappa>0$, two bond products at distance $n\le t^{-\nu+\kappa}$ have covariance $n^{-2E+o(1)}$ as
 $n\to\infty$, uniformly in their positions.
\end{enumerate}
In particular, if $E<3/2$ then the specific heat diverges above the critical temperature with Josephson's exponent $\alpha=2-3\nu$. If $E>3/2$, then $C(\beta_c-t)$ and $S^+(\beta_c+t)$ stay between two positive constants.
\end{theorem}

At $\beta_c$ itself the exponent $2E$ in (iii) is known from \cite[Theorem~1.1]{Goel}. By Remark~\ref{rem:heat-below}, $S^+$ is the specific heat just below the critical temperature, so if $E<3/2$, the specific heat diverges on both sides.

\begin{theorem}[Correlation length and susceptibility below the critical temperature]\label{thm:B}
As $t\downarrow0$,
\[
\xi'(\beta_c+t)=t^{-\nu+o(1)},\qquad \chi'(\beta_c+t)=t^{-\gamma+o(1)}.
\]
\end{theorem}

The third result is Widom's law for the surface tension \cite{Widom65surf}. In dimension $d$ it says that the exponent is $\mu=(d-1)\nu$.

\begin{tensiontheorem}[Surface tension, Theorem~\ref{thm:tension} below]
As $t\downarrow0$, $\tau(\beta_c+t)=t^{2\nu+o(1)}$.
\end{tensiontheorem}

We list all these exponents in Table~\ref{tab:exponents}. Together with $\delta$ and $\eta$ they satisfy the classical relations between critical exponents, which are usually derived from the scaling hypothesis.

\begin{table}[!b]
\centering\small
\caption{The critical exponents on both sides. Each quantity is $t^{x+o(1)}$ with the listed $x$. The third column uses the numerical values of $\Delta$ and $E$ from \cite{KPSV16}.}
\label{tab:exponents}
\renewcommand{\arraystretch}{1.25}
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}lllll@{}}
\toprule
Quantity & Exponent $x$ & Numerically & Proof above $T_c$ & Proof below $T_c$\\
\midrule
correlation length $\xi$, $\xi'$ & $-\nu=-1/(3-E)$ & $-0.630$ & \cite{Goel} & Theorem~\ref{thm:B}\\
susceptibility $\chi$, $\chi'$ & $-\gamma=-(3-2\Delta)\nu$ & $-1.237$ & \cite{Goel} & Theorem~\ref{thm:B}\\
specific heat $C$, $S^+$ & $-\alpha=-\max\{2-3\nu,0\}$ & $-0.110$ & Theorem~\ref{thm:A} & Theorem~\ref{thm:A}\\
energy difference $|u(\beta)-u(\beta_c)|$ & $1-\alpha$ & $0.890$ & Theorem~\ref{thm:A} & Theorem~\ref{thm:A}\\
spontaneous magnetization & $\beta_{\rm mag}=\nu\Delta$ & $0.326$ & (zero) & \cite{GoelOrd}\\
surface tension $\tau$ & $\mu=2\nu$ & $1.260$ & (zero) & Theorem~\ref{thm:tension}\\
\bottomrule
\end{tabular}
\end{table}

\begin{corollary}[Scaling relations]\label{cor:relations}
Let $\nu'$, $\gamma'$, $\alpha'$ and $\mu$ be the exponents of $\xi'$, $\chi'$, $S^+$ and $\tau$, so that $\nu'=\nu$, $\gamma'=\gamma$, $\alpha'=\alpha=(2-3\nu)_+$ and $\mu=2\nu$, and let $d=3$. Then
\begin{enumerate}[label=\textup{(\alph*)}]
\item for every value of $E$: Fisher's relation $\gamma=(2-\eta)\nu$ \cite{Fisher64}; Widom's relation $\gamma=\beta_{\rm mag}(\delta-1)$ \cite{Widom65eos}; hyperscaling $2\beta_{\rm mag}+\gamma=d\nu$ and
 $d(\delta-1)/(\delta+1)=2-\eta$; and Widom's interfacial law $\mu=(d-1)\nu$;
\item if $E\le3/2$, so that $\alpha=\alpha'=2-3\nu\ge0$: Rushbrooke's relation $\alpha'+2\beta_{\rm mag}+\gamma'=2$ \cite{Rushbrooke63}, Griffiths' relation
 $\alpha'+\beta_{\rm mag}(1+\delta)=2$ \cite{Griffiths65} and Josephson's relation $d\nu=2-\alpha$ \cite{Josephson67}. If $E>3/2$, then $\alpha=\alpha'=0$, and instead we have the strict
 inequalities $\alpha'+2\beta_{\rm mag}+\gamma'>2$, $\alpha'+\beta_{\rm mag}(1+\delta)>2$ and $d\nu>2-\alpha$.
\end{enumerate}
\end{corollary}

\begin{proof}
The relations follow by substitution. Since $2-\eta=3-2\Delta$, we have $\gamma=(2-\eta)\nu$, and
\[
 \beta_{\rm mag}(\delta-1)=\nu\Delta\Bigl(\frac{3-\Delta}{\Delta}-1\Bigr)=(3-2\Delta)\nu=\gamma .
\]
The two hyperscaling relations are $2\nu\Delta+(3-2\Delta)\nu=3\nu$ and $3\,\frac{\delta-1}{\delta+1}=3-2\Delta=2-\eta$, and $\mu=2\nu$ is Theorem~\ref{thm:tension}. By the first of them $2\beta_{\rm mag}+\gamma'=3\nu$, and $\beta_{\rm mag}(1+\delta)=\nu\Delta\cdot\frac3\Delta=3\nu$. So all three relations in (b) compare $\alpha+3\nu$ with $2$. If $E\le3/2$, then $\alpha=2-3\nu$ and they are equalities. If $E>3/2$, then $\alpha=0$ and $3\nu>2$.
\end{proof}

Some of the relations in (a) were known with the exponents from above the critical temperature. Fisher's relation is immediate from \cite[Theorem~1.1 and~(1.4)]{Goel}, Widom's relation and $2\beta_{\rm mag}+\gamma=d\nu$ are \cite[Theorem~1.1(iii)]{GoelOrd}, and the relation between $\delta$ and $\eta$ is equivalent to one in \cite[Corollary~1.2]{LMX}. New in (a) are the interfacial law and the first three relations with $\nu'$ and $\gamma'$ in place of $\nu$ and $\gamma$.

The strict inequalities in (b) have the directions of the classical inequalities \cite{Griffiths65,Josephson67,Rushbrooke63}. For every value of $E$ we also have $\mu+\nu=\gamma'+2\beta_{\rm mag}$, another form of Widom's law, since both sides are equal to $3\nu$. If $E=3/2$, then the exponent $\alpha=0$ allows both a bounded and a logarithmic specific heat.

\begin{remark}[On $E<3/2$]\label{rem:Ecaveat}
All statements above hold for every value of $E$, and only the identification $\alpha=2-3\nu$ and the equalities in Corollary~\ref{cor:relations}(b) need $E\le3/2$. The numerical value $E\approx1.4126$ satisfies this condition and gives $\alpha\approx0.11$, but there is no proof that $E\le3/2$. Before this work the rigorous bounds were $1<p<E<2.71$ and $p<3/2$ \cite[Theorem~1.1]{Goel}. We also obtain two new bounds. The bound $E\le3-2\Delta<2$ follows in two lines from \cite{GoelOrd} and \cite{DCT} (see the proof of Proposition~\ref{prop:low-regular}), and the bound $E\le1+2\Delta$ is in Remark~\ref{rem:tension-consistency}. The first one is sharper, but it is still larger than $3/2$, since $2\Delta<3/2$.
\end{remark}

\subsection{Strategy}
Let $A_r$ be the average of the critical correlation $\langle\sigma_0\sigma_x\rangle_{\beta_c}$ over the cube of radius $r$, up to a constant factor, so that $A_r=r^{-2\Delta+o(1)}$. Up to the distance $t^{-\nu+o(1)}$ the model at $\beta_c\pm t$ still looks critical, by \cite{Goel} on the disordered side and by \cite{GoelOrd} on the ordered side. We call these distances the window. Inside the window we know the correlations, and the problem is to show that beyond it they are negligible.

\emph{Specific heat (Section~\ref{sec:heat}).} The specific heat is a sum of covariances of bond products. Inside the window a bond product at distance $n$ from another one has covariance $n^{-2E+o(1)}$, and the number of bonds at this distance is of order $n^2$. If $E<3/2$, the sum over $n\le t^{-\nu}$ is therefore $t^{-\nu(3-2E)+o(1)}$, and $\nu(3-2E)=2-3\nu$. If $E>3/2$, the sum converges. On the disordered side the correlation length of \cite{Goel} controls the bonds beyond the window, and on the ordered side we use Theorem~\ref{thm:B}.

\emph{Correlation length below the critical temperature (Section~\ref{sec:lowT}).} The lower bounds follow from the behavior inside the window, since the square of the magnetization is much smaller than $A_r$ there. For the upper bounds we have to show that $\langle\sigma_0;\sigma_x\rangle^+$ is small when $|x|$ is much larger than $t^{-\nu}$. We use random currents, which express the correlation of $0$ and $x$ through a connected cluster that contains both sites. We cut the lattice into cubes of side $r=t^{-\nu+\alpha_0}$, with a small number $\alpha_0>0$, and show that, up to an exponentially small error, there are order $|x|/r$ well-separated cubes in which the cluster is large (Lemmas~\ref{lem:low-capacity} and~\ref{lem:low-extract}). If we add up suitable averages of the spins on the cluster in all these cubes, then the sign of the sum tells us, with an exponentially small error, which of the two phases we are in (Lemma~\ref{lem:low-predict}). An inequality of \cite{Huang} turns this prediction into a bound for the truncated correlation. The prediction needs one more fact: the magnetization must not jump by a constant factor when the temperature changes by a tiny amount. We prove this in Section~\ref{ssec:low-chessboard} with a weaker version of the same argument.

\emph{Surface tension (Section~\ref{sec:tension}).} We replace the upper and the lower half of the boundary by two additional spins. For the upper bound we compare with a slab whose height $r$ is slightly smaller than $t^{-\nu}$, and in this slab each patch of the top layer of diameter $r$ costs only a constant. For the lower bound we differentiate the free energy of the interface in $\beta$, which gives a sum over all bonds. Along each vertical column the normalized magnetization has to change from $-1$ to $+1$, and by a local comparison this forces the sum over the bonds to be large.

\emph{A joining estimate (Appendix~\ref{sec:relative-joining}).} The last two arguments both need the following fact. If a change of the boundary has an effect on the correlation of two spins at a mesoscopic distance, then it has a comparable effect, up to the expected power of the distance, on the correlation of two neighbors. In the language of random currents, the effect is the weight of two disjoint clusters that start at the two spins and end at the boundary. We cut these clusters at an intermediate distance, and we join their outer parts to two disjoint clusters that start at two neighbors (Figure~\ref{fig:joining}). We follow \cite{Goel}, but now the effect of the boundary may be arbitrarily small, and we measure all errors relative to it.

\lead{What we take from earlier work.} Besides the critical limit itself, our proof uses estimates from the preprint \cite{Huang} and from our two earlier preprints \cite{Goel,GoelOrd}, and our results rest on them. We list the main ones in Table~\ref{tab:inputs}.

\begin{table}[!ht]
\centering\small
\caption{The main inputs from earlier work. The papers \cite{AizIII,CLMX,Goel,GoelOrd,Huang,LMX} are preprints.}
\label{tab:inputs}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.44\textwidth}>{\raggedright\arraybackslash}p{0.33\textwidth}>{\raggedright\arraybackslash}p{0.15\textwidth}@{}}
\toprule
Input & Source & Used in\\
\midrule
critical scaling limit and its uniqueness, which define $\Delta$ and $E$ & \cite{Huang}, \cite{CLMX} & everywhere\\
exponents $\nu$ and $\gamma$ above the critical temperature, $1<p<E<2.71$, $p<3/2$, and the size $A_r=r^{-p+o(1)}$ of the critical correlations & \cite[Theorem~1.1, (1.3)--(1.4)]{Goel} & everywhere\\
critical behavior up to the distance $t^{-\nu+o(1)}$; the best prediction of a bond product from the spins at distance $s$ has size $s^{-E+o(1)}$ & \cite[Lemma~4.1, Corollary~3.3]{Goel}, \cite[Propositions~2.7 and~2.10]{GoelOrd} & Sections~\ref{sec:heat}, \ref{sec:lowT}, \ref{sec:tension}, Appendix~\ref{sec:relative-joining}\\
exponent $\nu\Delta$ of the spontaneous magnetization & \cite[Theorem~1.1]{GoelOrd} & Sections~\ref{sec:lowT}, \ref{sec:tension}\\
exponent $\delta$ of the magnetization at $\beta_c$ & \cite[Corollary~1.2]{LMX} & Corollary~\ref{cor:relations}\\
bounds for the influence of distant spins that hold for arbitrary boundary conditions & \cite[Theorem~2.5]{GoelOrd} & Sections~\ref{sec:heat}, \ref{sec:lowT}, \ref{sec:tension}, Appendix~\ref{sec:relative-joining}\\
identities and bounds for the clusters of random currents, and the prediction bound & \cite[\S2, Theorems~4.6 and~9.2, proof of Lemma~14.1]{Huang}, \cite[Appendix~A]{GoelOrd} & Section~\ref{sec:lowT}, Appendix~\ref{sec:relative-joining}\\
equality of the even correlations in the plus and the free state & \cite[Theorem~1]{Raoufi} & Sections~\ref{sec:heat}, \ref{sec:lowT}\\
exponential decay of truncated correlations at each fixed $\beta\ne\beta_c$, without a rate & \cite{DCGR}, \cite{DCT} & Sections~\ref{sec:heat}, \ref{sec:lowT}\\
the covariance of two spins in an arbitrary field is at most the one without a field & \cite[Corollary~1.3]{DSS} & Sections~\ref{sec:lowT}, \ref{sec:tension}, Appendix~\ref{sec:relative-joining}\\
positivity of the surface tension, an upper bound, and a bound for its derivative & \cite[Theorem~8.2]{AizIII} & Section~\ref{sec:tension}\\
\bottomrule
\end{tabular}
\end{table}

\lead{Organization.} In the main text we give the statements, the ideas and the shorter proofs. Where we give only the idea of a proof, the full proof is in the appendix that belongs to the section. Appendix~\ref{sec:relative-joining} contains the joining estimate, and Appendices~\ref{app:heat}, \ref{app:lowT} and~\ref{app:tension} contain the longer proofs of Sections~\ref{sec:heat}, \ref{sec:lowT} and~\ref{sec:tension}. In these three appendices, statements and equations carry the number of the section to which they belong, so the numbers in the main text are not consecutive. For example, Lemma~\ref{lem:low-cap-count} is in Appendix~\ref{app:lowT}.

\lead{Notation.} We write $C$ and $c$ for positive constants that may change from line to line, while $C(\beta)$ is the specific heat. We write $|x|$ for the maximum norm, and $Q_R(x)$ for the cube of radius $R$ around $x$. In the proofs, the word pair also stands for the correlation of two spins, and a pin is a spin that we fix. We use the following classical facts about ferromagnetic Ising models. By Griffiths' inequalities the correlations are nonnegative and nondecreasing in the couplings and in nonnegative fields. By positive association two increasing functions of the spins have a nonnegative covariance. By the GHS inequality \cite{GHS70} the covariance of two spins does not increase if we increase nonnegative fields. The letters $\delta$ and $\eta$ denote critical exponents only in this section, and later they are small parameters, as are $\alpha_0$, $\eta_0$, $\kappa$ and $\epsilon$. In every section $r$ is a distance slightly smaller than $t^{-\nu}$, namely $\lfloor t^{-\nu+a}\rfloor$ with a small $a>0$ that we specify each time. The spontaneous magnetization at $\beta=\beta_c+t$ is $m$ or $m(t)$ in Section~\ref{sec:lowT}, and in Section~\ref{sec:tension} we write it as $M(\beta)$.

\section{The specific heat}\label{sec:heat}
This is the easier part of the paper. It uses one fact from Section~\ref{sec:lowT}, where the main difficulty lies: below the critical temperature the truncated correlations decay at the distance $t^{-\nu+o(1)}$ (Theorem~\ref{thm:low-allt}). The proofs in Section~\ref{sec:lowT} do not use any result of this section.

\subsection{Statements}
Bonds are unoriented nearest-neighbor pairs $b=\{z,z+e_k\}$; we call $z$
the base of $b$ and put $B_b=\sigma_z\sigma_{z+e_k}$. For two bonds write
$|b-b'|$ for the maximum-norm distance of their bases. Let $b_0=\{0,e_1\}$.
Put
\[
 \alpha=(2-3\nu)_+=\nu\,(3-2E)_+ ,\qquad\text{so}\qquad 1-\alpha=\min\{1,\nu E\}.
\]
Thus $\alpha=2-3\nu>0$ exactly when $E<3/2$, that is $\nu<2/3$
(Josephson's relation $2-\alpha=3\nu$), and $\alpha=0$ otherwise.

\emph{Disordered side.} For $\beta<\beta_c$ let $u(\beta)=\langle B_{b_0}\rangle_\beta$
and $C(\beta)=\partial_\beta^2P(\beta,0)$.

\emph{Ordered side.} For $\beta>\beta_c$ let $u(\beta)=\langle B_{b_0}\rangle^+_\beta$,
which equals $\langle B_{b_0}\rangle^f_\beta$ since $\mu^f_\beta=\frac12(\mu^+_\beta+\mu^-_\beta)$
\cite[Theorem~1]{Raoufi} and $B_{b_0}$ is even, and define the energy fluctuation sum
\[
 S^+(\beta)=3\sum_{b}\Cov^+_\beta(B_{b_0},B_b)\in[0,\infty],
\]
the sum running over all bonds. Every term is nonnegative by Griffiths'
second inequality in plus boxes.

\begin{theorem}\label{thm:heat}
Let $t=|\beta-\beta_c|\downarrow0$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Disordered side.} $C(\beta_c-t)=t^{-\alpha+o(1)}$ and
 $u(\beta_c)-u(\beta_c-t)=t^{1-\alpha+o(1)}$. If $E>3/2$, then $C$ stays
 bounded above and below by positive constants as $t\downarrow0$.
\item \emph{Ordered side.} $S^+(\beta_c+t)=t^{-\alpha+o(1)}$ and
 $u(\beta_c+t)-u(\beta_c)=t^{1-\alpha+o(1)}$. For each fixed $\lambda>0$
 the bonds at distance at least $t^{-\nu-\lambda}$ from $b_0$ contribute
 to $S^+(\beta_c+t)$ less than every power of $t$. If $E>3/2$, then $S^+$
 stays bounded above and below by positive constants as $t\downarrow0$.
\item \emph{Energy correlations.} Fix $\kappa>0$ and $\epsilon>0$. There is
 $n_0$ such that for all small $t$, on both sides, uniformly in the
 positions and orientations of two bonds at distance $n$,
 \[
  n^{-2E-\epsilon}\le\Cov(B_b,B_{b'})\le n^{-2E+\epsilon}\qquad (n_0\le n\le t^{-\nu+\kappa}).
 \]
 The
 covariance is taken in $\mu_\beta$ for $\beta<\beta_c$ and in $\mu^+_\beta$
 for $\beta>\beta_c$.
\end{enumerate}
\end{theorem}

In this section we prove Theorem~\ref{thm:heat}, which contains Theorem~\ref{thm:A}. The idea is the same on both sides. We write the specific heat as a sum of covariances of bond products, we show that these covariances are $n^{-2E+o(1)}$ up to distances slightly below $t^{-\nu}$, and we show that the farther bonds contribute, up to small powers of $t$, no more than the last scale of this window. On the ordered side the last step uses the decay of the truncated correlations from Theorem~\ref{thm:low-allt}, through Lemma~\ref{lem:low-reduction}.

\begin{remark}[Scaling relations involving $\alpha$]\label{rem:heat-relations}
The scaling relations with $\alpha$ in Corollary~\ref{cor:relations}(b) reproduce the value $2-3\nu$, but they do not determine its sign. If $E>3/2$, then $2-3\nu<0$ is only the formal value from hyperscaling. The specific heat and the ordered energy fluctuation are then bounded, and a bounded quantity does not identify the exponent of its singular part.
\end{remark}

\begin{remark}[The size of $E$]\label{rem:heat-E}
Theorem~\ref{thm:heat} holds for every value of $E$, and the rigorous range $1<E\le3-2\Delta$ from Remark~\ref{rem:Ecaveat} contains $3/2$.
\end{remark}

\subsection{The windows}\label{ssec:heat-windows}
We first say in which sense the model looks critical at distances below $t^{-\nu}$. Fix $\epsilon>0$, a number $0<\kappa<\nu$ and a large integer $K$, and put
\[
 r=r(t)=\lfloor t^{-\nu+\kappa}\rfloor .
\]
If $t$ is small, then up to the distance $Kr$ the pair correlations at $\beta_c-t$ and at $\beta_c+t$ differ from the critical ones by at most a small fixed fraction, by \cite[Lemma~4.1]{Goel} and \cite[Proposition~2.10]{GoelOrd}. We call this stability, and the fraction the tolerance. It implies that the local estimates of \cite{Huang} and \cite{Goel} that we need for the critical model hold up to the distance $Kr$ as well.

This is also true if every bond has its own coupling between $\beta_c$ and $\beta_c+t$ \cite[Theorem~2.5 and Proposition~2.7]{GoelOrd}. We need this for Proposition~\ref{prop:heat-excess}, where we raise the couplings from $\beta_c$ to $\beta_c+t$ in steps, first in one part of the lattice and then in the rest.

A \emph{window law} is one of the infinite-volume laws $\mu_{\beta_c-t}$ and $\mu^f_{\beta_c+t}$, or the free state for such a choice of couplings between $\beta_c$ and $\beta_c+t$. It is a Gibbs measure for nearest-neighbor couplings, so it has the Markov property: given the spins on the outer boundary layer of a finite set, the spins inside are independent of those outside. In Appendix~\ref{app:heat} we choose the tolerance in terms of $\epsilon$. The number $L$ below is a constant, the ratio of consecutive scales in \cite[Lemma~3.2]{Goel}.

\subsection{Energy correlations in the window}

\begin{lemma}[Shell bound]\label{lem:heat-shell}
In a window law, for $1\le s\le Kr/200$ and bonds $b,b'$ with
$|b-b'|\ge 3s+3$,
\[
 0\le\Cov(B_b,B_{b'})\le C_\epsilon s^{-2E+2\epsilon}.
\]
\end{lemma}

\begin{proof}
Nonnegativity is Griffiths' second inequality (in free boxes, then the
limit; for $\beta<\beta_c$ the state is unique). Let $z,w$ be the bases and
$Q=Q_s(z)$, $Q'=Q_s(w)$; these cubes and their outer boundary layers are
disjoint. Put $f=B_b-\langle B_b\rangle$, $g=B_{b'}-\langle B_{b'}\rangle$,
and let $F=\E[f\mid\sigma_{\Z^3\setminus Q}]$, $G=\E[g\mid\sigma_{\Z^3\setminus Q'}]$.
Since $g$ is measurable with respect to the spins off $Q$,
$\E[fg]=\E[Fg]$. By the Markov property $F$ is a function of the outer
boundary layer of $Q$, which lies off $Q'$, so $\E[Fg]=\E[FG]$. Hence by
Cauchy--Schwarz $|\Cov(B_b,B_{b'})|\le\|F\|_2\|G\|_2$. The functions $f,g$
are centered, spin-even, of second norm at most one, and supported in
cubes of fixed radius. By \cite[Corollary~3.3]{Goel} (for $\beta<\beta_c$) or
its extension \cite[Proposition~2.7]{GoelOrd} (for $\beta>\beta_c$), applied in
the window, $\|F\|_2,\|G\|_2\le C_\epsilon s^{-E+\epsilon}$.
\end{proof}

\begin{proposition}[Windowed energy law]\label{prop:heat-window}
There are $n_0$ and $c_\epsilon>0$ such that in a window law, for all
bonds $b,b'$ with $n=|b-b'|$ and $n_0\le n\le Kr/(10^3L)$,
\[
 c_\epsilon n^{-2E-\epsilon}\le\Cov(B_b,B_{b'})\le C_\epsilon n^{-2E+2\epsilon}.
\]
This holds for $\mu_{\beta_c-t}$, and for $\mu^f_\beta$ with
$\beta=\beta_c+t$; in the latter case $\Cov^f(B_b,B_{b'})=\Cov^+(B_b,B_{b'})$.
\end{proposition}

This proposition is new, since \cite[Proposition~3.6]{Goel} treats only the critical point.

\emph{Idea of the proof.} The upper bound is Lemma~\ref{lem:heat-shell} with $s$ close to $n/3$. For the lower bound we follow the proof of \cite[Proposition~3.6]{Goel}. Around each of the two bonds we predict the bond product from spins farther and farther away. In the critical theory, the even observables with the slowest decay have dimension $E$, and at each step the prediction stays close to a multiple of such an observable. So at distance $n$ each bond product looks like $n^{-E}$ times this observable, up to a factor $n^{o(1)}$. The covariance of the two observables at distance $n$ is bounded from below, since it converges to its value in the critical theory.

\subsection{Proof of Theorem~\ref{thm:heat}(i)}
\emph{Idea of the proof.} For $\beta<\beta_c$ the specific heat is the sum $C(\beta)=3\sum_b\Cov_\beta(B_{b_0},B_b)$ of nonnegative terms. We divide the bonds $b$ into three ranges according to their distance $n$ from $b_0$. If $n\le cr$ with a small constant $c$, then the covariance is $n^{-2E+o(1)}$ by Proposition~\ref{prop:heat-window}. There are order $n^2$ bonds at distance $n$, so the first range contributes $\sum_{n\le cr}n^{2-2E+o(1)}$. This is $r^{3-2E+o(1)}$ if $E\le3/2$, and it is bounded if $E>3/2$. If $cr<n\le t^{-\nu-\kappa}$, then the covariance is at most $r^{-2E+o(1)}$ by Lemma~\ref{lem:heat-shell}, so the second range contributes at most $t^{-3(\nu+\kappa)}r^{-2E+o(1)}$, which is again $t^{-\nu(3-2E)}$ up to small powers. The bonds with $n>t^{-\nu-\kappa}$ contribute less than every power of $t$, since the correlation length is $t^{-\nu+o(1)}$ by \cite[Theorem~1.1]{Goel}. The first range alone gives the lower bound. Since $r=t^{-\nu+\kappa}$ up to rounding and $\nu(3-2E)=2-3\nu$, we obtain $C=t^{-\alpha+o(1)}$ as $\kappa\to0$. For the energy we integrate $C$ from $\beta_c-t$ to $\beta_c$.

\subsection{The energy excess on the ordered side}

\begin{lemma}[Boundary insensitivity of the energy]\label{lem:heat-bdry}
Let $\beta=\beta_c+t$ and $n=\lfloor Kr/10^3\rfloor$, and let $J,J'$ be two
zero-field ferromagnetic coupling families that both equal $\beta$ on
all bonds meeting $Q_n$. Then for every Gibbs state $\mu_J$ for $J$ and
$\mu_{J'}$ for $J'$,
\[
 \bigl|\E_{\mu_J}B_{b_0}-\E_{\mu_{J'}}B_{b_0}\bigr|\le C_\epsilon n^{-E+\epsilon}.
\]
\end{lemma}

\emph{Idea of the proof.} The spins far away influence the energy of the bond $b_0$ only through the spins at distance $m$, where $m$ is a small fraction of $n$. The conditional expectation of the bond product given these spins is a constant plus a function of mean zero and size $m^{-E+\epsilon}$, by \cite[Corollary~3.3]{Goel}. A change beyond the distance $n$ changes the probabilities of these spins by at most a constant factor, by \cite[Theorem~2.5(iii)]{GoelOrd}. So the mean of the small function changes by at most a constant times its size.

\begin{proposition}[Energy excess]\label{prop:heat-excess}
For $\beta=\beta_c+t$, $u(\beta)-u(\beta_c)\le t^{1-\alpha-O(\kappa+\epsilon)}$
for small $t$.
\end{proposition}

\emph{Idea of the proof.} We go from $\beta_c$ to $\beta$ in two steps. First we raise the couplings only on the bonds that meet $Q_n$ with $n\asymp Kr$. The derivative of the energy is then a sum of covariances over the bonds in this cube, and Lemma~\ref{lem:heat-shell} bounds it by $n^{(3-2E)_+}$ up to small powers. Then we raise the couplings outside $Q_n$, and by Lemma~\ref{lem:heat-bdry} this changes the energy by at most $n^{-E+\epsilon}$.

\subsection{Proof of Theorem~\ref{thm:heat}(ii) and (iii)}
\emph{Idea of the proof.} The first two ranges are as in (i), since Proposition~\ref{prop:heat-window} and Lemma~\ref{lem:heat-shell} hold for $\mu^f_\beta$ as well, and the covariance of two bond products is the same in the free and in the plus state. For the third range we apply Lemma~\ref{lem:low-reduction} to bound the covariance of two bond products by the truncated correlations of their spins. By Theorem~\ref{thm:low-allt} these correlations decay at the distance $t^{-\nu+o(1)}$. So the bonds with $n>t^{-\nu-\lambda}$ contribute less than every power of $t$, for each fixed $\lambda>0$. For the energy we show that
\[
 u(\beta')-u(\beta)\ge\frac13\int_\beta^{\beta'}S^+(s)\,ds\qquad(\beta_c\le\beta<\beta').
\]
This gives the lower bound for $u(\beta_c+t)-u(\beta_c)$, and the upper bound is Proposition~\ref{prop:heat-excess}. Part (iii) follows from Proposition~\ref{prop:heat-window}.

\begin{remark}[The specific heat below the critical temperature]\label{rem:heat-below}
In dimension at least three the pressure is known to be analytic in $\beta$ near every $\beta>\beta_c$ \cite[Corollary~2.2]{Ott20}. We add a formula for its second derivative: there is $t_0>0$ such that $\partial_\beta^2P=S^+$ on $(\beta_c,\beta_c+t_0)$. So $S^+$ is the specific heat just below the critical temperature. We give the proof in Appendix~\ref{app:heat}. The idea is that by Theorem~\ref{thm:low-allt} the covariances in $S^+(\beta)$ decay exponentially, uniformly for $\beta$ in a compact subset of $(\beta_c,\beta_c+t_0)$, so that the derivative of the energy in a finite box converges to $S^+(\beta)/3$ as the box grows.
\end{remark}

\section{The low-temperature correlation length}\label{sec:lowT}

We now prove Theorem~\ref{thm:B}. As in Section~\ref{sec:heat}, the behavior up to the distance $t^{-\nu+o(1)}$ is known, and it gives the lower bounds in Section~\ref{ssec:low-crossover}. The upper bounds are the main difficulty of this paper, so we first explain how we obtain them.

\lead{Random currents.} A current on a finite graph gives each bond $e$ an integer $n_e\ge0$ and has the weight $\prod_eJ_e^{n_e}/n_e!$, where $J_e$ is the coupling. Its sources are the sites at which the sum of the $n_e$ is odd, and a current without sources is called a vacuum. The correlation of two spins $\sigma_0,\sigma_x$ is the total weight of the currents with sources $0$ and $x$, divided by the total weight of the vacua. In a current with these sources, the bonds with $n_e>0$ connect $0$ to $x$. Let $\mathbb F$ be a large box without boundary spins. We write $\mathbb P^{0x}$ for the law of a current on $\mathbb F$ with sources $0$ and $x$, and $D$ for its cluster of $0$, which also contains $x$. The marked mass of an event is its probability under $\mathbb P^{0x}$ times the correlation of $0$ and $x$ in $\mathbb F$. To describe the plus boundary we add one vertex $g$, the ghost, and connect it to the sites at the boundary of $\mathbb F$. We write $\mathbb F^+$ for this larger graph. The plus state of the box is the Ising measure on $\mathbb F^+$ under the condition $\sigma_g=1$.

\lead{Why a prediction helps.} We want to bound the truncated correlation $T(x)=\langle\sigma_0;\sigma_x\rangle^+_\beta$. An argument of Huang \cite[proof of Lemma~14.1]{Huang} shows that it is small if the spins on a typical cluster $D$ reveal the sign of the ghost. It has four steps.
\begin{enumerate}[label=\textup{(\alph*)},topsep=2pt,itemsep=1pt]
\item Take two independent currents on $\mathbb F^+$, the first one with sources $0,x$ and the second one a vacuum. The truncated correlation in the plus state of the box is the correlation of $0$ and $x$ on $\mathbb F^+$ times the probability that the two currents together do not connect $0$ to $g$.
\item Let $D$ be the cluster of $0$ in the first current. If $D$ does not contain $g$, then it is also the cluster of a current on $\mathbb F$, and its probability, times the correlation of $0$ and $x$ on $\mathbb F^+$, is at most its marked mass.
\item Given $D$, there remains the probability that $g$ misses $D$ in two independent vacua, one on $\mathbb F^+$ without $D$ and one on $\mathbb F^+$. By the Cauchy--Schwarz inequality it is at most $q(D)^{1/2}$, where $q(D)$ is the probability that $g$ misses $D$ in two independent vacua on $\mathbb F^+$.
\item By \cite[Theorem~9.2]{Huang}, $q(D)$ is at most the mean conditional variance of $\sigma_g$ given the spins on $D$, in the Ising measure on $\mathbb F^+$ in which $\sigma_g$ is not fixed. This is at most the mean squared error of every prediction of $\sigma_g$ from the spins on $D$.
\end{enumerate}
For every $D$ outside an exceptional set we choose a linear combination $X_D$ of the spins on $D$ with nonnegative coefficients, and we predict $\sigma_g$ by the sign of $X_D$. By symmetry under a flip of all spins, the mean squared error is at most four times the probability of $X_D\le0$ in the plus state of the box. The coefficients of $X_D$ are nonnegative, and the plus state of the box stochastically dominates the plus state of the infinite lattice, so this probability is at most $\Prob^+_\beta(X_D\le0)$. For the exceptional $D$ we only use $q(D)\le1$. The truncated correlation in the box converges to $T(x)$ as the box grows, and so for large boxes we obtain, up to an error that tends to zero,
\begin{equation}\label{eq:low-prediction}\tag{$\ast$}
 T(x)\le(\text{marked mass of the exceptional set})+2\sup_{D}\Prob^+_\beta(X_D\le0)^{1/2},
\end{equation}
where the supremum is over the clusters $D$ that are not exceptional.

\lead{The plan.} Take a scale $r=t^{-\nu+\alpha_0}$, with a small number $\alpha_0>0$, slightly below the correlation length that we expect, and divide the lattice into cubes of side $r$.
\begin{enumerate}[label=\textup{(\arabic*)},topsep=2pt,itemsep=1pt]
\item Outside a marked mass $e^{-c|x|/r}$, the cluster $D$ visits order $|x|/r$ well-separated cubes in which it is large (Lemmas~\ref{lem:low-capacity} and~\ref{lem:low-extract}). We measure its size by the capacity, which is large exactly if some average of the spins on $D$ in this cube has a small second moment.
\item Let $X_D$ be the sum of these averages over the $n\asymp|x|/r$ cubes. In the plus state each average has the mean $m$, the spontaneous magnetization, and $m^2$ is at least the second moment of the average times a small power of $t$. So each cube tells us almost a constant amount about the sign of the phase. If the averages were independent, then $X_D\le0$ would have a probability exponentially small in $n$, up to small powers of $t$. They are not independent, but we show that a weak field on the cubes against the phase hardly lowers the mean of $X_D$, and this gives the same bound, up to small powers of $t$ in the exponent (Proposition~\ref{prop:low-plane-field} and Lemma~\ref{lem:low-predict}).
\item By \eqref{eq:low-prediction}, $T(x)$ decays exponentially in $|x|/r$, up to small powers of $t$, and so $\xi'\le t^{-\nu-o(1)}$ (Proposition~\ref{prop:low-conditional}).
\end{enumerate}
In step (2) we need that the magnetization does not jump by a constant factor in a very small temperature interval. We state this as the condition \eqref{eq:low-M}.

In the text, step (2) comes first. Sections~\ref{ssec:low-exterior} and~\ref{ssec:low-thermal} prepare it, and in Section~\ref{ssec:low-upper} we carry out steps (2), (1) and (3) in this order, under the condition \eqref{eq:low-M}. In Section~\ref{ssec:low-chessboard} we prove the condition for all small $t$. For this we need a second sign prediction, which is weaker than step (2) but needs no condition.

\lead{Notation.}
Throughout this section $\beta=\beta_c+t$, $t>0$, and the applied field
is zero. Write $Q_R=[-R,R]^3\cap\Z^3$, $|x|=|x|_\infty$ and
\[
 m=m_+(\beta)=\langle \sigma_0\rangle^+_\beta,\qquad
 G(x)=\langle\sigma_0\sigma_x\rangle^+_\beta,\qquad
 T(x)=G(x)-m^2,\qquad
 \chi_T(R)=\sum_{x\in Q_R}T(x).
\]
Write $G_\beta=G$, $Q_R(z)=z+Q_R$ and
$G_c(x)=\langle\sigma_0\sigma_x\rangle_{\beta_c}$. We extend a
pair kernel to measures by bilinearity and use the critical units
\[
  A_j=j^{-3}\sum_{x\in Q_j}G_c(x),\qquad U_j=j^3 A_j .
\]
By \cite[(1.3)--(1.4)]{Goel} there are $1<p_-<p_+<3/2$ with
\[
 c(v/u)^{p_-}\le A_u/A_v\le C(v/u)^{p_+}\quad(1\le u\le v),\qquad
 G_c(x)\asymp A_{1\vee|x|},\qquad A_j=j^{-p+o(1)} .
\]
Let $M_R$ be the spin average on $Q_R$. Positive association gives
$T\ge0$. We use exponential decay at each fixed $\beta>\beta_c$
by Duminil-Copin, Goswami and Raoufi~\cite{DCGR}. We need no
uniformity in their rate. Define
\[
   \chi'=\sum_{x\in\Z^3}T(x),\qquad
   (\xi')^{-1}=-\lim_{n\to\infty}n^{-1}\log T(ne_1).
\]
Existence of the limit also follows from the axial moment
representation in the proof of Proposition~\ref{prop:low-cross}.

\subsection{An infrared bound at two scales}

In the next lemma we bound the truncated correlation at large distances by its sum over a smaller cube. We use this bound for the variance of block averages and for the susceptibility, and in Corollary~\ref{cor:low-pointwise} we deduce from it a first bound on $T(x)$ at distances beyond $r$ for step~(2) of the plan.

\begin{lemma}\label{lem:low-ir}
For integers $R\ge r\ge1$,
\[
 \Var^+_\beta M_R+T(Re_1)\le C\frac{\chi_T(r)}{r^2R},
 \qquad \chi_T(R)\le C(R/r)^2\chi_T(r).
\]
\end{lemma}

\emph{Idea of the proof.} The Fourier transform $S(k)$ of $T$ is nonnegative. By reflection positivity it decreases in each $|k_i|$, and its value at $(s,0,0)$ is at most a constant times its values on a small cube around zero. The average of $S$ over this cube is at most $C\chi_T(1/s)$. So $S(k)\le C\chi_T(r)(1+(r|k|)^{-2})$, and the variance of $M_R$ follows by integration. Reflections in diagonal planes show that $T$ is at least $T(Re_1)$ at order $R^3$ points of $Q_R$, so $T(Re_1)\le CR^{-3}\chi_T(R)$.

\subsection{Crossover and lower bounds}\label{ssec:low-crossover}

\begin{proposition}\label{prop:low-cross}
As $t\downarrow0$,
\[
 \liminf\frac{\log \xi'}{\log(1/t)}\ge\nu,\qquad
 \liminf\frac{\log \chi'}{\log(1/t)}\ge\gamma .
\]
For every fixed $\lambda>0$ the first integer $n\ge1$ with
$T(ne_1)\le\lambda m^2$ is $t^{-\nu+o(1)}$. For every fixed $b>0$,
uniformly in $R\ge t^{-\nu-b}$, $\Var^+_\beta M_R=o(m^2)$.
\end{proposition}

\emph{Idea of the proof.} Up to the distance $r=t^{-\nu+a}$ the model looks critical, and $m^2$ is much smaller than $A_r$. So $T(re_1)$ and $\chi_T(r)$ have the size of the critical correlations. By reflection positivity we have $T(ne_1)\le e^{-n/\xi'}$ for all $n$. Together with $\chi'\ge\chi_T(r)$ this gives the two lower bounds as $a\to0$. Lemma~\ref{lem:low-ir} gives the assertions at larger distances.

\begin{lemma}\label{lem:low-reduction}
If $\limsup_{t\downarrow0}\log\xi'/\log(1/t)\le\nu$, then
$\chi'=t^{-\gamma+o(1)}$ and the contribution of bonds at distances
at least $t^{-\nu-b}$ to $S^+(\beta_c+t)$ is smaller than every power
of $t$ for every fixed $b>0$.
\end{lemma}
\emph{Idea of the proof.} Beyond $t^{-\nu-b}$ the truncated correlations are smaller than every power of $t$, and Lemma~\ref{lem:low-ir} bounds their sum up to this distance. For the bonds we show by positive association that the covariance of two bond products is at most the sum of the truncated correlations of their spins.

\begin{corollary}\label{cor:low-pointwise}
Fix $0<\alpha_0<\nu/2$ and $r=\lfloor t^{-\nu+\alpha_0}\rfloor$.
For $|x|\ge r$ and all sufficiently small $t$,
\[
   0\le T(x)\le\min\{C r A_r/|x|,\exp(-|x|/\xi')\}.
\]
\end{corollary}
\begin{proof}
Use the axial comparison and the axial moments in the proofs of Lemma~\ref{lem:low-ir} and Proposition~\ref{prop:low-cross},
and apply Lemma~\ref{lem:low-ir} with $\chi_T(r)\le Cr^3 A_r$.
\end{proof}

\subsection{A comparison with arbitrary exterior couplings}\label{ssec:low-exterior}

This subsection and the next one prepare step (2) of the plan.
We will compare two boundary conditions through a box of homogeneous
couplings. A change at widely separated sites has to be paid for
by the responses at nearby bonds. The comparison is local, including
when some of the exterior couplings represent an applied field.

In the next lemma $a$ and $b$ are two remote vertices, for example ghosts, and $U$ and $V$ are the means of the spins if the signs at $a$ and $b$ are $++$ or $+-$. The number $D_{ij}$ measures how much the relative sign of $a$ and $b$ changes the correlation of $i$ and $j$. The lemma says that this effect on a pair at a mesoscopic distance is at most the effect on a neighboring pair, times the factor $r^{E-p}$ that one expects from the critical theory, up to small powers. It also says that the effect controls how much the ratio $V/U$ can change between the two sites. We use the lemma in Proposition~\ref{prop:low-plane-field} to pass from the response of single bonds to the response of distant spins, and Section~\ref{sec:tension} uses the same comparison for the surface tension.

\begin{lemma}\label{lem:low-relative-join}
Fix $0<\alpha_0<\nu/2$, $0<\eta_0<1/10$ and $D_0,K>0$. Set
\[
 r=\lfloor t^{-\nu+\alpha_0}\rfloor,\qquad
 s=\lfloor r^{1-3\eta_0}\rfloor .
\]
Let $\mathcal F$ be a finite zero-field ferromagnetic graph containing
$Q_{2r}$, in which each vertex strictly inside that cube has exactly
the six cubic incident edges with coupling
$\beta'\in[\beta_c+t/2,\beta_c+t]$. The exterior may be any
ferromagnetic extension through the boundary. At distinct vertices
$a,b$ outside the open cube condition the signs to be $++$ or $+-$.
Suppose both events have positive probability. Write $U_i,V_i$ for
the respective means and
\[
 D_{ij}=\langle\sigma_i\sigma_j\rangle_{++}-
            \langle\sigma_i\sigma_j\rangle_{+-}.
\]
Assume $U_i\ge r^{-D_0}$ on $Q_r$. For all small enough $t$, every
$|z|\le200s$ and every coordinate neighbor $e$ of zero,
\begin{equation}\label{eq:low-relative}
 |U_0V_z-U_zV_0|\le D_{0z}
       \le C A_r r^{E+\eta_0}D_{0e}+r^{-K}\sum_{f\subset Q_r}D_f .
\end{equation}
The sum is over unoriented nearest-neighbor bonds.
\end{lemma}

\emph{Idea of the proof.} By an identity for random currents, $D_{0z}$ is, up to a common factor, the total weight of two disjoint clusters that start at $0$ and at $z$ and end at $a$ and $b$, in either order. The left side of \eqref{eq:low-relative} is, up to the same factor, the absolute value of the difference of the weights of the two orders, and this proves the first inequality. For the second one we compare with clusters that start at the neighbors $0$ and $e$. We cut the two given clusters at a distance between $s$ and $r$, and we connect their outer parts, through two disjoint tubes, to two disjoint clusters that start at $0$ and at $e$ (Figure~\ref{fig:joining}). Let $O$ be the weight of the given pair, and let $I$ be the weight of two disjoint clusters from $0$ and $e$ to distances of order $r$, which is at least $A_rr^{-E-o(1)}$. By Proposition~\ref{prop:relative-joining} the new pair has at least the weight $cIO/A_r^2$, and this gives the factor $A_rr^E$ in \eqref{eq:low-relative}.

\begin{figure}[!t]
\centering
\begin{tikzpicture}[x=1.15cm,y=1.15cm,font=\small,every node/.style={inner sep=2pt}]
\fill[grayopen!55] (-2.3,-1.45) rectangle (2.3,1.45);
\fill[white] (-1.05,-0.8) rectangle (1.05,0.8);
\draw[grayedge] (-2.3,-1.45) rectangle (2.3,1.45);
\draw[grayedge] (-1.05,-0.8) rectangle (1.05,0.8);
\draw[ink,line width=1.3pt] plot[smooth] coordinates {(-5,0.75) (-4.5,0.95) (-4,0.7) (-3.4,0.95) (-2.9,0.75) (-2.3,0.95)};
\draw[ink,line width=1.3pt] plot[smooth] coordinates {(5,-0.7) (4.5,-0.95) (4,-0.7) (3.4,-0.95) (2.9,-0.7) (2.3,-0.9)};
\draw[ink,line width=0.9pt,dash pattern=on 2.5pt off 2pt] plot[smooth] coordinates {(-2.3,0.95) (-1.7,1.15) (-1.1,0.95) (-0.6,0.5) (-0.12,0)};
\draw[ink,line width=0.9pt,dash pattern=on 2.5pt off 2pt] plot[smooth] coordinates {(2.3,-0.9) (1.75,-1.1) (1.2,-0.95) (0.8,-0.65) (0.5,-0.45)};
\draw[greennewfill,line width=8pt] (-1.05,-0.1) -- (-1.6,0.2) -- (-2.3,0.95);
\draw[greennewfill,line width=8pt] (1.05,0.25) -- (1.75,-0.15) -- (2.3,-0.9);
\draw[greennew,line width=1.6pt] plot[smooth] coordinates {(-1.05,-0.1) (-1.4,0.12) (-1.65,0.2) (-1.95,0.6) (-2.3,0.95)};
\draw[greennew,line width=1.6pt] plot[smooth] coordinates {(1.05,0.25) (1.4,0.02) (1.75,-0.12) (2.0,-0.55) (2.3,-0.9)};
\draw[greennew,line width=1.6pt] plot[smooth] coordinates {(-0.12,0) (-0.4,-0.2) (-0.7,0.02) (-1.05,-0.1)};
\draw[greennew,line width=1.6pt] plot[smooth] coordinates {(0.12,0) (0.4,0.25) (0.7,0.1) (1.05,0.25)};
\fill[ink] (-0.12,0) circle (1.6pt) (0.12,0) circle (1.6pt) (0.5,-0.45) circle (1.6pt) (-5,0.75) circle (2pt) (5,-0.7) circle (2pt);
\node[anchor=north] at (-0.14,-0.05) {$0$};
\node[anchor=north] at (0.16,-0.05) {$e$};
\node[anchor=north] at (0.44,-0.5) {$z$};
\node[anchor=east] at (-5.05,0.75) {$a$};
\node[anchor=west] at (5.05,-0.7) {$b$};
\end{tikzpicture}
\caption{The joining estimate. We are given two disjoint clusters from $0$ to $a$ and from $z$ to $b$ (black). We cut them at distances of the same order between $s$ and $r$, drop their inner parts (dashed), and connect the outer parts through two disjoint tubes to two disjoint clusters that start at the neighbors $0$ and $e$ (green). These are the inner parts of a second pair of clusters, whose weight is bounded from below in \cite[Corollary~2.8]{GoelOrd}.}
\label{fig:joining}
\end{figure}

\setcounter{equation}{2}%

\subsection{Thermal comparison for sparse magnetic fields}\label{ssec:low-thermal}

We now consider a weak magnetic field $hX$ that acts only on $n$ small patches far from each other. If the mean spin on every patch stayed at least $m_-$ for all field strengths between $-h$ and $h$, then a change of the sign of the field would change the partition function by a factor of at least $e^{2nhm_-}$. The next proposition proves such a bound, and we use it in Lemma~\ref{lem:low-predict} to show that $X\le0$ is unlikely. We compare with a slightly smaller $\beta$, since we can control the response to the field only on average over a small interval of $\beta$. In Appendix~\ref{app:lowT} we prove the more precise bound \eqref{eq:low-average}, from which it follows.

\begin{proposition}\label{prop:low-plane-field}
Use $r,\alpha_0,\eta_0$ of Lemma~\ref{lem:low-relative-join},
fix $0<\kappa<1/10$ and put $l=\lfloor r^{1-2\kappa}\rfloor$.
Fix $C_0,C_1,C_2\ge1$ and choose $H\ge H_0(C_0,C_1)$ sufficiently
large. Suppose $n$ centers $z_i$ are separated by at least $H r$, with
\begin{equation}\label{eq:low-sparse}
 \#\{i:z_i\in Q_R(y)\}\le C_0(1+R/(Hr))\qquad(R\ge1,\ y\in\Z^3),
\end{equation}
and let $\pi_i$ be
probabilities supported in $Q_{C_1 r}(z_i)$
satisfying $G_\beta(\pi_i,\pi_i)\le C_2 A_l$ at
$\beta=\beta_c+t$. Put $X=\sum_i\sigma(\pi_i)$ with $\sigma(\pi)=\sum_z\pi(z)\sigma_z$,
$\beta_-=\beta-t^{1+a}$, $m_-=m_+(\beta_-)$, with $a>0$ fixed.
\setcounter{equation}{4}%
Let $b>0$, and suppose that $a,\alpha_0,\eta_0,\kappa$
are sufficiently small in terms of $b$. If
$0<h\sqrt{A_l}\le t^b$, then uniformly in $n$, $h$, the centers $z_i$ and the measures $\pi_i$,
\begin{equation}\label{eq:low-field-odds}
 \log\frac{\langle e^{hX}\rangle^+_\beta}
                {\langle e^{-hX}\rangle^+_\beta}
       \ge 2nh m_- (1-o(1)).
\end{equation}
\end{proposition}

\emph{Idea of the proof.} Let $U$ and $V$ be the means of the spins in the fields $hX$ and $-hX$, and write $V(\pi)=\sum_z\pi(z)V_z$. The logarithm on the left side of \eqref{eq:low-field-odds} is the integral over $-h\le q\le h$ of the mean of $X$ in the field $qX$. This mean is nondecreasing in $q$, so the logarithm is at least $2h$ times the mean at $q=-h$, which is $\sum_iV(\pi_i)$. We always have $U\ge m_-$. So we have to show that the response $U-V$ to the sign of the field is much smaller than $m_-$ on average over the patches, and it is enough to do this at one $\beta'$ in the interval, because the logarithm is nondecreasing in $\beta'$. Its derivative in $\beta'$ is the sum over all bonds of the responses $D_f$ from Lemma~\ref{lem:low-relative-join}. Since the logarithm is at most $Cnh\sqrt{A_l}$, these bond responses are small on average over the interval. It remains to pass from bonds to patches. A local estimate compares each patch with its neighborhood. Then we follow random rays from the neighborhood of a patch out to infinity, where the response vanishes. By Lemma~\ref{lem:low-relative-join} the ratio $V/U$ changes along each step of a ray by at most a multiple of the bond responses nearby, and since the patches are sparse, no bond is used too often.

\setcounter{equation}{6}%
\subsection{The upper bound under a condition on the magnetization}\label{ssec:low-upper}

We now prove the upper bound for $\xi'$ under a condition on the magnetization. In Section~\ref{ssec:low-chessboard} we show that the condition always holds for small $t$.

Write $m(t)=m_+(\beta_c+t)$, and $L_\xi=1+\log(2+\xi')$ with $\xi'=\xi'(\beta_c+t)$, finite by \cite[Theorem~1.1]{DCGR}.

The lower bounds in Theorem~\ref{thm:B} hold by Proposition~\ref{prop:low-cross}, and by Lemma~\ref{lem:low-reduction} it remains to bound $\xi'$ from above. For $a>0$ consider the condition
\begin{equation}\label{eq:low-M}
m\bigl(t-t^{1+a}\bigr)\ \ge\ \tfrac23\,m(t).
\end{equation}
We need it because Proposition~\ref{prop:low-plane-field} gives a bound with the magnetization at the smaller parameter $t-t^{1+a}$, and the argument works if twice this magnetization is larger than $m(t)$ by a fixed factor. So any fixed constant in $(1/2,1)$ may replace $2/3$.

\setcounter{theorem}{7}%
\begin{proposition}\label{prop:low-conditional}
For every $b>0$ there are $a,\alpha_0,\kappa,\eta_0>0$ and $C,t_0>0$ such that, with $r=\lfloor t^{-\nu+\alpha_0}\rfloor$, $l=\lfloor r^{1-2\kappa}\rfloor$,
every $t<t_0$ satisfying \eqref{eq:low-M} obeys
\[
\frac{\xi'(\beta_c+t)}{L_\xi}\ \le\ C\,r\,t^{-b}\,\frac{\sqrt{A_l}}{m(t)}\ =\ t^{-\nu-b+\alpha_0-\Delta[\alpha_0+2\kappa(\nu-\alpha_0)]+o(1)} .
\]
\end{proposition}

\subsubsection{Prediction from sparse patches}
We begin with step (2) of the plan. Call a finite family of centers $z_1,\dots,z_n$ \emph{sparse} if it satisfies the separation and counting condition \eqref{eq:low-sparse}
of Proposition~\ref{prop:low-plane-field} with an absolute $C_0$ and $H\ge H_0(C_0,C_1)$ large ($C_1$ fixed first). On each $Q_{C_1r}(z_i)$ let $\pi_i$ be a probability measure of
spin energy $G_\beta(\pi_i,\pi_i)\le C_2A_l$, and put $X=\sum_i\sigma(\pi_i)$, $\sigma(\pi)=\sum_z\pi(z)\sigma_z$.

\begin{lemma}\label{lem:low-predict}
Assume \eqref{eq:low-M}. For a sparse family and $h=t^b/(\sqrt{A_l}L_\xi)$,
\[
\mathbb P^+_{\beta_c+t}(X\le0)\le\exp\bigl\{-c\,n\,h\,m(t)\bigr\}.
\]
\end{lemma}

\begin{proof}
\emph{Field odds.} Since $h\sqrt{A_l}=t^b/L_\xi\le t^b$, Proposition~\ref{prop:low-plane-field}, \eqref{eq:low-field-odds}, gives
\[
\log\langle e^{hX}\rangle^+_{\beta_c+t}-\log\langle e^{-hX}\rangle^+_{\beta_c+t}\ \ge\ 2nhm_-(1-o(1)),\qquad m_-=m(t-t^{1+a}),
\]
with $a,\alpha_0,\kappa,\eta_0$ small in terms of $b$.

\emph{Positive-field cost.} By the GHS inequality \cite{GHS70}, $\log\langle e^{hX}\rangle^+\le nhm(t)+\frac12h^2\Var^+X$. By Corollary~\ref{cor:low-pointwise},
$T(x)\le\min\{CrA_r/|x|,\,e^{-|x|/\xi'}\}$ for $|x|\ge r$. The diagonal terms of $\Var^+X$ cost $CnA_l$; each dyadic shell of
distances up to $(2+\xi')^2r$ costs $CA_r$ per patch by \eqref{eq:low-sparse}, and there are $O(L_\xi)$ such shells; the exponential tail beyond is
$o(A_l)$ uniformly in $\xi'$. So $\Var^+X\le CnA_lL_\xi$ and $h\Var^+X/n\le Ct^b\sqrt{A_l}=o(m(t))$. Therefore
\[
\log\langle e^{-hX}\rangle^+\le nh\bigl\{m(t)-2m_-(1-o(1))+o(m(t))\bigr\}\le-(2\vartheta-1-o(1))\,nhm(t)
\]
by \eqref{eq:low-M} with constant $\vartheta=2/3$ (any $\vartheta\in(1/2,1)$ works), and Markov's inequality gives the claim. This is the only
place where \eqref{eq:low-M} enters.
\end{proof}

\subsubsection{Capacity along a single current}

This is step (1) of the plan. We work at $\beta=\beta_c+t$ in a large free box $\mathbb F$, which we choose in Appendix~\ref{app:lowT}, and we write $G=G_{\mathbb F}$ for its pair correlation. The capacity of a set $W$ of sites is defined by
\[
 {\rm cap}(W)^{-1}=\min_\pi G(\pi,\pi),
\]
where $\pi$ runs over the probabilities on $W$, and ${\rm cap}(\varnothing)=0$. So $W$ has a large capacity if some average of the spins on $W$ has a small second moment. A cube of side $l$ has a capacity of order $1/A_l$. Let $D$ be the cluster of $0$ in a single current with sources $0,x$. We tile the lattice by cubes of side $r$, and we call a visited cube \emph{deficient} if the part of $D$ in its $3r$-neighborhood has capacity less than $c/A_l$. Here $l=\lfloor r^{1-2\kappa}\rfloor$ is smaller than $r$ by a small power, so that there are order $\log r$ scales between $l$ and $r$, and the proof uses these scales.

\begin{lemma}\label{lem:low-capacity}
For every $P$ there is $c=c(P,\kappa)>0$ such that for any $k$ prescribed mutually $20r$-separated cubes meeting $Q_{|x|+O(r)}$, at distance at
least $3r$ from $0$ and $x$,
\[
G_{\mathbb F}(0,x)\,\mathbb P^{0x}_{\mathbb F}(\text{all $k$ cubes visited and deficient})\le r^{-Pk}.
\]
\end{lemma}

\emph{Idea of the proof.} In each of the $k$ cubes we fix one site that $D$ visits. There are at most $r^{3k}$ choices, and this factor will do no harm. Around each of these sites we take disjoint shells at scales $v$ between $l$ and $r^{1-\kappa}$. There are order $\log r$ of them around each site, so altogether we have $n\asymp k\log r$ shells. We add an independent vacuum to the current and let $\mathcal C\supset D$ be the cluster of $0$ in the sum. We say that $\mathcal C$ fills a shell if it has order $v^3A_v$ sites there and these sites are well spread. The proof has two parts.

First we show that the event that $\mathcal C$ contains the $k$ sites, but fills fewer than three quarters of the shells, has at most the marked mass $e^{-Bn}$, with $B$ as large as we like. To see why few sites are unlikely, we place random marks in the shell, with a density so small that they miss a set with few sites with at least a constant probability, and we delete all clusters of two independent vacua that meet a mark. A typical cluster that crosses the shell has order $v^3A_v$ sites there, so it contains many marks and is deleted, and after this it is hard to cross the shell. So each shell in which $\mathcal C$ has few sites costs a constant factor, and this factor is as small as we like if we choose the meaning of ``few'' accordingly.

Now suppose that $D$ has a small capacity near each of the $k$ sites. Given $D$, a site $z$ belongs to $\mathcal C$ with at most the probability that the cluster of $z$ in two independent vacua meets $D$. We sum this over the sites $z$ of a shell at which the potential of $D$ is small (the sum of $G(z,\cdot)$ against the minimizing probability, times the capacity), and we obtain much less than $v^3A_v$. The potential is large only at few sites, and if the sites of $\mathcal C$ are well spread, then at most half of them can lie there. So with probability at least $3/4$ at least half of the shells are not filled. By the first part this event has at most a marked mass of order $e^{-Bn}$, and this is smaller than $r^{-Pk}$, also after the sum over the choices of the sites, if $B$ is large.

Now we choose the cubes for step (1) of the plan. The cluster $D$ connects $0$ to $x$, so it visits at least order $|x|/r$ cubes, but it could visit many deficient ones, or its other cubes could be crowded together.

\setcounter{theorem}{21}%

\begin{lemma}\label{lem:low-extract}
Let $d=|x|_\infty/r$. Outside marked mass $Ce^{-cd}$, the cluster $D$ contains non-deficient visited cubes forming a family of at least $c_Hd$
centers which is sparse in the sense of \eqref{eq:low-sparse}.
\end{lemma}

\emph{Idea of the proof.} If the non-deficient cubes were few or crowded together, then we could cover them by larger cubes whose sides, in units of $r$, add up to a small multiple of $d$. Outside of these, a path in $D$ from $0$ to distance $|x|$ would visit order $d$ deficient cubes, and by Lemma~\ref{lem:low-capacity} the marked mass of this event is at most $r^{-cPd}$ for each choice of the path. There are at most $C^d$ choices, so the sum over all of them is still exponentially small.

\begin{proof}[Proof of Proposition~\ref{prop:low-conditional}]
Fix $x$. We use \eqref{eq:low-prediction}.
Here the exceptional set is that of Lemma~\ref{lem:low-extract}. For the other clusters we build $X_D$ from the equilibrium measures $\pi_i$ on the parts of $D$ in the selected cubes
of this lemma, with the patch radius enlarged by a fixed factor. Their energies are at most $CA_l$, since the cubes are not deficient and, by the choice of $\mathbb F$ in
Appendix~\ref{app:lowT}, the correlations of $\mathbb F$ on these patches are very close to those of the infinite lattice. So Lemmas~\ref{lem:low-predict} and~\ref{lem:low-extract} give
\[
T(x)\le Ce^{-cd}+C\exp\Bigl\{-\frac{c\,d\,t^b\,m(t)}{\sqrt{A_l}\,L_\xi}\Bigr\}.
\]
Taking axial rates gives the displayed bound; its exponent follows from $A_l=l^{-p+o(1)}$, $l=r^{1-2\kappa}$, $r=t^{-\nu+\alpha_0}$ and
$m(t)=t^{\nu\Delta+o(1)}$.
\end{proof}

\setcounter{theorem}{23}\setcounter{equation}{9}%
\subsection{The magnetization does not jump}\label{ssec:low-chessboard}

We first give a weaker sign prediction bound that needs no regularity
of the magnetization. It will give an error smaller than any power
at one polynomial distance. This controls the influence of a plus
boundary at that distance and proves \eqref{eq:low-M}. We can then
use the exponential bound of Proposition~\ref{prop:low-conditional}. The weaker bound alone is not enough for Theorem~\ref{thm:B}. It contains a
factor that grows with the number of patches, so it gives no exponential rate as $|x|\to\infty$.

Fix $0<\alpha_0<\nu/2$ and $r=\lfloor t^{-\nu+\alpha_0}\rfloor$.

In the proof of Lemma~\ref{lem:low-dipole} below, reflections turn a pair of neighboring blocks into a family of slabs, and we remove the bonds between the slabs. So we first need a bound for a slab with free boundary. We use it at each integer width $2q$ with $1\le q\le r$.

\begin{lemma}[Free slabs]\label{lem:low-slab}
Fix $0<\alpha_0<\nu/2$ and put $r=\lfloor t^{-\nu+\alpha_0}\rfloor$, $\beta=\beta_c+t$. There are constants $C,c>0$ and $C_0$ such that the
following holds for all sufficiently small $t$. Let $1\le q\le r$ and $1\le h\le 2q+1$ be integers, let $\Lambda\subset\Z^2$ be finite, and let
$S$ be a graph obtained from the box $\{1,\dots,h\}\times\Lambda$ by deleting sites or bonds and by lowering couplings to values in $[0,\beta]$.
Let $\langle\cdot\rangle_S$ be the zero-field Ising measure on $S$ with free boundary. Write $d_\parallel(x,y)$ for the maximum-norm distance of
the last two coordinates. Then for $x,y\in S$,
\begin{align}
 \langle\sigma_x\sigma_y\rangle_S&\le C A_q\,e^{-c\,d_\parallel(x,y)/q}\qquad(d_\parallel(x,y)\ge C_0q),\label{eq:slab-decay}\\
 \sum_{y\in S}\langle\sigma_x\sigma_y\rangle_S&\le C q^3A_q .\label{eq:slab-row}
\end{align}
\end{lemma}

\emph{Idea of the proof.} We ask how much the spins near $x$ can influence a spin far away in the slab. The usual argument sums over all sites of a layer that separates them (the Simon--Lieb inequality), and here this sum is not small. Instead we fix a large integer $K$ and divide the sites at lateral distance $Kq$ from $x$ into $O(K)$ patches of radius $q$, which reach through the whole height of the slab. By \cite[Theorem~2.5(iv)]{GoelOrd} the influence on one patch is at most $CK^{-p_-}$, whatever the spins on the other patches are. Since $p_->1$, the total influence is at most $CK^{1-p_-}$, and this is less than $1/2$ if $K$ is large. We repeat the argument from each patch, so the influence loses a factor two over each distance $Kq$. The factor $A_q$ in \eqref{eq:slab-decay} is the product of two factors $\sqrt{A_q}$, one for the single spin at each end.

Remark~\ref{rem:low-slab} in Appendix~\ref{app:lowT} comments on the uniformity of these bounds. We use \eqref{eq:slab-row} with $h=2q$.

\setcounter{theorem}{25}%

\subsubsection{A bound for neighboring block differences}

For $q\ge1$ let $Y_z^{(q)}$ denote the average spin on the cell
$qz+\{0,\ldots,q-1\}^3$. Use positively oriented coordinate bonds
$e=(z,z')$ of the grid of cells.

The next lemma says that differences of neighboring block averages fluctuate at most like independent Gaussian variables with variances of order $A_q$. The magnetization cancels in these differences, and this is why the weaker sign prediction in Proposition~\ref{prop:low-sign-first} needs no condition on it.

\begin{lemma}\label{lem:low-dipole}
If $1\le q\le r$, then for any finitely supported real coefficients $a_e$,
\[
 \left\langle\exp\left\{\sum_{e=(z,z')}a_e
        (Y_z^{(q)}-Y_{z'}^{(q)})\right\}\right\rangle_\beta^+
   \le 2\exp\left\{C A_q\sum_e a_e^2\right\}.
\]
\end{lemma}

\emph{Idea of the proof.} The field in the exponent has total sum zero on each pair of neighboring blocks. By the chessboard estimate we may copy one such pair over the whole torus by reflections, and we obtain slabs of width $2q$. The field is constant on each slab, and its sign alternates from slab to slab. We need an upper bound for the ratio of the partition functions with and without the field. By the inequality of \cite{DSS} this ratio can only increase if we remove all bonds between slabs of opposite sign. On each of the remaining free slabs we use the bound \eqref{eq:slab-row} for the susceptibility.

\setcounter{equation}{16}%

\subsubsection{From block differences to a sign test}

\begin{proposition}\label{prop:low-sign-first}
Let $1\le l\le r$ and let $\pi_i$, $1\le i\le n$, be probabilities
supported in $Q_{C_1r}(z_i)$ with $G_\beta(\pi_i,\pi_i)\le C_2 A_l$.
Assume only $\#\{i:z_i\in Q_R(y)\}\le C_0(1+R/r)$ for $R\ge1$
and $y\in\Z^3$. With $X=\sum_i \sigma(\pi_i)$ and
$J_n=1+\log r+\log(2+n)$, we have for every real $h$
\begin{align}
 \langle e^{h(X-nm)}\rangle^+_\beta
      &\le 2\exp\{C h^2 n A_l J_n^2\},\label{eq:low-centered}\\
 \Prob^+_\beta(X\le0)
      &\le 2\exp\{-c n m^2/(A_l J_n^2)\}.\label{eq:low-weak-sign}
\end{align}
\end{proposition}

\emph{Idea of the proof.} We replace the measure $\sum_i\pi_i$ step by step by its averages over cubes of side $1,2,4,\dots$, until the average spin over a cube is close to $m$. Each step is a sum of differences of neighboring block averages, so Lemma~\ref{lem:low-dipole} bounds its exponential moment, and we combine the steps with H\"older's inequality. The number of scales that matter gives the factor $J_n$.

\subsubsection{Prediction at a polynomial distance}

\begin{lemma}\label{lem:low-poly}
For every $\epsilon>0$, $\theta>\nu+\epsilon$ and $M>0$, for all
sufficiently small $t>0$,
\[
  \sup_{t^{-\nu-\epsilon}\le |x|\le t^{-\theta}} T(x)\le t^M .
\]
\end{lemma}

\emph{Idea of the proof.} We use \eqref{eq:low-prediction} as in the proof of Proposition~\ref{prop:low-conditional}, but with the sign prediction \eqref{eq:low-weak-sign}, which needs no condition. At distances $|x|\ge t^{-\nu-\epsilon}$ the number of cubes is at least $t^{-\epsilon}$, while $m^2/A_l$ is a power of $t$ with an exponent as close to zero as we like, and $J_n$ is only of order $\log(1/t)$. So the error is smaller than every power of $t$. The factor $J_n$ in \eqref{eq:low-weak-sign} grows with the distance, so we obtain no exponential rate as $|x|\to\infty$, and for this we need Proposition~\ref{prop:low-conditional} as well.

\subsubsection{Local heating and magnetization regularity}

Now we prove \eqref{eq:low-M}, in a stronger form. We compare the magnetization at two temperatures by lowering the couplings only in a cube of radius $B$, slightly larger than $t^{-\nu}$. By Lemma~\ref{lem:low-poly} the spins outside this cube have almost no influence on the mean at $0$. Inside the cube we differentiate, and the covariances of $\sigma_0$ with the bond products are so small that the total change is of smaller order than $m(t)$.

\begin{proposition}\label{prop:low-regular}
For every fixed $a>0$, as $t\downarrow0$,
\[
 \frac{m(t-t^{1+a})}{m(t)}=1-o(1).
\]
\end{proposition}

\begin{proof}
We set $u=t-t^{1+a}$ and $B=\lceil t^{-\nu-a/5}\rceil$. Let $p_B(u)$ be the mean at zero at inverse temperature $\beta_c+u$ with all sites of $\partial Q_B$ fixed plus, and let $T_u$ be the infinite plus covariance at that inverse temperature. We first show that
\begin{equation}\label{eq:low-pins}
 0\le p_B(u)-m(u)\le\sum_{z\in\partial Q_B}T_u(z).
\end{equation}
To see this, we impose the pins one at a time in a larger plus box. When we fix $z$, the mean changes by the covariance of $\sigma_0$ and $\sigma_z$ at this stage, divided by $1+\langle\sigma_z\rangle$. The mean is nonnegative, and by the GHS inequality \cite{GHS70} the covariance is at most the one before any pins. After all the pins the inner law is exactly the plus box law, and we obtain \eqref{eq:low-pins} when we take the outer volume to infinity. By Lemma~\ref{lem:low-poly} at $u$, with $\epsilon=a/6$ and any $\theta>\nu+a/5$, the right-hand side of \eqref{eq:low-pins} is smaller than every power of $t$.

We now start from the infinite plus state at $\beta_c+t$ and lower the couplings of all bonds with both endpoints in $Q_B$ by $t^{1+a}$. The final mean at zero is at most $p_B(u)$, since it can only increase when we impose the plus shell. At each stage we obtain the law from the plus state if we multiply its density by a positive function of finitely many bond products, which is even under a flip of all spins. We bound the change of the mean by differentiating, and by summing the covariances of $\sigma_0$ with the changed bond products.

Next we choose a new $\alpha_0>0$ sufficiently small in terms of $a$, set $r=\lfloor t^{-\nu+\alpha_0}\rfloor$, and fix a small $\epsilon_0>0$. For a bond $f$ at distance $j$ from zero, raised to at least one, we put $v=\min(j,r)$, and we claim that, uniformly on the interpolation,
\[
    |\Cov(\sigma_0,B_f)|\le C v^{-E+\epsilon_0}\sqrt{A_v}.
\]
Here the factor $v^{-E+\epsilon_0}$ comes from the best prediction of the bond by the spins at distance $v$, and the factor $\sqrt{A_v}$ bounds the influence of the spins at distance $v$ on $\sigma_0$. We prove this bound in Appendix~\ref{app:lowT}.

By \cite[Theorem~2.1(1)]{DCT} we have $m(t)\ge c\,t^{1/2}$. Together with $m(t)^2=t^{\nu p+o(1)}$ this gives $\nu p\le1$, that is, $E\le3-2\Delta$. Since $3-E=1/\nu\ge p>1>p_+/2$ by \cite[(1.3)]{Goel}, we have $3-E+\epsilon_0>p_+/2$, so the dyadic sum for $j\le r$ is dominated by its largest scale. We therefore bound the total change in the central mean by
\[
 C t^{1+a}\left(r^{3-E+\epsilon_0}\sqrt{A_r}
                   +B^3 r^{-E+\epsilon_0}\sqrt{A_r}\right).
\]
After division by $m(t)$ this is at most $t^{2a/5-\alpha_0(E+\Delta)-(\nu-\alpha_0)\epsilon_0+o(1)}$, which vanishes for our choices. So $m(t)\le p_B(u)+o(m(t))=m(u)+o(m(t))$, and monotonicity gives the other inequality.
\end{proof}

\begin{theorem}\label{thm:low-allt}
As $t\downarrow0$,
\[
 \xi'(\beta_c+t)=t^{-\nu+o(1)},\qquad
 \chi'(\beta_c+t)=t^{-\gamma+o(1)} .
\]
\end{theorem}
\begin{proof}
Proposition~\ref{prop:low-regular} supplies \eqref{eq:low-M} for
each fixed $a>0$ at every sufficiently small $t$. Now apply
Proposition~\ref{prop:low-conditional}. It bounds $\xi'/L_\xi$ with
$L_\xi=1+\log(2+\xi')$, and this logarithm changes the bound for $\xi'$ only by a
factor $t^{-o(1)}$. Taking the exponent losses arbitrarily small gives the
upper exponent $\nu$ for $\xi'$. Proposition~\ref{prop:low-cross}
and Lemma~\ref{lem:low-reduction} finish the proof.
\end{proof}

\section{The surface tension}\label{sec:tension}

\subsection{Definition and statement}
For integers $L,K\ge2$ let $\Lambda=\Lambda_{L,K}=\{-L,\dots,L\}^2\times\{-K,\dots,K\}$, let $\partial\Lambda$ be the set of its sites with
$|x_1|=L$, $|x_2|=L$ or $|x_3|=K$, and let the bonds of $\Lambda$ be the nearest-neighbor pairs in $\Lambda$ not contained in $\partial\Lambda$
(bonds between two fixed spins are omitted). For $\omega\in\{\pm1\}^{\partial\Lambda}$ let $Z^\omega_{L,K}(\beta)$ be the
partition function with $\sigma=\omega$ on $\partial\Lambda$. Write $+$ for the all-plus condition and $\pm$ for the split condition
$\omega_x=+1$ if $x_3>0$, $\omega_x=-1$ if $x_3\le0$. Put
\[
F_{L,K}(\beta)=\log Z^+_{L,K}(\beta)-\log Z^\pm_{L,K}(\beta),\qquad
\tau(\beta)=\lim_{L\to\infty}\lim_{K\to\infty}\frac{F_{L,K}(\beta)}{(2L)^2}.
\]
We call the two faces $x_3=\pm K$ the caps, and the place between the layers $x_3=0$ and $x_3=1$, where the split condition changes its sign, the seam.
The limit exists by Lemma~\ref{lem:tension-exists} below, and in Appendix~\ref{app:tension} we check that $\tau$ agrees with the surface tension of \cite[(8.5)--(8.6)]{AizIII}. Hence $\tau(\beta)>0$ if and only if $\beta>\beta_c$ \cite[Theorem~8.2, (8.9)]{AizIII}, a result of
Lebowitz and Pfister \cite{LP}; monotonicity of the surface tension in the couplings goes back to \cite[Theorem~1]{BLP}.

\begin{theorem}[Widom's surface-tension law]\label{thm:tension}
As $t\downarrow0$, $\tau(\beta_c+t)=t^{2\nu+o(1)}$; that is, $\log\tau(\beta_c+t)/\log t\to2\nu=(d-1)\nu$ with $d=3$.
\end{theorem}

This is Widom's prediction $\mu=(d-1)\nu$ \cite{Widom65surf}. Theorem~\ref{thm:tension} follows from Propositions~\ref{prop:tension-upper}
and~\ref{prop:tension-lower}: the first gives $\tau(\beta_c+t)\le C_at^{2\nu-2a}$ for every $a\in(0,\nu/2)$, hence, dividing by $\log t<0$,
$\liminf_{t\downarrow0}\log\tau/\log t\ge2\nu-2a$ for every such $a$; the second gives $\limsup_{t\downarrow0}\log\tau/\log t\le2\nu$.

\begin{remark}[Earlier bounds and a consistency check]\label{rem:tension-consistency}
By \cite[Theorem~8.2, (8.8)]{AizIII} we have $\tau(\beta)\le2\beta M(\beta)^2$, and $d\tau/d\beta\ge2M(\beta)^2$ in the weak sense. Since $M(\beta_c+s)=s^{\nu\Delta+o(1)}$
\cite[Theorem~1.1]{GoelOrd}, this gives $t^{1+2\nu\Delta+o(1)}\le\tau(\beta_c+t)\le t^{2\nu\Delta+o(1)}$. With Proposition~\ref{prop:tension-upper} this forces
$2\nu\le1+2\nu\Delta$, that is $E\le1+2\Delta$, a rigorous constraint on the critical data. The
inequality $\nu p\le1$, that is $E\le3-2\Delta$, obtained in the proof of Proposition~\ref{prop:low-regular}, is stronger since $\Delta>1/2$. So the exponent $2\nu$ lies strictly between $2\nu\Delta$ and $1+2\nu\Delta$.
\end{remark}

\subsection{Two ghosts}\label{ssec:tension-ghosts}
Let $\mathcal F=\mathcal F_{L,K}$ be the finite graph obtained from $\Lambda$ by identifying all sites of $\partial\Lambda$ with $x_3>0$ to one
vertex $g_+$ and all sites of $\partial\Lambda$ with $x_3\le0$ to one vertex $g_-$, keeping every bond of $\Lambda$ with its multiplicity.
Let $\langle\cdot\rangle$ be the zero-field Ising measure on $\mathcal F$ at coupling $\beta$, $\rho=\langle\sigma_{g_+}\sigma_{g_-}\rangle$, and write
$\langle\cdot\rangle^{+}$, $\langle\cdot\rangle^{\pm}$ for the measures of $\Lambda$ with boundary conditions $+$, $\pm$. Summing over the two ghost
spins gives $Z_{\mathcal F}=2(Z^++Z^\pm)$, $\rho=(Z^+-Z^\pm)/(Z^++Z^\pm)$, hence
\begin{equation}\label{eq:tension-F}
F_{L,K}=\log\frac{1+\rho}{1-\rho}\ \ge0,\qquad
F'_{L,K}=\sum_{e=\{i,j\}}D_{ij},\qquad
D_{ij}=\langle\sigma_i\sigma_j\rangle^+-\langle\sigma_i\sigma_j\rangle^\pm=\frac{2V_{ij}}{1-\rho^2},
\end{equation}
where $V_{ij}=\Cov(\sigma_i\sigma_j,\sigma_{g_+}\sigma_{g_-})\ge0$ by Griffiths' second inequality, and the sum runs over the bonds of $\Lambda$.
(For the last identity we condition on $Y=\sigma_{g_+}\sigma_{g_-}$, which is $\pm1$ with probability $(1\pm\rho)/2$, and obtain
$\Cov(X,Y)=\frac12(1-\rho^2)(\langle X\mid Y{=}1\rangle-\langle X\mid Y{=}{-}1\rangle)$.) Since $F$ is increasing in $\rho$, and $\rho$ is nondecreasing in every coupling (Griffiths), $F$ is nondecreasing in every
coupling, including infinite ones.

\begin{lemma}[Height monotonicity, cf.\ {\cite[Theorem~1]{BLP}}]\label{lem:tension-height}
$F_{L,K+1}\le F_{L,K}$. Hence $\tau(\beta)\le\limsup_{L}F_{L,K}(\beta)/(2L)^2$ for every fixed $K$.
\end{lemma}

The reason is that $F_{L,K+1}$ can only increase if we fix the two layers $x_3=\pm K$, and then it becomes $F_{L,K}$.

\begin{lemma}[Existence]\label{lem:tension-exists}
For integers $a,b\ge2$ let $F_K(a,b)$ be defined as $F_{L,K}$, but with horizontal section $\{0,\dots,a\}\times\{0,\dots,b\}$ (so that
$F_{L,K}=F_K(2L,2L)$ up to translation). Then $f(a,b)=\lim_{K\to\infty}F_K(a,b)$ exists, and $f(a,b)/(ab)$ converges as $a,b\to\infty$
jointly. In particular the limit defining $\tau$ exists, and it does not depend on the ratio of the two sides of the section.
\end{lemma}

We prove the lemma in Appendix~\ref{app:tension} by a subadditivity argument.

\subsection{The upper bound}

\begin{proposition}\label{prop:tension-upper}
For every $a\in(0,\nu/2)$ there are $C,t_0>0$ such that $\tau(\beta_c+t)\le C\,r^{-2}\le 4C\,t^{2\nu-2a}$ for $0<t<t_0$, where $r=\lfloor t^{-\nu+a}\rfloor$.
\end{proposition}

\emph{Idea of the proof.} The surface tension only increases if we replace the box by a slab whose height is of order $r$. In this slab we fix the spins of the top layer one patch after the other, where each patch has diameter $r$. Whatever the earlier patches are, a change of the signs at the bottom changes the probability that all spins of the next patch are plus by at most a constant factor. So each patch costs at most a constant, and there are of order $(L/r)^2$ patches.

\subsection{The lower bound}
\emph{Idea of the proof of Proposition~\ref{prop:tension-lower}.} We differentiate $F_{L,K}$ in $\beta$. By \eqref{eq:tension-F} the derivative is the sum over all bonds of the responses $D_e$ to the change of the boundary condition. Let $g$ be the mean of a spin for the split condition, divided by its mean for the plus condition. Along each vertical column $g$ changes from $-1$ near the bottom to $+1$ near the top, and by Lemma~\ref{lem:tension-masses} the response of two spins of the column is at least $M(\beta)^2$ times the difference of their values of $g$. So the pairs at vertical distance $s$ in one column have together a response of at least about $2sM(\beta)^2$. By Proposition~\ref{prop:tension-local}, which is another case of the joining estimate, the response of such a pair is at most about $A_rr^E$ times the response of a single bond. Hence the derivative per unit area is at least about $sM(\beta)^2/(A_rr^E)$. If we ignore small powers of $r$, then $s$ is $r=t^{-\nu}$ and $M(\beta)^2$ is $r^{-p}$, like $A_r$, so this is $r^{1-E}$. Now we integrate over an interval of length $t/2$. Since $t=r^{-(3-E)}$, we obtain $r^{1-E}r^{-(3-E)}=r^{-2}=t^{2\nu}$, as Widom's law says.

Throughout, $p=2\Delta$ and $A_n$ is the critical two-point scale of \cite[(1.3)]{Goel}, $A_n=n^{-p+o(1)}$; recall $p<E$
\cite[Theorem~1.1]{Goel} (see \cite[Remark~2.12]{GoelOrd}). $M(\beta)=\langle\sigma_0\rangle^+_\beta$ is the spontaneous magnetization, which is
nondecreasing in $\beta$ and satisfies $M(\beta_c+t)=t^{\nu\Delta+o(1)}$ \cite[Theorem~1.1(i)]{GoelOrd}. Fix $0<\alpha_0<\nu/4$ and $0<{\eta_0}<1/10$, and put
\[
r=\lfloor t^{-\nu+\alpha_0}\rfloor,\qquad s=\lfloor r^{1-3{\eta_0}}\rfloor,\qquad \beta\in[\beta_c+t/2,\beta_c+t].
\]
All constants below are uniform in $\beta$ in this interval for small $t$. We also fix the boundary margin $w=2r+1$, which does not depend on $L$, $K$ and $\beta$.

For sites $i$ of $\Lambda\setminus\partial\Lambda$ put $m_i=\langle\sigma_i\rangle^+\ge M(\beta)$ (the plus box dominates the plus state),
$v_i=\langle\sigma_i\rangle^\pm$ and $g_i=v_i/m_i\in[-1,1]$. As in \cite[(1.7)--(1.8)]{Goel} we write $M_{\mathcal F}(i,k;j,l)$ for the total weight of two disjoint clusters of random currents, one with the marks $i,k$ and the other with the marks $j,l$.

\begin{lemma}[Disjoint masses]\label{lem:tension-masses}
$D_{ij}\ge m_im_j|g_i-g_j|$.
\end{lemma}

\begin{proof}
Conditioning on the ghosts gives $G(i,g_+)=\frac12[(1+\rho)m_i+(1-\rho)v_i]$ and $G(i,g_-)=\frac12[(1+\rho)m_i-(1-\rho)v_i]$, where
$G=\langle\sigma\sigma\rangle$ on $\mathcal F$. With $M_1=M_{\mathcal F}(i,g_+;j,g_-)$ and $M_2=M_{\mathcal F}(i,g_-;j,g_+)$,
\cite[(1.8)]{Goel} gives $M_1+M_2=V_{ij}$, and the two versions of \cite[(3.1)]{GoelOrd} give
$M_1-M_2=G(i,g_+)G(j,g_-)-G(i,g_-)G(j,g_+)=\frac12(1-\rho^2)m_im_j(g_i-g_j)$. Both masses are nonnegative, so
$V_{ij}\ge\frac12(1-\rho^2)m_im_j|g_i-g_j|$; now use \eqref{eq:tension-F}.
\end{proof}

The next lemma says that the square root of $V_{ij}/(m_im_j)$ is a distance. So we can go from $u$ to $v$ along a path in a cube, and we can bound $V_{uv}$ by a power of $r$ times the sum of the $V_e$ over the bonds of the cube. This is how the sum $P_x$ of the bond responses in a cube controls all error terms below.

\begin{lemma}[Hilbert distance]\label{lem:tension-hilbert}
$d(i,j)=\sqrt{V_{ij}/(m_im_j)}$ satisfies the triangle inequality. Consequently, for a bulk point $x$, with
$P_x=\sum_{e\subset Q_r(x)}V_e$,
\begin{equation}\label{eq:tension-sumbound}
V_{uv}\le6rM(\beta)^{-2}P_x\qquad(u,v\in Q_r(x)),
\end{equation}
and $M(\beta)\ge r^{-2}$ for small $t$.
\end{lemma}

We prove the lemma in Appendix~\ref{app:tension}. The next proposition corresponds to Lemma~\ref{lem:low-relative-join}, and it is the main step of the lower bound.

\begin{proposition}[Relative local comparison]\label{prop:tension-local}
There is $C$ such that for all small $t$, every $L,K$ and every site $x$ at distance at least $w=2r+1$
from $\partial\Lambda$, with $y=x+se_3$,
\begin{equation}\label{eq:tension-star}
V_{x,y}\le CA_rr^{E+{\eta_0}}V_{x,x+e_1}+r^{-10}P_x .
\end{equation}
\end{proposition}

\emph{Idea of the proof.} Up to a common factor, $V_{x,y}$ is the total weight of two disjoint clusters that start at $x$ and at $y$ and end at the two ghosts. As in Figure~\ref{fig:joining} we replace the starting point $y$ by the neighbor $x+e_1$ of $x$, and the factor $A_rr^E$ appears as in Lemma~\ref{lem:low-relative-join}.

The proof, in Section~\ref{ssec:tension-local} in Appendix~\ref{app:tension}, applies the relative joining proposition of Appendix~\ref{sec:relative-joining}, which extends
the joining argument of \cite[\S5]{GoelOrd} from one remote ghost to two. Near the caps, or far from the
interface, $V_{x,y}$ can be arbitrarily small. Therefore the error in \eqref{eq:tension-star} is relative to the local energy response $P_x$.

\begin{proposition}\label{prop:tension-lower}
For every $\epsilon>0$, $\tau(\beta_c+t)\ge t^{2\nu+\epsilon}$ for all small $t>0$.
\end{proposition}

The proof is in Appendix~\ref{app:tension}. It makes the argument at the start of this subsection precise, with Lemma~\ref{lem:tension-masses} and Proposition~\ref{prop:tension-local}.

\section{Discussion}\label{sec:discussion}

Both sides of the transition are governed by the same critical theory, and our proof makes this visible. Up to the distance $t^{-\nu+o(1)}$ the two sides look the same as the critical point, and beyond it the truncated correlations of two spins and of two bond products are negligible on the scale of powers of $t$. In this way each exponent depends only on the dimensions $\Delta$ and $E$.

Our statements are logarithmic, so we do not exclude slowly varying corrections. In two dimensions the exact solution shows that $\xi$ and $\xi'$ are asymptotic to pure powers of $t$, with different constants \cite{WMTB76}. We expect the same here.

\begin{conjecture}[Amplitudes]\label{conj:amplitudes}
As $t\downarrow0$, the quantities $t^{\nu}\xi'(\beta_c+t)$, $t^{\gamma}\chi'(\beta_c+t)$ and $t^{-2\nu}\tau(\beta_c+t)$ have finite positive limits.
\end{conjecture}

This conjecture would imply that $\tau\,(\xi')^2$ converges to a positive constant, so that a piece of interface with the area of a correlation length squared always costs about the same. There is progress on the disordered side, where the spin field, measured in units of the second-moment length and the susceptibility, has a unique massive scaling limit \cite{GoelMassive}. No such limit is known on the ordered side. In our proof we lose small powers of $t$ in several places: the critical correlations are known only as $A_r=r^{-p+o(1)}$, we work at the scale $r=t^{-\nu+\alpha_0}$, which is smaller than the correlation length by a small power, and in the prediction of the sign in Section~\ref{sec:lowT} we lose a factor $t^{-b}$ and logarithms.

The second conjecture concerns the shape of droplets. We have considered horizontal interfaces only. For a unit vector $\mathbf n$ let $\tau_{\mathbf n}(\beta)$ be the surface tension of an interface orthogonal to $\mathbf n$, per unit area. At low temperature it depends strongly on $\mathbf n$, and the equilibrium shape of a droplet of one phase in the other is close to a cube. The critical theory, however, is invariant under rotations.

\begin{conjecture}[Isotropy]\label{conj:isotropy}
As $\beta\downarrow\beta_c$, the ratio $\tau_{\mathbf n}(\beta)/\tau_{e_3}(\beta)$ converges to one, uniformly in the unit vector $\mathbf n$.
\end{conjecture}

If this is true, then the equilibrium shape converges to a ball as the temperature rises to its critical value. Our bounds determine only the exponent of $\tau$ in one direction.

The third problem is about the critical theory itself. By Theorem~\ref{thm:A} the specific heat diverges with a positive exponent exactly if $E<3/2$, and this is also the condition for the relations of Rushbrooke, Griffiths and Josephson to hold with $\alpha>0$.

\begin{conjecture}[Divergence of the specific heat]\label{conj:energy}
For the critical Ising model on $\Z^3$ we have $E<3/2$.
\end{conjecture}

The numerical value $E\approx1.4126$ from the conformal bootstrap \cite{KPSV16} supports this strongly, and a rigorous version of these computations, applied to the limit in \cite{Huang}, may lead to a proof.

Finally, we return to Simon's problem from the introduction \cite[Problem~8B]{Simon84}: do the exponents depend on the ratios of the couplings in the three directions? For equal couplings, all exponents in Table~\ref{tab:exponents} are functions of $\Delta$ and $E$. So a natural way to an answer is to construct the critical scaling limit for other ratios, and to show that it has the same two dimensions. One also needs a replacement for those steps here and in \cite{Goel,GoelOrd} that use equal couplings directly, such as the reflections in diagonal planes in the proof of Lemma~\ref{lem:low-ir}.

\appendix
\section{Relative joining}\label{sec:relative-joining}

The following argument develops the construction of
\cite[\S\S5,7,8]{Goel} and \cite[\S5]{GoelOrd} for two distant
terminals. We give the proof here because the weight of the two
outer connections can be arbitrarily small, and the homogeneous
region need extend only to twice the working radius. A small
quantity that controls \emph{all} local two-connection weights will
also control the exceptional sets in the proof.

\subsection{Statement and finite-graph identities}

Use the maximum norm and $Q_m=\{x\in\Z^3:|x|\le m\}$. In a
finite zero-field ferromagnet $J$ write $G_J$ for the pair kernel,
extended by zero at missing sites, including on the diagonal.
Use normalized counting measure on spins and denote the partition
function by $Z_J$. A current has edge weights $J_e^{n_e}/n_e!$
and source set the sites of odd total degree. A vacuum has no
sources. In two independent currents with sources
$\{i\}\triangle\{j\}$ and $\varnothing$ let $W_J(i,j)$ be the
law of the component of $i$ in their union, multiplied by
$G_J(i,j)$. Mark $i$ also if $i=j$, even when isolated. Use zero
measure for absent endpoints or zero normalizer. We write
\[
 M_J(i,j;k,l)(dC,dD)
     =W_J(i,j)(dC)\,W_{J-C}(k,l)(dD)
\]
and use the same symbol without differentials for its mass.
All these measures extend by linearity in each endpoint to
nonnegative weights, without renormalization on deletion.

\begin{proposition}[Relative joining]\label{prop:relative-joining}
Fix $0<\alpha_0<\nu/2$, $0<\eta_0<1/10$ and $C_0,D_0\ge1$.
Put $r=\lfloor t^{-\nu+\alpha_0}\rfloor$,
$s=\lfloor r^{1-3\eta_0}\rfloor$ and
$\beta'\in[\beta_c+t/2,\beta_c+t]$.
Let $\mathcal F$ be a finite zero-field ferromagnet containing
$Q_{2r}$, with precisely the six cubic incident edges of coupling
$\beta'$ at every vertex strictly inside this cube. Allow arbitrary
ferromagnetic extensions through the boundary, including ghosts.
Let $a,b$ be distinct terminals outside the open cube with both
constant and opposite sign assignments possible. Suppose
\[
 U_i=\langle\sigma_i\mid\sigma_a=\sigma_b=+1\rangle_{\mathcal F}
       \ge r^{-D_0}\quad (i\in Q_r),\qquad
 P=\sum_{f\subset Q_r}\Cov_{\mathcal F}(B_f,\sigma_a\sigma_b),
\]
where $f$ ranges over the unoriented nearest-neighbor bonds.
For a coordinate neighbor $e$ of zero choose ordinary $c,d$ with
$r/C_0\le |c|,|d|\le C_0r$. On a separate homogeneous free cube
$\mathcal F_0$ at $\beta'$ containing $Q_{(2C_0+4)r}$ let
\[
 I=M_{\mathcal F_0}(0,c;e,d)\ge r^{-C_0}.
\]
Consider at most $r^{C_0}$ labels $\lambda=(a_\lambda,b_\lambda,z_\lambda)$
where $(a_\lambda,b_\lambda)$ is either order of $(a,b)$ and
$|z_\lambda|\le200s$. If
\[
 O=\sum_\lambda M_{\mathcal F}(0,a_\lambda;z_\lambda,b_\lambda)
       \ge r^{-C_0}P ,
\]
then for sufficiently small $t$,
\begin{equation}\label{eq:rj-goal}
 \sum_\lambda M_{\mathcal F}(0,a_\lambda;e,b_\lambda)
       \ge c_*\,I O/A_r^2 .
\end{equation}
The positive constant $c_*$ and the threshold on $t$ are uniform
in the exterior, the label family and $\beta'$. In particular a
single orientation with $O\ge r^{-11}P$ is allowed for $C_0\ge11$.
\end{proposition}

Only the lower bound for the outer mass $O$ is relative to $P$. The inner mass $I$ belongs to a separate homogeneous cube, where the bound $I\ge r^{-C_0}$ is available from \cite[Corollary~2.8]{GoelOrd}.

The conclusion is immediate if $O=0$. Below take $O>0$.
We will shorten two disjoint marked components on each graph
and then connect their new endpoints in pairs. The two shortening
procedures use the same scale. We transfer the confined inner
components from $\mathcal F_0$ to $\mathcal F$ only after shortening,
when their weights are expectations of positive local functions.

Here are the finite identities used throughout. For disjoint specified
marked components $C_i$ with prescribed endpoint pairs the joint
weight, obtained by successive exposure, is
\begin{equation}\label{eq:rj-vacant}
 \prod_i T_i(C_i)\left(\frac{Z_{J-\cup_i C_i}}{Z_J}\right)^2 .
\end{equation}
Here $T_i$ is the sum of the internal two-current weights with that
pair and a vacuum and connected union on $C_i$. Indeed all edges
leaving each component are vacant and the remaining two partition
sums telescope, as in \cite[(1.7)]{Goel}. Exposure order is arbitrary.
In particular if $\mathcal B$ is the union of all components of
two vacua meeting $T$, including isolated sites there, then
\begin{equation}\label{eq:rj-erase}
 \E_J^{0,0}G_{J-\mathcal B}(i,j)
       =W_J(i,j)[C\cap T=\varnothing].
\end{equation}
Expose the marked component first. On a miss the other components
are unrestricted vacua off it. This also proves the identity with
additional restrictions on the marked component.

We record the precise switching inputs of \cite[(2.4), (2.7)--(2.9)]{Huang}.
Write $g=G_J$ in these identities. A visit to $z$ has $W_J(i,j)$-mass
$g(i,z)g(z,j)$. The mass of visits to both $z,w$ is at most
$g(i,z)g(z,w)g(w,j)+g(i,w)g(w,z)g(z,j)$. Thus for $\pi\ge0$,
\begin{equation}\label{eq:rj-visit}
 \Big(\sum_z\pi_z g(i,z)g(z,j)\Big)^2
 \le 2g(i,j)\sum_{z,w}\pi_z\pi_w g(i,z)g(z,w)g(w,j).
\end{equation}
Cauchy--Schwarz for the visit mass gives this also for nonnegative
endpoint measures. For two independent spin copies $X,X'$ on $J$
put $S=(X+X')/2$, $T_0=(X-X')/2$. For any function $f$ of the sum,
\begin{equation}\label{eq:rj-copies}
 2\E_J[(T_0)_i(T_0)_j f(S)]
   =\int W_J(i,j)(dC)\,\E_{J-C}f(S),
\end{equation}
where on the right new copies are zero on $C$. We will use this
with an exterior observation retained.

\subsection{Uniform local inputs}

In the estimates below $F$ denotes either $\mathcal F$ or
$\mathcal F_0$, $J$ any subgraph with deletion or weakening, and
an exterior vertex counts as outside every local cube. Endpoints
may be such vertices. All testing bands, grids and tubes are
centered in $Q_{o(r)}$ and have radii $o(r)$, including all fixed
enlargements. Constants in geometric ratios are fixed before $t$
tends to zero. Auxiliary lattice scales are rounded to integers.
Write $V_D$ for the uniform measure on a finite lattice set $D$,
and abbreviate $V_{E_m}$ to $V_m$ for
$E_m=\{z:2m\le |z|\le6m\}$. 
The critical units satisfy \cite[(1.3)--(1.4)]{Goel}
\begin{equation}\label{eq:rj-power}
 c(v/u)^{p_-}\le A_u/A_v\le C(v/u)^{p_+},\qquad
 1<p_-<p_+<3/2,\quad 1\le u\le v.
\end{equation}
By \cite[Proposition~2.10 and Remark~2.13]{GoelOrd} with $\alpha_0/2$, the model at $\beta'$ is
stable in the sense of Section~\ref{ssec:heat-windows} up to every fixed multiple of $r$.

For surviving sites in a set $D$, put
\[
 p_D(i)=\sup_{\pi}\frac{G_J(i,\pi)}{\sqrt{G_J(\pi,\pi)}},
 \qquad c_D=\sup_{\pi}G_J(\pi,\pi)^{-1/2},
\]
using probabilities on those sites and zero for an empty set.
We use \cite[Theorem~4.6, (4.13)]{Huang} on finite graphs,
\begin{equation}\label{eq:rj-positive}
 0\le G_J(i,j)-G_{J-D}(i,j)\le2p_D(i)p_D(j).
\end{equation}
For nonnegative endpoint tests the same bound follows by summing
with the respective individual prediction bounds. In particular
we will use separator inequalities for mixtures by linearity
after first obtaining them for point marks.

\begin{lemma}[Reference kernel and local comparisons]\label{lem:rj-local}
On $Q_{r/2}$ there is a common translation-invariant reference
$G_*(x,y)=G_{\beta'}(x-y)+C_*A_r$ such that
\[
 0\le G_*-G_F\le C A_r,\qquad
 G_J\le G_*\asymp A_{1\vee|x-y|}
\]
entrywise. In cubes of side $u$ the reference row and squared-row
sums are bounded by $Cu^3A_u$ and $Cu^3A_u^2$. If pins are separated
from an ordinary point by a local clearance $d$, its absolute mean
is at most $C\sqrt{A_d}$. A patch of radius $h$ at distance
$d\ge 2h$ has pin effect at most $CA_d/\sqrt{A_h}$ for $d=o(r)$
and fixed $h/d$. A change in the exterior of a local separating
shell at distance $d$ changes the probability of any assignment
on a patch of radius $h\le d/C$, with $C$ a fixed large constant, by a factor in
$\exp[\pm C\sqrt{A_d/A_h}]$.
\end{lemma}

\begin{proof}
The prediction $p_D(i)$ is at most the second norm of the conditional
spin mean given $D$. At clearance $d$ sandwich the mean by the
constant assignments on a surrounding shell of comparable radius
and increase the interior couplings to $\beta'$ by Griffiths.
The bound follows from \cite[Theorem~2.5(i)]{GoelOrd}. Isolate the
interior by deleting $\partial Q_r$ both in $F$ and in a homogeneous
free exhaustion. The interiors agree and \eqref{eq:rj-positive}
costs $O(A_r)$ on $Q_{r/2}$ in both graphs. This proves the
reference comparison by taking $C_*$ large. The local row bounds
follow from the stability of the model at $\beta'$, $G_{\beta'}\ge G_c$ and
\eqref{eq:rj-power}, summing dyadically using $2p_+<3$.

For the ratio bound let $D$ be the surviving separating shell.
Keep the actual deleted sites, deleted bonds and weakened couplings
inside and up to $D$. This finite lattice graph is $\beta'$-dominated.
Given the spins on $D$, the interior has its law on this graph
with those spins pinned, independently of the exterior.
Write $p_\xi(b)$ for the conditional probability of patch assignment
$b$ given shell assignment $\xi$. By the log cross-ratio bound
of \cite[Theorem~2.5(iv)]{GoelOrd} on the finite graph, the oscillation
over $b$ of $\log(p_\xi(b)/p_{\xi'}(b))$ is at most
$C\sqrt{A_d/A_h}$. Normalization bounds its absolute value by
the same quantity. The comparison survives mixing over $\xi$
and $\xi'$ with any two laws, including those conditioned on rare
exterior events. For the intact graph
this compares its local densities with the infinite homogeneous
law through $\partial Q_r$. To control the pin effect of one patch,
increase to $F$, pinning the whole patch plus, and then fix a
surrounding shell at distance comparable to $r$ plus. The resulting
mean is at most the homogeneous patch mean plus $C\sqrt{A_r}$,
by the singleton odds bound with those common pins. Use
\cite[Theorem~2.5(ii)]{GoelOrd} at the patch, enlarging to its
containing cube. The extra $C\sqrt{A_r}$ is absorbed uniformly
once $r$ is large for each fixed ratio $h/d$.
\end{proof}

\begin{lemma}[Separated components]\label{lem:rj-separate}
For two unions of prescribed disjoint marked components in $J$,
one in $Q_u$ and one outside $Q_{Lu}$, with $L$ a sufficiently
large fixed constant, their joint weight is comparable with the
product of the two weights, uniformly in the unions.
\end{lemma}
\begin{proof}
For unions $D_1,D_2$ the ratio by \eqref{eq:rj-vacant} is
$(Z_{J-D_1-D_2}Z_J/(Z_{J-D_1}Z_{J-D_2}))^2$. The ratio
$Z_{J-D}/Z_J$ is the expectation of $\phi_D$, the exponential
of minus the interaction on edges incident to $D$. These two
positive factors have separated supports since no edge jumps into
the local region. By Lemma~\ref{lem:rj-local} applied between the
inner support and a separating shell, the expectation of the
product is within bounded factors of the product of expectations.
This proves the comparison, including any remote vertices in $D_2$.
\end{proof}

\begin{lemma}[Hitting and pinning]\label{lem:rj-hit}
Put $m_J(i\mid P+)$ for the mean with the surviving part of $P$
pinned plus. For all marks, including ghosts,
\begin{equation}\label{eq:rj-hit}
 W_J(i,j)[C\cap P\ne\varnothing]\le m_J(i\mid P+)m_J(j\mid P+).
\end{equation}
In two vacua the chance that disjoint sets $P,Q$ connect is at most
the square of the pair between spins wiring the two surviving sets.
For lattice patches of radius $h$ and separation $d\ge C h$ this
is at most $C(A_d/A_h)^2$ at the local scales.
\end{lemma}
\begin{proof}
The hit kernel in \eqref{eq:rj-hit} is positive semidefinite.
Indeed order $P$ and erase successive vacuum components.
By \eqref{eq:rj-erase} and the single-visit identity each increment
at a site $z$ in the remaining graph $H$ is the expected outer
product of the $G_H(\cdot,z)$ row with itself. For a diagonal
entry, attach an extra vertex to $P$ by bonds of strength $k$.
The probability of a prescribed vacuum component missing $P$
can only decrease. Its internal factor is unchanged and the
logarithmic derivative of the complementary partition ratio
in \eqref{eq:rj-vacant} is nonpositive by Griffiths, since all
new bonds survive the deletion. At fixed graph, the chance of a
vacant added edge tends to zero by conditioning on parities,
which bounds it by $1/\cosh k$. By switching, the probability
of reaching the extra vertex in two vacua is the square of its
pair with the initial site. Take $k\to\infty$ and use
Cauchy--Schwarz for the kernel. For two sets expose all vacuum
components meeting the second set on a miss of the first, wire
the first as above, then reverse the roles and wire the second.

To bound the resulting pair, condition on a shell at distance
comparable to $r$ around both patches. Before wiring, the four
joint constant assignments have conditional absolute log cross
ratio at most $CA_d/A_h$ by \cite[Theorem~2.5(iv)]{GoelOrd}.
Their relative log probabilities change by at most $C\sqrt{A_r/A_h}$
on flipping the shell. To see this change one patch at a time
with the other pinned. For opposite joint assignments, spin
reversal makes the log odds change sign on flipping the shell.
Hence both conditional means after wiring have magnitude at most
$C\sqrt{A_r/A_h}$. The conditional covariance is four times the
determinant of the normalized two-by-two table, bounded by a
constant times the log cross-ratio bound. Average under the shell
law after wiring and add the means-product cost $CA_r/A_h$.
This gives the asserted bound after squaring. Empty surviving
patches give zero.
\end{proof}

\subsection{Prediction with a reserved set}

We prove the local forms of \cite[Lemmas~5.1--5.4, Proposition~5.5]{Goel}
and \cite[Lemma~5.2(i)--(iii)]{GoelOrd}. In this subsection all
cubes in a sum over $B$ belong to one nested dyadic grid, translated
by any fixed lattice vector. They are wholly contained in $E_m$.
For side $u$ in sites set
\[
 d_J(B)=G_*(V_B,V_B)-G_J(V_B,V_B),\qquad
 w_u=(A_m/A_u)(m/u)^{1-\kappa_0},
\]
where $0<\nu_0,\kappa_0$ and $\nu_0+\kappa_0<p_--1$. Define
\begin{align}
 K_m(J)&=1+\sum_{u\le m}(u/m)^{3+\nu_0}
                 \sum_{B:\,{\rm side}(B)=u} d_J(B)/A_m,\label{eq:rj-K}\\
 K_m^T(J)&=1+\sum_{u\le m}(u/m)^3 w_u
                 \sum_{\substack{B:\,{\rm side}(B)=u\\B\not\subset T}}
                        d_J(B)/A_m .\label{eq:rj-reserved}
\end{align}
Only dyadic sides are summed. $K_m(J;v)$ denotes the first loss
with the grid translated by $v$. By \eqref{eq:rj-power},
$K_m^T\le C K_m$. Both increase under deletion. Deleting a set
at distance at least $m$ from $E_m$ increases $K_m$ by at most
a constant $C_6$, by \eqref{eq:rj-positive} and the shell bound
of Lemma~\ref{lem:rj-local}. Indeed the additional loss per pair
is $O(A_m)$ and $\sum_{u\le m}(u/m)^{\nu_0}\le C$.

\begin{lemma}[Erasing components at the reserved set]\label{lem:rj-erasure}
Suppose that within distance $m$ of $E_m$ at most $C_s m^2 d$
sites are within distance $d$ of the boundary of $T$, for
$1\le d\le2m$. Let $\mathcal B$ be as in \eqref{eq:rj-erase}.
Then $\E[K_m^T(J-\mathcal B)-K_m^T(J)]\le C(C_s)$.
\end{lemma}
\begin{proof}
The reference cancels from the increment. By \eqref{eq:rj-erase}
and \eqref{eq:rj-hit} the expected additional pair loss in a cube
at distance at least $d$ from $T$ is at most $C A_d$ for
$d\le m$, using a surrounding shell. At any distance the loss
of its average is at most $C A_u$. The retained cubes within
distance $u$ of $T$ are in a boundary neighborhood of width
$O(u)$, since they are not contained in $T$. Their volume fraction
is $O(u/m)$, and at distances in $[d,2d)$ it is $O(d/m)$ for
$u\le d\le m$. For $d$ comparable to $m$ use the trivial fraction
bound. Before multiplication by $w_u/A_m$ the cost at side $u$ is
\[
 O\left((u/m)A_u+\sum_{d=u,2u,\ldots\le m}(d/m)A_d+A_m\right)
       =O((u/m)A_u)
\]
since $p_->1$. The remaining series is bounded by
$C\sum_{u\le m}(u/m)^{\kappa_0}$. The hypothesis applies uniformly
to a segment thickened by a cube. Before discretization this is a
polytope with a bounded number of faces. Slice near each face in
a coordinate of largest absolute normal component. There are
$O(m^2)$ lines and $O(d)$ sites per line, including rounding.
\end{proof}

\begin{lemma}[Band projection]\label{lem:rj-projection}
Suppose $J$ contains no sites of $T$ and put $K=K_m^T(J)$.
Let $S$ be the surviving layer of uniformly chosen integer radius
in $[7m/2,4m]$. For $i\in Q_m$ or $i\notin Q_{8m}^{\circ}$,
\begin{equation}\label{eq:rj-projection}
 \E_S p_S(i)^2\le C K^{P_*}G_J(i,V_m)^2/A_m,\qquad
 \E_S c_S^2\le CK/A_m .
\end{equation}
If $i\in Q_m$ and $j\notin Q_{8m}^{\circ}$, or conversely,
\begin{equation}\label{eq:rj-cut}
 G_J(i,j)\le C K^{P_*}G_J(i,V_m)G_J(j,V_m)/A_m .
\end{equation}
Any exterior ghost is admissible on the outside. The cut holds for
nonnegative tests on the respective sides. Taking $T=\varnothing$
allows $K=K_m(J)$ up to a fixed factor.
\end{lemma}

\begin{proof}
We include the proof because the reference on the testing band need
not be the pair of the graph being cut.

\paragraph{Lower rows.}
A cube passes if $d_J(B)\le (u/m)^{\nu_0}A_u$. Each cube through a
surviving $z$ is counted in \eqref{eq:rj-reserved} if contained
in the band. Its singleton passes since its loss is $C_* A_r$
and $p_->\nu_0$. Let $B_v$ denote its cube at side $v$.
If every cube through $z$ up to $u$ passes, then for $u/m$
sufficiently small
\begin{equation}\label{eq:rj-pass}
 G_J(z,V_{B_u})\ge c A_u .
\end{equation}
Indeed put $a_v=G_*(z,V_{B_v})\asymp A_v$ and
$\alpha_v=G_J(z,V_{B_v})/a_v$. For $y\in B_v$, $v\le u$,
\[
 |G_*(y,V_{B_u})-a_u|\le C(v/u)a_u.
\]
The constant in $G_*$ cancels. The symmetric difference of
the translated cubes meets each dyadic shell of radius $l$
in at most $C\min(l^3,vl^2)$ sites. Sum using $p_+<2$.
Let $j=\log_2(m/u)$ and $0<6b_0<\nu_0$. When $u<2^{b_0j}$
the single-row loss is at most $u^3 d_J(B_u)$, so
$\alpha_u\ge1-C2^{-(\nu_0-3b_0)j}$.
Otherwise take all consecutive dyadic sides $v_1<\cdots<v_n$
in $[u2^{-b_0j},u2^{-b_0j/2}]$, so $n\asymp j$.
Under $\mu=W_J(z,V_{B_u})/a_u$ of mass $\alpha_u$, put
$Z_i=V_{B_{v_i}}(C)/a_{v_i}$. We have
\begin{align*}
 \int Z_i\,d\mu&\ge\alpha_{v_i}-C2^{-c j},&
 \int Z_i^2\,d\mu&\le C,\\
 \int Z_iZ_l\,d\mu&\le\alpha_{v_i}+C(2^{i-l}+2^{-cj})\quad(i<l).
\end{align*}
For the first moment average
$G_J(z,y)G_J(y,V_{B_u})/(a_{v_i}a_u)$ over $y\in B_{v_i}$.
The normalized loss in the last factor is bounded pointwise and
has mean at most $C(u/v_i)^3 2^{-\nu_0 j}$. The first normalized
factor has bounded second moment by Lemma~\ref{lem:rj-local}.
Cauchy--Schwarz and translation give the assertion. For the
two visits use the two ordered products preceding
\eqref{eq:rj-visit}. In the order visiting the smaller cube first,
the last row is at most $(1+C2^{-b_0j/2})a_u$ and the middle
row averaged on the larger cube is at most $(1+Cv_i/v_l)a_{v_l}$.
This preserves the leading coefficient one. In the other order
average the first two factors over the larger cube by
Cauchy--Schwarz and the square-row bound, at cost $C A_{v_l}^2$.
After normalization this costs $C A_{v_l}/A_{v_i}$, also giving
the diagonal bound. Expanding $\int(1-n^{-1}\sum_i Z_i)^2d\mu\ge0$
gives $\alpha_u\ge\min_i\alpha_{v_i}-C/j$ since the coefficient
of $\alpha_{v_i}$ on the right before taking the minimum is
$2i/n^2$. The next $j$ is at least $(1+b_0/2)j$.
The accumulated loss is $O(1/j)$, proving \eqref{eq:rj-pass}.

\paragraph{Layer estimates.}
On an interval of radii in $[5m/2,5m]$ of length $\ell m\ge8$,
$0<\ell\le1$, let $q$ be the maximum of the row from $i$
on those layers and $h=G_J(i,V_m)$. Stop at the first failure
through each site up to the largest dyadic side $\le\tau m$
for small $\tau$. Split first failures by child. A probability
on such a group has pair energy at least $cA_u$ by
\eqref{eq:rj-pass} on the child and Cauchy--Schwarz against its
uniform measure. Squared reciprocal norms add as upper bounds
over groups by entrywise positivity and Cauchy--Schwarz on their
masses, as do squared predictions. For side $u$ there are at most
$K(m/u)^{3+\nu_0}A_m/(w_u A_u)$ failures containing a surviving
site, and each cube meets a fraction at most $Cu/(\ell m)$ of
the layers. The expected contribution to $A_m c_S^2$ at this
side is at most
\[
 \frac{C K}{\ell}(m/u)^{2+\nu_0}(A_m/A_u)^2 w_u^{-1}
 \le\frac{C K}{\ell}(u/m)^\zeta,\qquad
 \zeta=p_--1-\nu_0-\kappa_0>0 .
\]
For $A_m p_S(i)^2$ multiply by $q^2$. For $c_S$ a fixed
$\tau$ suffices, since there are boundedly many final cubes
and \eqref{eq:rj-pass} controls their passing groups.

On a passing top group in a cube $B$ of side $u$, use
\eqref{eq:rj-visit} with endpoints $i,V_B$ and a probability
$\pi$ on the group on the layer. This gives
\[
 c A_u^2 G_J(i,\pi)^2
 \le C G_J(i,V_B)q A_u G_J(\pi,\pi).
\]
Sum using the disjointness of the top cubes and include the
failures to obtain
\[
 \E_{\rm interval}p_S(i)^2\le
 \frac{C}{A_m}\left(\frac{K}{\ell}\tau^\zeta q^2+\tau^{-3}qh\right).
\]
For $\tau m<1$ use singletons and
$\sum_{z\in E_m}G_J(i,z)=|E_m|h\le C\tau^{-3}h$.
Starting at $[7m/2,4m]$ take successive intervals towards the side
of $i$, with lengths $2^{-j-1}m$, $j=0,1,\ldots$, and gaps equal
to the length of the next interval. Stop at length in $[8,16)$.
If $P_j,q_j$ are the mean squared prediction and maximum row
there, then $q_j^2\le C2^{2j} A_m P_{j+1}$ by
\eqref{eq:rj-positive} across the next layer and the shell bound
at the intervening ordinary site. This also works for exterior
$i$. Choose $\tau=c_\lambda(2^{3j}K)^{-1/\zeta}$ and apply
Young's inequality. For each small fixed $\lambda$,
\[
 P_j\le\lambda P_{j+1}+C_\lambda 2^{P_*j} K^{P_*}h^2/A_m
\]
with $P_*$ independent of $\lambda$. The last $P_j$ is bounded
by $|E_m|^2h^2$ using singletons. Taking
$\lambda<\min(2^{-6},2^{-P_*})$ proves \eqref{eq:rj-projection}
by iteration, with bounded $m$ covered by singletons. Average
\eqref{eq:rj-positive} over the separating layer, apply
Cauchy--Schwarz and extend by linearity to obtain \eqref{eq:rj-cut}.
\end{proof}

\begin{lemma}[Confinement]\label{lem:rj-confine}
Under the hypotheses of Lemma~\ref{lem:rj-projection}, suppose the
target $D$ is across all the separating layers from $i$ and
$m_J(z\mid D+)\le u$ on $E_m$, with $u\le c\sqrt{A_m/K}$.
For a fixed exponent $b_*$,
\begin{align}
 m_J(i\mid D+)&\le C K^{b_*}(u/A_m)G_J(i,V_m),\label{eq:rj-pin}\\
 W_J(i,V_m)[C\cap D\ne\varnothing]
        &\le C K^{b_*}(u^2/A_m)G_J(i,V_m).\label{eq:rj-confine}
\end{align}
For $i$ inside take $D$ outside $Q_{Lm}$, and for $i$ outside
take $D=Q_{\lfloor m/L\rfloor}$. For large fixed $L$ depending
on $K$ the relative cost is at most $CK^{b_*} L^{-p_-}$.
\end{lemma}
\begin{proof}
Attach an auxiliary spin $g$ to the target and denote predictions on
the augmented graph by $p_S^+$. At finite nonnegative strength
write $m_j$ for the pair from $g$. By separation and comparison,
\[
 m_i\le2p_S^+(i)p_S^+(g),\qquad
 p_S^+(g)\le u c_S,\qquad
 p_S^+(i)\le p_S(i)+m_i p_S^+(g).
\]
Indeed the predictor energy increases by Griffiths. Conditional on
the sign at $g$ the spin pair is a covariance, bounded by the
original pair by \cite[Corollary~1.3]{DSS}, plus $m_i m_j$.
Use the original denominator for the covariance and the augmented
denominator for the means-product. Select a layer where both
bounds in \eqref{eq:rj-projection} hold within a factor four.
Absorb $2m_i p_S^+(g)^2$ into the left side and take the strength
to infinity. This proves \eqref{eq:rj-pin}. Apply \eqref{eq:rj-hit}
and average to obtain \eqref{eq:rj-confine}. For the exterior
target take $u=C\sqrt{A_{Lm}}$, and for the interior target
$u=C A_m/\sqrt{A_{\lfloor m/L\rfloor}}$ by Lemma~\ref{lem:rj-local}.
Now use \eqref{eq:rj-power}.
\end{proof}

\begin{lemma}[Protected change of endpoint]\label{lem:rj-protect}
Let $H\subseteq F$ and $T$ satisfy the boundary condition of
Lemma~\ref{lem:rj-erasure}. Suppose $i,j$ are on opposite sides
as in \eqref{eq:rj-cut}. Take $D$ as in Lemma~\ref{lem:rj-confine}
for $i$. For fixed $K_0$ and sufficiently large fixed $L$
depending on $K_0,C_s$,
\begin{multline}\label{eq:rj-protect}
 W_H(i,j)[C\cap T=\varnothing,\ K_m(H-C)\le K_0]\\
 \le C(K_0,C_s)\frac{G_F(j,V_m)}{A_m}
 W_H(i,V_m)[C\cap(T\cup D)=\varnothing].
\end{multline}
\end{lemma}
\begin{proof}
Expose $C$ first and in the complementary vacua erase the components
$\mathcal B$ meeting $T$. By Lemma~\ref{lem:rj-erasure} and Markov,
at least half the mass on the left has
$K_m^T(H-C-\mathcal B)\le CK_0+2C(C_s)=K_1'$.
This also bounds $K_m^T(H-\mathcal B)$ by monotonicity. Reverse
exposure by \eqref{eq:rj-vacant}. The retained mass is bounded by
$\E_H^{0,0}[\mathbf1_{\{K_m^T(J)\le K_1'\}}G_J(i,j)]$ with
$J=H-\mathcal B$. No surviving site belongs to $T$. Apply
\eqref{eq:rj-cut} and increase the $j$ row to $F$. By
\eqref{eq:rj-confine}, taking $L$ large, $G_J(i,V_m)$ is at most
twice the corresponding weight avoiding $D$. Drop the loss
restriction. Reversing the erasure again gives exactly the weight
on $H$ avoiding both $T$ and $D$, since the inserted component
must miss $T$ and the remaining vacua have total probability one.
\end{proof}

\subsection{Losses relative to the local bond response}

The next estimates allow arbitrarily small $P$ in
Proposition~\ref{prop:relative-joining}. They replace the use of
an absolute lower bound on $O$ in \cite[Definition~7.1 and
Lemma~7.7]{Goel}. Put
$V_{ij}=\Cov_{\mathcal F}(\sigma_i\sigma_j,\sigma_a\sigma_b)$.

\begin{lemma}\label{lem:rj-gram}
For a constant $C_D$ depending only on $D_0$,
\begin{equation}\label{eq:rj-gram}
 \sum_{i,j\in Q_r}M_{\mathcal F}(a,i;b,j)
 \le\sum_{i,j\in Q_r}V_{ij}\le r^{C_D}P .
\end{equation}
\end{lemma}
\begin{proof}
The first inequality follows from \cite[(1.8)]{Goel}.
Write $g_i=G_{\mathcal F}(a,i)$ and $h_i=G_{\mathcal F}(b,i)$.
The matrix $H_{ij}=g_i h_j+h_i g_j-V_{ij}$ is the negative
fourth cumulant with $a,b$. It is positive semidefinite by
\cite[Corollary~1.3]{DSS}, since the covariance of $a,b$ is
maximal at zero along any direction of applied fields. Now
$(g_i+h_i)/U_i=1+G_{\mathcal F}(a,b)$. With
$v=\mathbf e_i/U_i-\mathbf e_j/U_j$ in the space indexed by sites,
\[
 \frac{V_{ij}}{U_iU_j}
    =\tfrac12 v^\top H v+(g_i/U_i-g_j/U_j)^2.
\]
This is a squared Hilbert distance. A coordinate path of length at
most $6r$ in $Q_r$ and Cauchy--Schwarz give
$V_{ij}\le6r^{1+2D_0} P$. Summing proves the claim. In particular
$O>0$ implies $P>0$.
\end{proof}

For a band $m$ let $B_m$ be the sum of
$(u/m)^{3+\nu_0}V_B\otimes V_B/A_m$ over the cubes of
\eqref{eq:rj-K}, allowing separate grid translations at each
scale. Thus $B_m:(G_*-G_J)=K_m(J)-1$ where the colon means the
entrywise contraction and we suppress the chosen translate.
Take $B$ the sum of $n$ such matrices with successive radii
in ratio at least $64$, all supported in $Q_{o(r)}$.

\begin{lemma}[Relative exponential loss]\label{lem:rj-loss}
For $i,j\in Q_{r/4}$, $J=\mathcal F-C$ and a sufficiently small
fixed $\lambda>0$,
\begin{equation}\label{eq:rj-loss}
 \int W_{\mathcal F}(a,i)(dC)\,G_J(b,j)
       \exp\{\lambda B:(G_*-G_J)\}
 \le C\exp(C n)\,r^{C_D}P .
\end{equation}
The same bound holds after exchanging the terminals.
On the inner graph, for arbitrary marks $i,j$,
\begin{equation}\label{eq:rj-loss-inner}
 \int W_{\mathcal F_0}(i,j)(dC)
       \exp\{\lambda B:(G_*-G_{\mathcal F_0-C})\}
 \le C\exp(C n).
\end{equation}
\end{lemma}

\begin{proof}
We detail the exponential estimate on the spin side, then insert
the two exterior events needed to obtain the small factor in
\eqref{eq:rj-loss}. Write $G=G_F$ for the moment. Each $B_m$ is
positive semidefinite with nonnegative entries of sum $O(1/A_m)$.
In particular $B:(G_*-G)\le Cn$. We have
\begin{equation}\label{eq:rj-trace}
 \operatorname{tr}(BGBG)\le Cn,\qquad
 \|G^{1/2}BG^{1/2}\|_{\rm op}\le C .
\end{equation}
Indeed at one dyadic side $u$, Jensen and the square-row bound give
\[
 (u/m)^6\sum_{D,D'}G(V_D,V_{D'})^2
 \le m^{-6}\sum_{x,y\in E_m}G(x,y)^2\le C A_m^2.
\]
Use the triangle inequality for the Hilbert--Schmidt norm after
multiplication by $G^{1/2}$ on both sides and sum $(u/m)^{\nu_0}$.
For $m<m'$ the cross trace
$\operatorname{tr}(B_m G B_{m'}G)$ is $O(A_{m'}/A_m)$ by separation
and the two entry sums. This proves the trace estimate. The matrix
with blocks $B_m^{1/2}G B_{m'}^{1/2}$ has the same nonzero spectrum
as $G^{1/2}BG^{1/2}$. The norm of each block is bounded by the
square root of its cross trace, with bounded row sums by
\eqref{eq:rj-power}. This proves the operator bound.

For $Q_B(X)=X^\top B X$ and the two copies in \eqref{eq:rj-copies}
we claim
\begin{equation}\label{eq:rj-psi}
 \E_F\Psi(S)\le C e^{Cn},\qquad
 \Psi(S)=\exp\{\lambda[B:G_*-Q_B(\sqrt2 S)]\}.
\end{equation}
Here are the finite two-copy details from the proof of Lemma~5.2(iv) in \cite[Appendix~C]{GoelOrd}.
Given the support of $S$, the signs of $S,T_0$ are independent
zero-field ferromagnets on complementary vertex sets with doubled
couplings. The support law is positively associated by
\cite[Lemma~9.1]{Huang}. Conditional moments of products of $S$
coordinates increase with this support by Griffiths, whereas those
of $T_0$ decrease. Thus a mixed moment is nonnegative and at most
the product of the two separate moments. Each separate moment
is bounded by the Wick sum with pair $G$, by expanding in $X,X'$,
taking absolute values and using \cite[(2.13)]{Huang} on each
copy. Hence the even moments of $S^\top B T_0$ and $X^\top B X'$
are bounded by those of $Z^\top B Z'$ for independent centered
Gaussians with covariance $G$, since the entries of $B$ are
nonnegative. For $|v|$ sufficiently small the latter exponential
moment is $\prod_j(1-v^2\lambda_j^2)^{-1/2}\le e^{Cv^2 n}$ by
\eqref{eq:rj-trace}, where $\lambda_j$ are the eigenvalues of
$G^{1/2}BG^{1/2}$. The hyperbolic cosine series gives the spin
exponential bounds with a factor two. Since
$Q_B(X)-Q_B(X')=4S^\top B T_0$, Jensen in $X'$ gives the same
type of bound on the centered quadratic form. Expand
$Q_B(\sqrt2 S)=(Q_B(X)+Q_B(X'))/2+X^\top B X'$ and apply
H\"older to obtain \eqref{eq:rj-psi}. Conditional Jensen after
deletion and \eqref{eq:rj-copies} now give \eqref{eq:rj-loss-inner},
as the insertion has absolute value at most two.

On either sign system use the conditional Edwards--Sokal bonds of
\cite[Lemma~9.1]{Huang}. With
$\Sigma=\partial Q_{\lfloor r/2\rfloor}$ let $A_b$ denote connection
from $b$ to $\Sigma$ in the $S$ system using only edges exterior to
the open cube, shell included. Use $A_a$ for the corresponding
event in $T_0$. An absent vertex cannot be used. Averaging the
independent bond uniforms of $A_b$ gives the same function of $S$
on every depleted graph, since its paths require nonzero signs.
On $J=\mathcal F-C$ we have
\[
 \Prob_J(A_b)\ge \E_J[S_b S_j]=G_J(b,j)/2,
\]
by cluster coloring and the location of $j$. Apply
Lemma~\ref{lem:rj-local} to the two original spins $X,X'$ in
independent copies through the surviving shell of radius
$\lfloor r/3\rfloor$. Conditional on both copies' shell and exterior
spins, the joint density on a cube of radius $o(r)$ containing
the support of $B$ is a product of two interior densities. Thus
it is bounded above and below by constant multiples of the
unconditional density. Conditioning also on the independent exterior
bond uniforms preserves these bounds. This exterior information
determines $A_b$ and, on the full graph, both $A_a,A_b$.
Integrating the positive function $\Psi$ gives
\[
 \E_J[\mathbf1_{A_b}\Psi]\ge c\Prob_J(A_b)\E_J\Psi
 \ge (c/2)G_J(b,j)\exp\{\lambda B:(G_*-G_J)\}.
\]
The second step is Jensen since $\E_J[2SS^\top]=G_J$.
Integrating the left side against $W_{\mathcal F}(a,i)$ and using
\eqref{eq:rj-copies} gives
$2\E_{\mathcal F}[(T_0)_a(T_0)_i\mathbf1_{A_b}\Psi]$.
Conditional on $S$ and the two bond configurations the difference
sign product averages to the indicator of a connection from $a$
to $i$ in its sign system, bounded by $\mathbf1_{A_a}$.
The reverse likelihood comparison and \eqref{eq:rj-psi} bound
the result by $Ce^{Cn}\Prob_{\mathcal F}(A_a\cap A_b)$. Finally
\[
 \Prob_{\mathcal F}(A_a\cap A_b)
 \le\sum_{x,y\in\Sigma}\E_{\mathcal F}[(T_0)_a(T_0)_x S_b S_y]
 =\tfrac14\sum_{x,y\in\Sigma}M_{\mathcal F}(a,x;b,y).
\]
We dropped the exterior restriction and used independent coloring
followed by \eqref{eq:rj-copies}. Now \eqref{eq:rj-gram} proves
\eqref{eq:rj-loss}. In particular the bound retains the actual
response $P$, however small.
\end{proof}

\subsection{A common scale for the two pairs}

An arm is one of the two marked components of a label. For its
estimates $J$ denotes $F$ with the \emph{other} component removed.
Use the inner label $(0,c;e,d)$ of weight $I$ on $\mathcal F_0$
and the outer labels $(a_\lambda,0;b_\lambda,z_\lambda)$ of total
weight $O$ on $\mathcal F$. In each label the first entry of each
pair will be retained. Equip each family with its disjoint
component measure divided by its total weight. In either family
write $i,j$ for the near and far marks of an arm, respectively,
regardless of which mark will be retained. On all bands used below,
$i\in Q_m$ and $j\notin Q_{8m}^{\circ}$. For the inner family
$j$ is an ordinary site at distance comparable to $r$. For the
outer family it is an exterior terminal.

Here we use every dyadic scale in the selection interval, splitting
into six residue classes for the exponential estimates. This permits
comparisons of neighboring dyadic scales by jumps of factors eight
and sixteen. It gives a direct proof of the regularity needed for
the cuts in place of \cite[Proposition~7.3]{Goel}.

\begin{lemma}[Exceptional sets and normalized rows]\label{lem:rj-regular}
Let $\mathcal I$ be the integers $k$ with
$r^{1-2\eta_0}\le 2^k\le r^{1-\eta_0}$.
For any fixed finite set of dyadic offsets $\mathcal O$ designate
at most four members. There is a constant $K_0$, independent of
the values and number of the other offsets and of the values of
the designated ones, with the following property. For some
$k\in\mathcal I$ put $h=2^k$. In both families, except on at most
$1/20$ of the respective normalized weights, both arms satisfy
the following with $m\in h\mathcal O$. Write
$A(m)=G_J(i,V_m)$ and $D(m)=G_J(j,V_m)$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $K_m(J)\le K_0$ at the designated offsets.
\item $K_m(J;v)\le K_1$ for $v=0,2^{-l}me_1,2^{-l}me_2,2^{-l}me_3$.
\item The two row suprema on $E_m$ are at most $R_0 A(m)$ and
$R_0 D(m)$ respectively. Among the selected bands the ratios of
any two averages of the same row are at most $R_0$.
\item $G_J(i,j)\ge c_2 A(m)D(m)/A_m$.
\end{enumerate}
Here $K_1,R_0$ may depend on the offsets, and $l,c_2$ are chosen
after $K_1,R_0$. All constants precede the smallness threshold on $t$.
\end{lemma}

We prove the deterministic assertion giving (iv) first.

\begin{lemma}[Reverse band inequality]\label{lem:rj-mesh}
For given $R_0,K_1\ge1$ choose a sufficiently large integer $l$
and put $u=2^{-l}m$ at a dyadic $m\ge 2^l$. The four loss bounds
in (ii) and the two supremum bounds in (iii) at this band imply
(iv), uniformly in the two endpoints, including an exterior ghost.
\end{lemma}
\begin{proof}
Here is the mesh argument of \cite[Lemma~7.11]{Goel} with the local
reference. Write $H=G_J(i,\cdot)$, $L=G_J(j,\cdot)$, with averages
$\bar H,\bar L$ on $E_m$. Assume these are positive. The sets where
the rows are at least half their averages have relative sizes at
least $1/(2R_0)$. Put $f=1/(48R_0)$ and let $c_1A_u$ be a lower
bound for $G_*$ on pairs at distance at most $2u$.
Set $\lambda=c_1 f^2/512$ and $\delta=2^{-l}$.

Cover $E_m$ by the six coordinate boxes given by one signed coordinate
in $[2m,6m]$ and the others in $[-6m,6m]$. Nonopposite boxes overlap
in a box with sides at least $4m$. Use grid cells of side $u$ whose
concentric cube of radius $3u$ lies inside the box in question.
The boundary strips lost in this way have total relative size
$O(\delta)$. For each row there is a box in which a fraction at least
$f$ of the interior cells have density at least $f$ of its high set,
by the preceding sizes for small $\delta$.

Two face neighbors in a box are covered by a side-$2u$ cube $B$
of one of the four translated grids, by shifting in the direction
of their common normal if needed. Call an adjacency bad if
$d_J(B)>\lambda A_u$, and both its cells bad. The four bounds
on $K_m$ show that there are at most
\[
 C K_1\lambda^{-1}(m/u)^{3+\nu_0}A_m/A_u
 \le C K_1\lambda^{-1}\delta^{p_--3-\nu_0}
\]
bad cells. The fraction of coordinate lines of cells meeting one
in a given direction, among lines meeting $Q_{6m}$, is at most
$C K_1\lambda^{-1}\delta^{p_--1-\nu_0}=o(1)$ as $\delta\downarrow0$.

Select independently a uniform high-density cell for each row in
its chosen box. Connect the boxes by at most two overlaps, choosing
also an independent uniform interior cell in each such overlap.
Within each intervening box change the three coordinates in order
to join consecutive choices. All intermediate cells are interior
by the product geometry. For each of the at most nine lines used,
the two transverse coordinates come from one or two independent
choices with bounded densities relative to the full mesh, with
bounds depending only on $R_0$. Thus the probability of any
obstructed line is $o(1)$. The chance the first and last cells
coincide is also $o(1)$. Fix a resulting chain with at least one
and at most $C/\delta$ good adjacencies.

If $H\ge w\bar H$ on a fraction at least $f$ of a cell $X$, then
for all but a fraction $f/2$ of its next cell $X'$ at least a
fraction $f/2$ of $X$ has both this property and
$G_J(x,z)\ge c_1 A_u/2$ for that $z\in X'$. Indeed on $X\times X'$
the mean loss is at most $64\lambda A_u$, so Markov bounds the
exceptional fraction of $X'$ by $256\lambda/(c_1 f)\le f/2$.
Use \eqref{eq:rj-visit} with $\pi=V_X$ and endpoints $i,z$ to get
\[
 (fw\bar H c_1 A_u/4)^2
   \le 2H(z)R_0\bar H (C A_u)^2
\]
by two local row bounds. Thus the threshold propagates by
$w\mapsto c w^2$ on a fraction at least $1-f/2$ at each step.
Starting at $1/2$ gives a fixed positive final threshold. In the
last cell $X'$ the resulting set meets the high set for $L$ in
a fraction at least $f/2$. Apply \eqref{eq:rj-visit} with endpoints
$i,j$ and $\pi=V_{X'}$. This gives
$c(\bar H\bar L)^2\le 2G_J(i,j)R_0^2\bar H\bar L\, C A_u$.
Use $A_u\le C\delta^{-p_+}A_m$ to finish.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:rj-regular}]
Write $N=|\mathcal I|\asymp\eta_0\log r$. Include all dyadic indices
between the extremes needed for the offsets and six additional
indices on either side. This extended interval $\mathcal I'$ has
length $N+O_{\mathcal O}(1)\le2N$ for large $r$. All radii there
are $o(r)$ and much larger than $200s$. The following constants in
the exceptional estimates do not depend on the offsets.

\paragraph{Retaining the relative floor.}
For the outer family normalize the far row on its arm graph by
$U=\max_{z\in Q_{r/2}}G_J(j,z)$, and for the inner family put $U=1$.
Zero maxima have zero mass. For a given outer label expose the
opposite component first. On $G_J(i,j)<r^{-L_0}U$, its disjoint
weight is at most
\[
 r^{-L_0}\int W_{\mathcal F}(j',i')(dC)
           \sum_{z\in Q_{r/2}}G_{\mathcal F-C}(j,z)
 \le r^{-L_0+C_D}P,
\]
where $j',i'$ are the other two marks. This is \eqref{eq:rj-gram}
in the proper orientation. Summing and dividing by $O$ costs at most
$r^{-L_0+C_D+2C_0}$. The inner cost after division by $I$ is at most
$r^{-L_0+C_0}$. Choose $L_0>C_D+2C_0+3$.

Next for any prescribed grid translates $v_d$ sum
$K_{2^d}(J;v_d)$ over $d\in\mathcal I'$. The probability that this
exceeds $C_3 N$ can be made $o(1)$ with $C_3$ independent of the
translates and offsets. Indeed split into six progressions modulo
six. If the sum exceeds the threshold, one progression contributes
at least $C_3N/6$. Apply exponential Markov with
\eqref{eq:rj-loss} to the exposed opposite component, keeping the
weight $G_J(i,j)$ for the other arm. For the inner estimate bound
this weight by one and use \eqref{eq:rj-loss-inner}. After summing
labels and normalizing, both exceptional probabilities are at most
\[
 C r^{C_D+2C_0}\exp\{C N-\lambda C_3 N/6\}.
\]
Choose $C_3$ large in terms of the fixed powers and $\eta_0$.
Apply this to both arms and the four translates in (ii), for any
fixed $l$. All these discards together have normalized mass $o(1)$.
This is the replacement for \cite[Lemma~7.7]{Goel}.

\paragraph{Variation and row ratios.}
On a retained configuration write $a_d=A(2^d)$,
$b_d=D(2^d)/U$ and $K_d'=K_{2^d}(J)$. Both averages are at most
one. The same $U$ is used at all scales. Dividing \eqref{eq:rj-cut}
by $U$ gives
\[
 r^{-L_0}\le C(K_d')^{P_*}a_d b_d/A_{2^d}.
\]
Since $A_{2^d}\ge r^{-3}$, the two logarithms are bounded below by
$-(L_0+3)\log r-C-P_*\log K_d'$. For $d'\ge d+3$,
\begin{align*}
 \sup_{E_{2^{d'}}}G_J(i,\cdot)&\le C(K_d')^{P_*}a_d,\\
 \sup_{E_{2^d}}G_J(j,\cdot)/U&\le C(K_{d'}')^{P_*} b_{d'} .
\end{align*}
In the first line cut at $2^d$ and in the second at $2^{d'}$.
The intervening local pairs cost $C A_{2^{d'}}$ by separation.
The far mark is allowed in the second cut by the explicit
opposite-side hypotheses of Lemma~\ref{lem:rj-projection}.

For each jump size $j_0=3,4$, the positive parts of
$\log a_{d+j_0}-\log a_d$ have sum $O(N)$ because
$\sum_d K_d'\le C_3N$. The same is true of the negative parts
for $\log b$. Telescope on each residue class modulo $j_0$ and
use the endpoint log bounds to obtain the two-sided variation
bound $O(N)$ for each jump size. Adjacent increments are
differences of a four-step and a three-step increment ending at
the same index. Hence, omitting the last four indices,
\begin{equation}\label{eq:rj-variation}
 \sum_d\left(\left|\log\frac{a_{d+1}}{a_d}\right|
             +\left|\log\frac{b_{d+1}}{b_d}\right|\right)\le C_4 N .
\end{equation}
This proves the needed variation statement even when the original
far row is smaller than every power of $r$.

\paragraph{Choice of the index.}
Take a uniformly random $k\in\mathcal I$, independent of the
configuration. By the sum bound, the fraction violating (i) for
either arm is at most $8C_3/K_0$. Choose $K_0$ so this is below
$1/1000$. This choice precedes the offsets. Let $J_0$ be the
maximum absolute binary logarithm of the offsets plus three.
For $|d-k|\le J_0$ require all needed losses at $d$ to be bounded
by $K_1$ and each available adjacent increment in
\eqref{eq:rj-variation} by $K_1$. Here one can enlarge
$\mathcal I'$ symmetrically to cover this range with six extra
indices at either end, still of length $N+O_{\mathcal O}(1)$.
Summing over shifts, grids and both arms shows the additional
excluded fraction is at most
$C(2J_0+1)(C_3+C_4)/K_1$. Take $K_1$ so this is below $1/1000$.
Telescoping between offsets now compares the averages by
$\exp(2J_0K_1)$. For the two suprema at $d$ use the preceding
one-sided bounds from $d-3$ for the near row and $d+3$ for the
far row. This gives (iii) with a fixed $R_0$, since the
normalization cancels. Choose $l,c_2$ by Lemma~\ref{lem:rj-mesh},
then take $r$ large for the exceptional estimates with just these
translations. Including discarded configurations the mean bad
fraction is below $1/100$ in either family. By Markov's inequality there is a common
index with bad mass at most $1/20$ in each family. This proves all four
claims.
\end{proof}

\subsection{Connections through intact tubes}

We prove the forms of \cite[Lemmas~8.4--8.7]{Goel} and
\cite[Lemma~5.2(v)]{GoelOrd} needed after erasure. Denote the
closed maximum-norm $d$-neighborhood of $A$ by $A^{(d)}$.
A lattice tube means its lattice points. All tubes below are
inside the local region $Q_{o(r)}$.

\begin{lemma}[Intact cube]\label{lem:rj-fold}
If all the bonds inside a local $Q_R(w)$ are intact in $J$ at
strength $\beta'$, then for every $z$ outside it, including a ghost,
\[
 G_J(z,u)\le C G_J(z,v)\qquad(u,v\in Q_{\delta R}(w))
\]
with absolute $C$ and sufficiently small fixed $\delta>0$.
\end{lemma}
\begin{proof}
Write $H(u)=G_J(z,u)$. If $Q_{200l}(u)$ is intact and excludes
$z$, then
\begin{equation}\label{eq:rj-fold}
 H(u)\le C l^{-3}\sum_{22l\le |v-u|\le138l} H(v).
\end{equation}
Here is the local folding argument, compare \cite[Appendix~A.3]{GoelOrd}. In a current from $u$ to $z$
follow an occupied path to its first point at distance $t_0$.
Take the signed coordinate vector that attains this distance, and its sums with
each of the other two coordinate vectors, signed towards the point. These are three
independent normals, and their scalar products with the displacement are at least $t_0$. One can therefore exclude any previously prescribed
proper subspace. For the chosen normal $n$ the path hits every
integer level $j\in[t_0/2,t_0]$ of $n\cdot(\cdot-u)$ by the first
exit. For fixed $n,j$ this event has pair weight at most
$H(u+2jn/|n|_2^2)$. To see this take the cube edges and their
mirror images, inside $Q_{3t_0}(u)$, keeping all other counts
fixed. For each pair of reflected edges we fix the total and label
the copies. All allocations of the copies to the two edges have equal weight, by homogeneity and the
factorials in the current weights. We fold onto the side of $u$. Using only the folded data, we select in
the folded support a path from $u$ to the first point on the plane
and one labeled copy along each of its edges,
and we interchange the sides of these copies. The involution preserves the
folded data and changes parity only at $u$ and its image. Forget
the reach restriction after switching. This proves the comparison.
Average over levels, summing over the fixed set of normals, at
$t_0=64l,4l,l$ successively, moving the starting point each time
and excluding the span of previous normals. All folds fit inside
$Q_{200l}(u)$. The first displacement is between $32l$ and $128l$
and the last two total at most $10l$. For a fixed independent triple
the final point determines all three levels. This proves
\eqref{eq:rj-fold}.

Take $l=\lfloor\delta R\rfloor$ for small $\delta$. In the summation
shell $S$ about $u$, $G_J(v,q)\asymp A_l$ for $q\in S$.
Indeed, if we isolate the interior at distance $R/2$ in the homogeneous
lattice, the correlation changes by $O(A_R)$, by \eqref{eq:rj-positive} and the shell
bound. By Griffiths' inequality the isolated interior gives a lower bound for $G_J$.
For small $\delta$ the loss is less than half the homogeneous
floor. The upper bound follows from Lemma~\ref{lem:rj-local}.
Use \eqref{eq:rj-visit} with endpoints $z,v$ and $\pi=\mathbf1_S$.
The row sum bound gives
\[
 (c A_l\sum_S H)^2\le C H(v) A_l\,l^3 A_l\sum_S H.
\]
Together with \eqref{eq:rj-fold} this yields the comparison, also
when the sum vanishes. Bounded radii follow by Griffiths along an
intact path.
\end{proof}

\begin{lemma}[Bridges and erasure]\label{lem:rj-bridges}
Let $\Gamma$ be a fixed polygonal path and
$\mathbb T=(h\Gamma)^{(\delta h)}$, for fixed $0<\delta<1$ and
$h\to\infty$, $h=o(r)$. Suppose every bond inside $\mathbb T$ is
intact in $J$. For marks $z,z'$ outside $(h\Gamma)^{(2\delta h)}$
and measures $U,V$ of mass at most one within $\delta h/10$
of the respective ends,
\begin{equation}\label{eq:rj-bridge}
 G_J(z,z')\ge c(\Gamma,\delta)\,G_J(z,U)G_J(V,z')/A_h .
\end{equation}
For two fixed paths at distance at least $\epsilon>0$ the probability
that a component of two vacua in \emph{any} $J$ touches both tubes
is at most $1/2$ for sufficiently small fixed $\delta$.
\end{lemma}
\begin{proof}
Use cubes of radius $\lfloor\delta h/4\rfloor$ along the path and
along segments from the endpoints to the supports of $U,V$.
After rounding their centers these cubes are intact. Consecutive
centers can be taken within half the comparison radius of
Lemma~\ref{lem:rj-fold}. A bounded chain then compares each of the
rows from $z,z'$ on the two supports and on a common cube $Q$
of side comparable to $\delta h$ with their respective values
$u,v$ at a fixed path point. If either vanishes we are done.
Use \eqref{eq:rj-visit} with $\pi=V_Q$. This gives
$(cuv)^2\le C G_J(z,z')uv A_{\lfloor\delta h\rfloor}$, proving
\eqref{eq:rj-bridge} by \eqref{eq:rj-power}.
For the second assertion cover each tube by $O_\Gamma(1/\delta)$
cubes of radius $2\delta h$. Their opposite pairs have separation
at least $\epsilon h/2$ for small $\delta$, hence by
Lemma~\ref{lem:rj-hit} their summed connection probabilities are
at most $C(\Gamma_1,\Gamma_2,\epsilon)\delta^{2p_--2}$.
\end{proof}

\begin{lemma}[A thin reserved tube]\label{lem:rj-thin}
Let $m_-<m<m_+$ be fixed multiples of $h$, and take marks
$i\in Q_{m_-}$ and $j\notin Q_{8m_+}^{\circ}$. Suppose the bounds
(ii)--(iv) of Lemma~\ref{lem:rj-regular} hold on $J$ at these
three scales for this pair. If $T$ is the $\rho h$-neighborhood of
a segment of length at most $D h$ with
$T\subset Q_{m_+}\setminus Q_{12m_-}$, then for small fixed $\rho$,
\[
 W_J(i,j)[C\cap T\ne\varnothing]\le
        C_7\rho^{p_--1}G_J(i,j).
\]
The constant depends only on $D$, the scale ratios and the regularity
constants, and is independent of the segment and $\rho$.
\end{lemma}
\begin{proof}
Cover by $O_D(1/\rho)$ patches of radius $2\rho h$.
For each patch the pin effects on $E_{m_\pm}$ are at most
$u_\pm=C A_{m_\pm}/\sqrt{A_{\lfloor\rho h\rfloor}}$
by Lemma~\ref{lem:rj-local}. Indeed the respective distances are
at least $4m_-$ and $m_+/2$ up to rounding, and the two geometry
ratios are fixed before taking $h$ large. Choose $\rho$ sufficiently
small that $u_\pm\le c\sqrt{A_{m_\pm}/K_1}$.
Apply \eqref{eq:rj-pin} at $m_-$ to $i$ and at $m_+$ to $j$.
By \eqref{eq:rj-hit} the cost for a patch is at most
\[
 \frac{C K_1^{2b_*}}{A_{\lfloor\rho h\rfloor}}\,
 G_J(i,V_{m_-})G_J(j,V_{m_+})
 \le \frac{C K_1^{2b_*}R_0^2}{c_2}
       \frac{A_m}{A_{\lfloor\rho h\rfloor}}G_J(i,j).
\]
The ratio costs $O(\rho^{p_-})$, proving the result.
\end{proof}

\subsection{Two successive changes of endpoint}

We now specify the scale choices. The following order keeps the
probability estimates independent of later geometric choices.
All scale ratios below are powers of two.
\begin{enumerate}[label=\textup{(\alph*)}]
\item Obtain $K_0$ in Lemma~\ref{lem:rj-regular} for four designated
offsets. Choose $M_1\ge4$ so \eqref{eq:rj-confine} costs at most
$1/10$ in relative mass at ratio $M_1$ whenever $K_m(J)\le K_0$.
\item Take $L\ge128M_1$, put $K_0'=K_0+C_6$, and take $M_2\ge4$
large enough for \eqref{eq:rj-protect} at $K_0'$ for a thickened
segment. Take $B\ge10^4(LM_2)^2$ large enough for
Lemma~\ref{lem:rj-separate} at ratio $B/(LM_2)^2$.
\item Use the following designated and auxiliary offsets, respectively,
\[
 \{1,L,B,B/L\},\qquad \{2^{-4},4LM_2,B/(32LM_2),8B\}.
\]
Obtain
$K_1,R_0,l,c_2$ and then choose $\rho>0$ small enough that
Lemma~\ref{lem:rj-thin} costs at most $1/(10R_0)$ on either side
for the segments below.
\item Fix the geometric cover and widths in the next subsection.
Finally take $t$ small enough for all these choices. Use the common
index in Lemma~\ref{lem:rj-regular}, writing $h=2^k$.
\end{enumerate}

For each of the two families separately use the notation
$(i,j;k',l')$ for its labels, with $i,k'$ retained. In the inner family the retained marks are the near ones, and in the outer family they are the far ones. Denote the
two original components by $C,D$. The cutting scales $m,n$ and
confinement conditions on their replacements $C_1,D_1$ are
\[
\begin{array}{c|c|c|c|c}
 & (i,j;k',l') & (m,n)&\mathcal C&\mathcal D\\ \hline
 {\rm inner}&(0,c;e,d)&(h,Lh)& C_1\subset Q_{M_1m}
           &D_1\subset Q_{M_2n}\\
 {\rm outer}&(a_\lambda,0;b_\lambda,z_\lambda)&(Bh,Bh/L)&
 C_1\cap Q_{m/M_1}=\varnothing&D_1\cap Q_{n/M_2}=\varnothing .
\end{array}
\]
For $u\in E_m$, let $T(u)$ be the closed $\rho h$-neighborhood
of the radial segment from $u$ to $2LM_2h\,u/|u|$ on the inner
side, and to $Bh\,u/(2LM_2|u|)$ on the outer side.
Use $F=\mathcal F_0$ on the inner side and $F=\mathcal F$ on
the outer side. Let $M_{\rm tot}$ denote the original mass on
the respective side. Put
\[
 \Gamma_1=\max_\lambda G_F(j,V_m)/A_m,\qquad
 \Gamma_2=\max_\lambda G_F(l',V_n)/A_n .
\]

\begin{lemma}[First cut]\label{lem:rj-first}
Let $N_1$ be the sum over labels of the mass
$V_m(du)M_F(i,u;k',l')(dC_1,dD)$ on
\[
 \mathcal C,\quad D\cap T(u)=\varnothing,\quad
 K_m(F-D),K_n(F-D)\le K_0 .
\]
Then $M_{\rm tot}\le C\Gamma_1 N_1$.
\end{lemma}
\begin{proof}
Keep the regular part, of mass at least $19M_{\rm tot}/20$.
Conditionally on the original pair sample a replacement by
\[
 V_m(du)\,\frac{W_{F-D}(i,u)(dC_1)}{H_D},
 \qquad H_D=G_{F-D}(i,V_m)>0 .
\]
Positivity follows from the band cut and positive original weight.
Confinement fails with probability at most $1/10$ by (i) and
\eqref{eq:rj-confine}. The density of the tip relative to $V_m$
is at most $R_0$ by (iii). Thus the extended weight with
$D\cap T(u)\ne\varnothing$ is bounded by the sum of
\[
 R_0\int V_m(du)\int W_F(i,j)(dC)\,
   \mathbf1_{\{\text{arm }D\text{ regular on }F-C\}}
   W_{F-C}(k',l')[D\cap T(u)\ne\varnothing].
\]
Here we exposed the original $C$ first and retained exactly the
regularity conditions for the opposite arm, which depend only on
$C$ and the labels. Apply Lemma~\ref{lem:rj-thin} with near and
far marks in the requisite order. Use
$(m_-,m_+)=(h/16,4LM_2 h)$ on the inner side and
$(Bh/(32LM_2),8Bh)$ on the outer side. The stated segments
and their tubes are within the required annuli, for small enough
$\rho$, and have lengths bounded by a fixed multiple of $h$.
This costs at most $M_{\rm tot}/10$ after summing labels.
Thus at least half the original mass remains.

Now retain only the two loss bounds depending on $D$, confinement
of $C_1$ and avoidance by $D$. Integrating out the original $C$
costs
\[
 \frac{G_{F-D}(i,j)}{H_D}
      \le C K_0^{P_*}\frac{G_F(j,V_m)}{A_m}
\]
by \eqref{eq:rj-cut}. Reverse the order of $D,C_1$ using
\eqref{eq:rj-vacant}. The remaining measure is precisely that of
$N_1$. This proves the first cut.
\end{proof}

\begin{lemma}[Second cut]\label{lem:rj-second}
Let $N_2$ be the mass, summed over labels, of
\[
 V_m(du)V_n(dv)M_F(i,u;k',v)(dC_1,dD_1)
\]
on the event $\mathcal C,\mathcal D,D_1\cap T(u)=\varnothing$. Then
$N_1\le C\Gamma_2 N_2$.
\end{lemma}
\begin{proof}
Fix the label, tip $u$ and $C_1$ in $\mathcal C$.
In the inner case $C_1\subset Q_n$, in the outer case it
misses $Q_{8n}$. Therefore $K_n(F-C_1-D)\le K_0+C_6$ on
the event defining $N_1$. Apply Lemma~\ref{lem:rj-protect}
on $F-C_1$ to $k',l'$ at $n$ with ratio $M_2$ and the fixed
reserved set $T(u)$. Its boundary constant is uniform by
Lemma~\ref{lem:rj-erasure}. We obtain
\begin{multline*}
 W_{F-C_1}(k',l')[D\cap T(u)=\varnothing,\ K_n(F-C_1-D)\le K_0']\\
 \le C\frac{G_F(l',V_n)}{A_n}
 W_{F-C_1}(k',V_n)[D_1\cap T(u)=\varnothing,\ \mathcal D].
\end{multline*}
Integrate against $V_m(du)W_F(i,u)(dC_1)$ with $\mathcal C$
and use \eqref{eq:rj-vacant}. Both avoidance requirements
have been preserved.
\end{proof}

\begin{corollary}[Weights after both cuts]\label{cor:rj-two}
The respective weights satisfy
\[
 N_2^{\rm in}\ge c I A_h^2/A_r^2,\qquad N_2^{\rm out}\ge c O .
\]
\end{corollary}
\begin{proof}
In the inner graph the rows from $c,d$ to the testing bands are
at most $C A_r$ by Griffiths comparison with the infinite homogeneous
pair and stability through the fixed multiples of $r$ in question.
Thus both $\Gamma_i$ cost at most $C(L) A_r/A_h$.
In the outer graph the discarded marks $0,z_\lambda$ are at
distance comparable to the corresponding band radii, so each
$\Gamma_i$ is bounded by Lemma~\ref{lem:rj-local}. Apply the two
preceding lemmas.
\end{proof}

\subsection{Transfer and recombination}

The two components of the inner cut are confined to $Q_{M_2 Lh}$.
Move their weights from $\mathcal F_0$ to $\mathcal F$. For a
fixed realization of both components the internal factors in
\eqref{eq:rj-vacant} coincide. If $A$ is their union, the remaining
factor is $(\E_F\phi_A)^2$ with the positive deletion factor of
Lemma~\ref{lem:rj-separate}. Its support, including the one-step
neighborhood, has radius $M_2Lh+1=o(r)$ because $h\le r^{1-\eta_0}$.
The kernels given $\partial Q_r$ coincide on the two graphs and
their densities on the support are comparable uniformly by
Lemma~\ref{lem:rj-local}. Thus the inner cut weight on $\mathcal F$
is at least a fixed multiple of $N_2^{\rm in}$, also with any
restrictions on the tips. We now work solely on $F=\mathcal F$.

\begin{lemma}[Separated bridges]\label{lem:rj-geometry}
For the four tips $u,v,u',v'$ of the inner and outer cuts in that
order there is a finite cover by products of windows
$N_1'\times N_2'\times N_3'\times N_4'$. The number of products
is bounded independently of $t$. For each product there are two
fixed polygonal paths $X,Y$ and a fixed width $\delta>0$ such
that, writing $\mathbb X=(hX)^{(\delta h)}$ and
$\mathbb Y=(hY)^{(\delta h)}$, the following hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The first and third windows are within $\delta h/10$ of
the respective ends of $hX$, and the second and fourth similarly
for $hY$. The retained marks are outside both doubled tubes.
\item Inside $Q_{M_2Lh}$ the tube $\mathbb X$ lies in $T(u)$
for each tip in the first window. Outside $Q_{Bh/(LM_2)}$ it
lies in $T(u')$ for each tip in the third.
\item The tube $\mathbb Y$ misses both $Q_{M_1 h}$ and the
exterior of $Q_{Bh/M_1}$. On every depleted graph the probability
of a two-vacuum connection from $\mathbb X$ to $\mathbb Y$
is at most $1/2$.
\end{enumerate}
\end{lemma}
\begin{proof}
Rescale all coordinates by $h^{-1}$. The four tips lie in the
compact continuum annuli of respective scales $1,L,B,B/L$.
The second and fourth tips have distance at least $\rho$ from the
respective radial segments by avoidance in the two cuts. These
weak inequalities give a compact set of tuples.
For one tuple follow the first radial segment, join to the inner end
of the outer radial segment through the open shell
$2LM_2<|z|<B/(2LM_2)$, then follow the outer segment in reverse.
This gives $X$. The polygonal join exists by connectedness, taking
short inward and outward pieces at the two boundary points.
The other two tips lie off $X$ in $L<|z|<7B/L$. Indeed their
distances to their respective radial segments are positive and
$6L<2LM_2$, $2B/L>B/(2LM_2)$. Join them in this shell by $Y$
avoiding $X$. One can perturb the intermediate vertices of a
polygonal path in the open shell to avoid a finite union of line
segments in three dimensions, since intersections with a given
segment exclude only a null set of perturbations.

The paths have positive separation. Take $\delta<\rho/4$ small
enough for Lemma~\ref{lem:rj-bridges} and for the strict clearances
in (i),(iii), using $L\ge128M_1$. The nonradial part of $X$ stays
outside $Q_{2LM_2}^{\circ}$ and inside $Q_{B/(2LM_2)}$.
The radial segments vary continuously in the endpoints in Hausdorff
distance. Shrink the windows so their change is less than $\rho/2$
and the tips stay within $\delta/10$ of the prescribed ends.
This proves (ii) as well. Take a finite subcover, then scale the
windows by $h$ and restrict to lattice sites. All constants for
these finitely many choices are uniform.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:relative-joining}]
By the product cover and Corollary~\ref{cor:rj-two}, some product
of windows carries, on $F$, a product of cut weights at least
\begin{equation}\label{eq:rj-window}
 c I O A_h^2/A_r^2 .
\end{equation}
Use these windows and restrict the four measures $V_h,V_{Lh},
V_{Bh},V_{Bh/L}$ to them without renormalizing, calling the
results $U_1',\ldots,U_4'$. Fix an outer label and abbreviate
$a_\lambda,b_\lambda$ by $a',b'$. Denote by $\Theta$ the joint
weight \eqref{eq:rj-vacant} of the displayed components with pairs
\[
 (0,U_1'),\quad(e,U_2'),\quad (U_3',a'),\quad(U_4',b')
\]
respectively for $C_1,D_1,C_2,D_2$. Use subscripts to specify
the graph and keep only the indicated pairs when fewer are displayed.
Let $\mathcal C_1,\mathcal C_2$ be the respective inner and outer
confinements of the first components. For $\mathcal D_1,\mathcal D_2$
use the second-component confinements and additionally require
avoidance of $\mathbb X$.

First expose the component $C$ from $0$ to $a'$ and restrict it
to miss $\mathbb Y$. Then $F-C$ contains the intact tube $\mathbb Y$.
By \eqref{eq:rj-bridge},
\[
 M_F(0,a';e,b')\ge \frac c{A_h}
 \int W_F(0,a')(dC)\,\mathbf1_{\{C\cap\mathbb Y=\varnothing\}}
      G_{F-C}(e,U_2')G_{F-C}(U_4',b').
\]
Restrict the two factors to $\mathcal D_1,\mathcal D_2$.
They are separated by the ratio $B/(LM_2)^2$.
Lemma~\ref{lem:rj-separate} bounds their product below by a constant
times their joint weight on $F-C$. By \eqref{eq:rj-vacant} we
can expose $D_1,D_2$ before $C$. The result is
\[
 M_F(0,a';e,b')\ge\frac c{A_h}
 \int_{\mathcal D_1\times\mathcal D_2}
       \Theta_F(dD_1,dD_2)\,
       W_J(0,a')[C\cap\mathbb Y=\varnothing],
 \quad J=F-D_1-D_2 .
\]

By \eqref{eq:rj-erase} the last weight is
$\E_J^{0,0}G_{J-\mathcal B}(0,a')$, where $\mathcal B$ is the union
of vacuum components meeting $\mathbb Y$. Restrict to
$\mathcal B\cap\mathbb X=\varnothing$. Both $D_i$ miss $\mathbb X$,
so that tube is intact on $J-\mathcal B$. Apply \eqref{eq:rj-bridge}
to $0,a'$ with $U_1',U_3'$, restrict the two factors to
$\mathcal C_1,\mathcal C_2$ and apply Lemma~\ref{lem:rj-separate}
once more. This gives
\[
 W_J(0,a')[C\cap\mathbb Y=\varnothing]\ge
 \frac c{A_h}\E_J^{0,0}\!\left[
   \mathbf1_{\{\mathcal B\cap\mathbb X=\varnothing\}}
   \Theta_{J-\mathcal B}(\mathcal C_1,\mathcal C_2)\right].
\]
For every nonnegative test $f$ of the two components, reversing this
erasure gives
\begin{align*}
 &\E_J^{0,0}\!\left[\mathbf1_{\{\mathcal B\cap\mathbb X=\varnothing\}}
          \Theta_{J-\mathcal B}(f)\right]\\
 &\quad=\int f\,\mathbf1_{\{(C_1\cup C_2)\cap\mathbb Y=\varnothing\}}
      \Prob^{0,0}_{J-C_1-C_2}(\mathbb X\not\leftrightarrow\mathbb Y)
      \,\Theta_J(dC_1,dC_2).
\end{align*}
Indeed the summands on either side for prescribed disjoint sets
$C_1,C_2,\mathcal B$ have the same internal factors and the
same squared ratio $Z_{J-C_1-C_2-\mathcal B}^2/Z_J^2$.
Every surviving site of $\mathbb Y$ must be erased, and after
exposing $C_1,C_2$ the restriction on the other components is
exactly nonconnection of the two tubes. In the required
confinements the indicator is one and the probability is at least
$1/2$ by Lemma~\ref{lem:rj-geometry}. Consequently
\[
 M_F(0,a';e,b')\ge
 \frac{c}{A_h^2}\Theta_F(\mathcal C_1,\mathcal D_1,
                         \mathcal C_2,\mathcal D_2).
\]

Finally separate the two inner components from the two outer
ones by Lemma~\ref{lem:rj-separate}. In the resulting product
restrict the two second components to miss $T(u)$ and $T(u')$
respectively, using the actual first-component tips. By
Lemma~\ref{lem:rj-geometry}(ii) these restrictions imply the
required avoidance of $\mathbb X$. What remains is exactly the
product of the two restricted cut weights for this label. Sum over
the outer labels and use \eqref{eq:rj-window}. The two factors
$1/A_h$ cancel $A_h^2$, giving \eqref{eq:rj-goal}.
\end{proof}

\section{Longer proofs for Section~\ref{sec:heat}}\label{app:heat}
\numberedas{2}

\subsection*{The choice of the constants for the windows}

Write $F_\beta$ for the lattice with the coupling $\beta$ on every bond. We call a choice $J$ of couplings between $\beta_c$ and $\beta$ a heated family below $F_\beta$, since a smaller coupling corresponds to a higher temperature, and we write $\mu^f_J$ for its free state. The local estimates of \cite{Huang} and \cite{Goel} extend to heated families by \cite[Theorem~2.5 and Proposition~2.7]{GoelOrd}, and we call the extensions lifted. If $t$ is small, they hold at all distances up to any fixed multiple of the scale $r$ below, and we call these distances the heated window.

Fix $\epsilon>0$. Choose the per-step loss $\eta$ of
\cite[Lemma~3.2]{Goel} so that $1+\eta\le L^{\epsilon/4}$, and then the
stability tolerance $\delta$ small enough for \cite[Lemma~3.2,
Corollary~3.3 and the proof of Proposition~3.6]{Goel} at this $\eta$,
and (for $\beta>\beta_c$) for their lifts in \cite[Proposition~2.7]{GoelOrd}
and for \cite[Theorem~2.5]{GoelOrd}. Fix $0<\kappa<\nu$ (so that the radius
below diverges) and a large integer $K$. Put
\[
 r=r(t)=\lfloor t^{-\nu+\kappa}\rfloor .
\]

\emph{The disordered side.} By \cite[Lemma~4.1]{Goel}, for all small $t$
the law $\mu_{\beta_c-t}$ is stable through $Kr$ at tolerance $\delta$
(in the sense of \cite[(1.5)]{Goel}), and so is every zero-field family
with couplings between $\beta_c-t$ and $\beta_c$.

\emph{The ordered side.} By \cite[Proposition~2.10 and
Remark~2.13]{GoelOrd} (first excess scale and uniformity on a window),
for all small $t$ and all $\beta'\in(\beta_c,\beta_c+t]$, the lattice
$F_{\beta'}$ and every heated family below it (couplings in
$[\beta_c,\beta']$) is two-sidedly stable through $Kr$, and the local
heated estimates \cite[Theorem~2.5]{GoelOrd} and the lifted screening
results \cite[Proposition~2.7]{GoelOrd} hold with input radii up to $Kr$,
in the free state $\mu^f_J$.

In both cases the relevant infinite-volume law is one of the window laws $\mu_\beta$, $\mu^f_\beta$ or $\mu^f_J$
of Section~\ref{ssec:heat-windows}. In the Markov property the finite-volume conditional law is
determined by the couplings in the set and on its boundary bonds.

\subsection*{Energy correlations in the window}

\begin{proof}[Proof of Proposition~\ref{prop:heat-window}]
The upper bound is Lemma~\ref{lem:heat-shell} with $s=\lfloor (n-3)/3\rfloor$.
For the lower bound we run the proof of \cite[Proposition~3.6]{Goel}
in the window law instead of the critical law, with three choices made
explicit. Let $z,w$ be the bases and $N=|w-z|_2$ (Euclidean, $n\le N\le\sqrt3\,n$).

\emph{(a) Scales and losses.} Use the annulus systems of
\cite[Lemma~3.2]{Goel} at $z$ and at $w$, from the fixed radius $s_0$ to
the final radius $s=s_0L^k$ with $6\le N/s<6L$. All windows involved
(both systems, their auxiliary shells, and one window containing both
final annuli) have lattice diameter at most $20Ls\le Kr$, so the transfer
estimates hold under the window hypothesis: for $\beta<\beta_c$ by
\cite[Lemma~3.2]{Goel} under \cite[(1.5)]{Goel}, for $\beta>\beta_c$ by its
lift \cite[Proposition~2.7]{GoelOrd} to heated free laws. Choose the cone
width $\kappa_0$ with $2\kappa_0+\kappa_0^2<(6L)^{-2E}/4$, and the
per-step loss so that \cite[(3.2)]{Goel} costs at most $N^{\epsilon/2}$
per arm, i.e.\ $((1-\epsilon')\lambda)^k\ge c\,(s/s_0)^{-E}N^{-\epsilon/2}$.
These choices fix $\eta$ and then the tolerance $\delta$; they are made in
addition to the upper-norm choice above.

\emph{(b) Uniform pairing.} Let $v^{(z)},v^{(w)}$ be the first basis
polynomials at the two final annuli, normalized by the Gram matrices
in the actual law. We claim that, for all sufficiently large $s$ and
all sufficiently small fixed $\delta$, uniformly in $h=(w-z)/s$ with
$6\le|h|_2\le 6L$,
\[
 \E\big[v^{(z)}v^{(w)}\big]\ge\tfrac12(6L)^{-2E}.
\]
Otherwise there are $s_j\to\infty$, $\delta_j\to0$ and $h_j\to h$
violating it. Apply \cite[Lemma~2.1]{Goel} (or its lift) on one window
containing both annuli. Wick bounds control the change of the smooth
tests under the translation $h_j\to h$, so the joint moments of the
finitely many smears, including the Gram matrices used for the
normalization, converge to their continuum values. By
\cite[(3.1)]{Goel} and the $L^2$ approximation of the scalar germ by the
first polynomial, the limit pairing is at least
$(6L)^{-2E}-\varepsilon_0>\frac12(6L)^{-2E}$, and this is a contradiction. Here $\varepsilon_0<\frac12(6L)^{-2E}$
is the fixed approximation error chosen for the polynomial. Only the critical
continuum field enters \cite[(3.1)]{Goel}; no translation invariance of
the perturbed law and no infinite-volume current tightness is used.

\emph{(c) Conclusion.} On each side invert the projected product of
\cite[(3.2)]{Goel} on the first coordinate vector and normalize the
input. By the cone invariance the two residual components change the
pairing by at most $2\kappa_0+\kappa_0^2<(6L)^{-2E}/4$. By the Markov
property the covariance of the two initial even functions equals the
pairing of their predictions on the final annuli, hence is at least
$\frac14(6L)^{-2E}c^2(s/s_0)^{-2E}N^{-\epsilon}\ge c_\epsilon n^{-2E-\epsilon}$.
The initial functions have fixed supports and bounded spin-monomial
coefficients (finite energy). The even-list estimate
\cite[Lemma~2.3, (2.15)]{Huang} (a finite random-current inequality,
valid in free cubes and passing to $\mu_\beta$ and $\mu^f_J$) and \cite[Lemma~3.4]{Goel}, applied in each
fixed box in turn, bound this covariance by a fixed multiple of
$\Cov(B_b,B_{b'})$. This gives $\Cov(B_b,B_{b'})\ge c_\epsilon n^{-2E-\epsilon}$.

Finally, $\mu^f_\beta=\frac12(\mu^+_\beta+\mu^-_\beta)$ by
\cite[Theorem~1]{Raoufi}, and the global spin flip maps $\mu^+_\beta$ to
$\mu^-_\beta$ and fixes $B_b$, $B_bB_{b'}$. Hence the first and second
moments of $B_b,B_{b'}$ agree in $\mu^f_\beta$ and $\mu^+_\beta$, and so
do the covariances.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:heat}\textup{(i)}}
\emph{Specific heat as a fluctuation sum.} For $\beta<\beta_c$,
\begin{equation}\label{eq:heat-sum}
 C(\beta)=3\sum_b\Cov_\beta(B_{b_0},B_b),
\end{equation}
with absolutely summable nonnegative terms. Indeed $\partial_\beta P=3u$
since the Gibbs state is unique, and $u'$ is computed as in the proof of
\cite[(1.10)]{Goel}: differentiate in free boxes. Write $G$ for the correlation of two spins. The switching lemma for random currents gives
$0\le\Cov(B_{\{i,j\}},B_{\{a,c\}})\le G(i,a)G(j,c)+G(i,c)G(j,a)$
\cite[(1.8)]{Goel}, an absolutely summable majorant uniformly on compact
subintervals of $(0,\beta_c)$ by comparison with the upper endpoint and
exponential decay \cite{DCT}.

\emph{Far tail.} Write $\xi$ for the correlation length. Supermultiplicativity
of the axial pair gives $G(ke_1)\le e^{-k/\xi}$, and reflection gives
$G(x)\le G(|x|e_1)$ \cite[Lemma~2.1(b)]{GoelOrd} (the proof there is
valid at every $\beta$). So for $|b-b_0|=k\ge2$ the majorant above is at
most $2e^{-2(k-1)/\xi}$. By \cite[Theorem~1.1]{Goel}, $\xi\le t^{-\nu-\kappa/2}$
for small $t$. Put $M=t^{-\nu-\kappa}$. Then
\begin{equation}\label{eq:heat-far}
 \sum_{|b-b_0|\ge M}\Cov(B_{b_0},B_b)\le C\sum_{k\ge M}k^2e^{-2(k-1)/\xi}
 \le C\exp(-t^{-\kappa/2})
\end{equation}
for small $t$.

\emph{Upper bound.} Put $n_1=\lfloor Kr/(10^3L)\rfloor$. Split the sum
\eqref{eq:heat-sum} into $|b-b_0|<n_1$, the middle range
$n_1\le|b-b_0|<M$, and \eqref{eq:heat-far}. In the first range use
Proposition~\ref{prop:heat-window} (and $\Cov\le1$ for $n<n_0$). In the
middle use Lemma~\ref{lem:heat-shell} with $s=\lfloor n_1/3\rfloor-1$,
which bounds every such term by $C_\epsilon r^{-2E+2\epsilon}$ ($K,L$
being fixed). This gives
\[
 C(\beta)\le C_\epsilon\Bigl(1+\sum_{n\le n_1}n^{2-2E+2\epsilon}\Bigr)
 +C_\epsilon M^3r^{-2E+2\epsilon}+1 .
\]
If $E<3/2$ the first sum is at most $C r^{3-2E+2\epsilon}$ (as $n_1\le Cr$), and
$M^3r^{-2E+2\epsilon}=t^{-\nu(3-2E)-O(\kappa+\epsilon)}$. If $E>3/2$,
choose $\epsilon<(2E-3)/4$: the first sum converges, and
$M^3r^{-2E+2\epsilon}\to0$ for $\kappa$ small. If $E=3/2$ both are
$t^{-O(\kappa+\epsilon)}$. In all cases
$C(\beta_c-t)\le t^{-\alpha-O(\kappa+\epsilon)}$ for small $t$.

\emph{Lower bound.} All terms in \eqref{eq:heat-sum} are nonnegative, and
the diagonal term is $1-u^2\ge c>0$ near $\beta_c$. If $E<3/2$, choose
$\epsilon<(3-2E)/2$. Proposition~\ref{prop:heat-window} gives
\[
 C(\beta)\ge c_\epsilon\sum_{n_0\le n\le Kr/(10^3L)}n^{2-2E-\epsilon}
 \ge c\,r^{3-2E-\epsilon}=t^{-\nu(3-2E)+O(\kappa+\epsilon)} .
\]
Letting $\kappa,\epsilon\downarrow0$ proves $C(\beta_c-t)=t^{-\alpha+o(1)}$
and the boundedness when $E>3/2$.

\emph{Energy deficit.} The free infinite-volume expectation of $B_{b_0}$
is a supremum of continuous nondecreasing functions of $\beta$, hence
left-continuous, and $u(\beta_c)$ is its value at the unique critical
state. Thus $u(\beta_c)-u(\beta_c-t)=\int_0^tC(\beta_c-s)\,ds/3$, which is
$t^{1-\alpha+o(1)}$ by the two bounds (integrate over $[t/2,t]$ for the
lower bound). \qed

\subsection*{The energy excess}

\begin{proof}[Proof of Lemma~\ref{lem:heat-bdry}]
Let $\mu=\mu^f_\beta$, the window law of $F_\beta$. Let $m=\lfloor n/C_1\rfloor$
with a fixed large $C_1\ge C_0$ from \cite[Theorem~2.5(iii)]{GoelOrd}. Put
$g=\E_\mu[B_{b_0}\mid\sigma_{\Z^3\setminus Q_{m-1}}]$; by the Markov property
it is a function of the spins on the layer $\{|z|=m\}\subset Q_m$, and it is the same function for every Gibbs state of every
coupling family that equals $\beta$ on the bonds meeting $Q_n$. For an
outer configuration $\eta$ on $\Z^3\setminus Q_{n-1}$ let $k(\eta)$ be the
conditional expectation of $g$ given $\eta$; by the Markov property it
depends only on finitely many spins of $\eta$, and it is again the same
function for $J$ and $J'$. So $\E_{\mu_J}B_{b_0}=\E_{\mu_J}k$ and
$\E_{\mu_{J'}}B_{b_0}=\E_{\mu_{J'}}k$, and it suffices to show
$|k(\eta)-\E_\mu g|\le C_\epsilon n^{-E+\epsilon}$ for every $\eta$.

By \cite[Theorem~2.5(iii)]{GoelOrd}, the joint law under $\mu$ of the
spins of $Q_m$ and of $\Z^3\setminus Q_{n-1}$ has density in
$[1-\theta,1+\theta]$ relative to the product of the marginals, with
$\theta=C\sqrt{A_n/A_m}\le1$ for $C_1$ large. Since every boundary
configuration has positive probability (finite energy) and the
conditional law depends only on finitely many outer spins, the
conditional law of $\sigma_{Q_m}$ given any $\eta$ has density
$\rho_\eta\in[1-\theta,1+\theta]$ relative to its $\mu$-marginal. Hence
\[
 |k(\eta)-\E_\mu g|=\bigl|\E_\mu[(g-\E_\mu g)(\rho_\eta-1)]\bigr|
 \le\theta\,\|g-\E_\mu g\|_{L^2(\mu)}\le C_\epsilon m^{-E+\epsilon}
\]
by the lifted \cite[Corollary~3.3]{Goel} at radius $m-1$ in the window
(\cite[Proposition~2.7]{GoelOrd}), since $m\le Kr$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:heat-excess}]
Let $n=\lfloor Kr/10^3\rfloor$. Let $J_1=F_\beta$, let $J_2$ equal $\beta$ on
the bonds meeting $Q_n$ and $\beta_c$ elsewhere, and $J_3=F_{\beta_c}$. All three
are heated families below $F_\beta$, hence in the window. Use their free
states. Then $u(\beta)=\E^f_{J_1}B_{b_0}$ and $u(\beta_c)=\E^f_{J_3}B_{b_0}$.
By Lemma~\ref{lem:heat-bdry}, $|\E^f_{J_1}B_{b_0}-\E^f_{J_2}B_{b_0}|\le C_\epsilon n^{-E+\epsilon}$.

Interpolate $J^{(\lambda)}=J_3+\lambda(J_2-J_3)$, $\lambda\in[0,1]$, which
changes only the finitely many bonds meeting $Q_n$. In free boxes
$\Lambda\supset Q_{n+1}$ the derivative of $\langle B_{b_0}\rangle$ is
$t\sum_{b\cap Q_n\ne\emptyset}\Cov_{\Lambda,J^{(\lambda)}}(B_{b_0},B_b)$,
a finite sum of terms in $[0,1]$ that converge as $\Lambda\uparrow\Z^3$
to the covariances in $\mu^f_{J^{(\lambda)}}$. By dominated convergence
\[
 \E^f_{J_2}B_{b_0}-\E^f_{J_3}B_{b_0}
 =t\int_0^1\sum_{b\cap Q_n\neq\emptyset}\Cov^f_{J^{(\lambda)}}(B_{b_0},B_b)\,d\lambda .
\]
Each $J^{(\lambda)}$ is heated below $F_\beta$, so Lemma~\ref{lem:heat-shell}
applies to it (its proof uses only the lifted Corollary~3.3 and the
Markov property, both available for heated families in the window). Use
$s=\lfloor|b-b_0|/4\rfloor$ for $|b-b_0|\ge12$ (and the trivial bound
below that), which fits the shell cutoff for every bond meeting $Q_n$.
It gives $\Cov\le C_\epsilon\max(1,|b-b_0|)^{-2E+2\epsilon}$, and the sum is at
most $C_\epsilon n^{(3-2E+2\epsilon)_+}\log n$. Therefore
\[
 u(\beta)-u(\beta_c)\le C_\epsilon n^{-E+\epsilon}
 +C_\epsilon\,t\,n^{(3-2E+2\epsilon)_+}\log n .
\]
With $n\asymp t^{-\nu+\kappa}$ the first term is $t^{\nu E-O(\kappa+\epsilon)}$
and the second is $t^{1-\nu(3-2E)_+-O(\kappa+\epsilon)}$. Both are at most
$t^{1-\alpha-O(\kappa+\epsilon)}$, since $\nu E=1-\nu(3-2E)\ge1-\alpha$.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:heat}\textup{(ii)} and \textup{(iii)}}
\emph{Integration inequality.} For $\beta_c\le\beta<\beta'$,
\begin{equation}\label{eq:heat-fatou}
 u(\beta')-u(\beta)\ge\frac13\int_\beta^{\beta'}S^+(s)\,ds .
\end{equation}
Indeed in plus boxes $\Lambda$, $u_\Lambda(s)=\langle B_{b_0}\rangle^+_{\Lambda,s}$
is smooth with $u_\Lambda'\ge\sum_{b\subset\Lambda}\Cov^+_{\Lambda,s}(B_{b_0},B_b)$,
all terms nonnegative by Griffiths (equality if only interior couplings
vary; if the couplings to the plus boundary are varied too, the extra
terms $\Cov^+_{\Lambda,s}(B_{b_0},\sigma_x)$ are also nonnegative). As $\Lambda\uparrow\Z^3$,
$u_\Lambda\to u$ (plus correlations are decreasing limits) and each
covariance converges to $\Cov^+_s$. Fatou's lemma for the double
integral-sum gives \eqref{eq:heat-fatou}. Plus correlations are also
infima of continuous nondecreasing functions, so $u$ is right-continuous
at $\beta_c$ with $u(\beta_c+)=u(\beta_c)$ by uniqueness at $\beta_c$
\cite{ADS}; thus \eqref{eq:heat-fatou} also holds with $\beta=\beta_c$.

\emph{Pointwise lower bound.} $S^+\ge3(1-u^2)\ge c$. If $E<3/2$,
Proposition~\ref{prop:heat-window} at $\beta=\beta_c+t$ and
$\Cov^+=\Cov^f$ give $S^+(\beta_c+t)\ge c\,r^{3-2E-\epsilon}=t^{-\alpha+O(\kappa+\epsilon)}$.
Monotonicity of the window in $\beta'$ \cite[Remark~2.13]{GoelOrd} makes
this uniform for $\beta'\in[\beta_c+t/2,\beta_c+t]$.

\emph{Pointwise upper bound.} Fix $\lambda>0$ and put $M=t^{-\nu-\lambda}$; as
above $r=\lfloor t^{-\nu+\kappa}\rfloor$ with $0<\kappa<\nu$.

\emph{Near bonds.} Repeat the first two ranges of the proof of (i) in
$\mu^f_\beta$, with $\Cov^+=\Cov^f$: Proposition~\ref{prop:heat-window}
below $n_1$, and Lemma~\ref{lem:heat-shell} with $s=\lfloor n_1/3\rfloor-1$
for $n_1\le|b-b_0|\le M$; both hold in the heated window. The bonds with
$|b-b_0|\le M$ contribute at most
\[
 C_\epsilon\Bigl(1+\sum_{1\le j\le n_1}j^{2-2E+2\epsilon}+M^3r^{-2E+2\epsilon}\Bigr)
 \le C_\epsilon\,r^{(3-2E+2\epsilon)_+}\log r+C_\epsilon\,t^{-\nu(3-2E)-3\lambda-O(\kappa+\epsilon)},
\]
where the logarithm is needed only when $3-2E+2\epsilon=0$.

\emph{Far bonds.} The switching majorant used for \eqref{eq:heat-far} is
useless for $\beta>\beta_c$ because $G\ge m^2$. Instead, by
Theorem~\ref{thm:low-allt}, $\limsup_{t\downarrow0}\log\xi'(\beta_c+t)/\log(1/t)\le\nu$,
so Lemma~\ref{lem:low-reduction} applies: the bonds at distance at least
$t^{-\nu-\lambda}$ contribute to $S^+(\beta_c+t)$ less than every power of $t$,
for all small $t$.

\emph{Conclusion.} Hence $S^+(\beta_c+t)\le t^{-\alpha-3\lambda-O(\kappa+\epsilon)}$
for every small $t$. Let $\lambda,\kappa,\epsilon\downarrow0$; with the pointwise
lower bound this gives $S^+(\beta_c+t)=t^{-\alpha+o(1)}$. If $E>3/2$, fix
$0<\epsilon<E-3/2$, so the window sum converges. Up to rounding,
$M^3r^{-2E+2\epsilon}=t^{\nu(2E-3-2\epsilon)-3\lambda-(2E-2\epsilon)\kappa}$; fix
$\lambda,\kappa>0$ so small that this exponent is positive. Then $S^+$ is
bounded, and $S^+\ge c$ is the lower bound.

\emph{Energy excess.} The upper bound is Proposition~\ref{prop:heat-excess}.
The lower bound is \eqref{eq:heat-fatou} on $[\beta_c+t/2,\beta_c+t]$ with
the pointwise lower bound.

\emph{(iii).} If $\kappa\ge\nu$, the range $n_0\le n\le t^{-\nu+\kappa}$ is empty
for small $t$, so we may assume $0<\kappa<\nu$.
For $\beta<\beta_c$ this is Proposition~\ref{prop:heat-window}
for $n\le Kr/(10^3L)$, with $\kappa$ replaced by $\kappa/2$ (so that
$t^{-\nu+\kappa}\le Kr/(10^3L)$ for small $t$), and with $\epsilon/4$ in place
of $\epsilon$, so that the constants $C_{\epsilon/4},c_{\epsilon/4}$ are absorbed
for $n\ge n_0$. For $\beta>\beta_c$ use the same
proposition and $\Cov^+=\Cov^f$.
\qed

\subsection*{The specific heat below the critical temperature}

\begin{proof}[Proof of Remark~\ref{rem:heat-below}]
We choose $t_0$ by Theorem~\ref{thm:low-allt} so that $\xi'(\beta_c+t)\le t^{-\nu-1}$ for $0<t<t_0$, and we fix a compact interval $I\subset(\beta_c,\beta_c+t_0)$. Then $\ell=\sup_I\xi'$ is finite, and by the proofs of Lemma~\ref{lem:low-ir} and Proposition~\ref{prop:low-cross} we have $\langle\sigma_0;\sigma_x\rangle^+_\beta\le e^{-|x|/\ell}$ for all $x$ and all $\beta\in I$. By the GHS inequality \cite{GHS70} the truncated correlation of two spins in a plus box is at most the one in a larger plus box, and hence at most the one in infinite volume. The covariance bound in the proof of Lemma~\ref{lem:low-reduction} uses only positive association. So in every plus box $\Lambda$ and for all $\beta\in I$ we have
\[
 0\le\Cov^+_{\Lambda,\beta}(B_{b_0},B_b)\le4e^{(1-|b-b_0|)/\ell},\qquad
 0\le\Cov^+_{\Lambda,\beta}(B_{b_0},\sigma_x)\le2e^{(1-|x|)/\ell}.
\]
We differentiate the mean of $B_{b_0}$ in $\Lambda$ with respect to $\beta$. The bonds to the boundary contribute a sum of terms of the second kind, and this sum tends to zero uniformly on $I$ as $\Lambda\uparrow\Z^3$. By dominated convergence we have equality in \eqref{eq:heat-fatou} on $I$. For products of an even number of spins the mean in the plus state is right-continuous in $\beta$, the mean in the free state is left-continuous, and the two agree \cite[Theorem~1]{Raoufi}. So every covariance $\Cov^+_\beta(B_{b_0},B_b)$ is continuous on $I$, and by the first bound $S^+$ is continuous on $I$ as well. Hence $\partial_\beta u=S^+/3$. Finally, we have $\partial_\beta P=3u$ by differentiation in free boxes, and therefore $\partial_\beta^2P=S^+$.
\end{proof}

\section{Longer proofs for Section~\ref{sec:lowT}}\label{app:lowT}
\numberedas{3}

\subsection*{The infrared bound}

\begin{proof}[Proof of Lemma~\ref{lem:low-ir}]
The Fourier transform
$S(k)=\sum_x T(x)\exp(\mathrm i k\cdot x)$, $k\in[-\pi,\pi]^3$,
is nonnegative by positive definiteness. We obtain two comparisons
by reflection. For $b=e_i$ or $b=e_i-e_j$ with $i\ne j$ and
$q\in\R^3$ with $q\cdot b=0$, set
\[
    a_l=\sum_{b\cdot x=l}\exp(\mathrm i q\cdot x)\,T(x).
\]
Reflection and inversion make this sequence real and even.
The matrix $(a_{i+j})_{i,j\ge0}$ is positive semidefinite. Indeed
the number $b\cdot x$ changes by at most one along a nearest-neighbor bond, so no bond
crosses the plane $b\cdot x=0$, and this plane separates the two open sides. In symmetric
finite plus volumes, conditional on that plane the two halves are
independent mirror copies. This proves reflection positivity
$\langle\vartheta(\overline{F})F\rangle\ge0$ for complex functions
on a half-space and the reflection $\vartheta$. The inequality
passes to the infinite plus law. Use the centered spins on each
layer summed with weights $\exp(\mathrm i q\cdot x)$ over a growing
common tangential box. Divide their reflection Gram matrix by
the number of sites in the central slice. Since the slices are
translates of the same rank-two lattice, for each fixed displacement
the fraction of overlapping sites tends to one. Absolute summability
gives the stated matrix. For $b=e_i$ reflection at $x_i=-1/2$ gives
also positivity of $(a_{i+j+1})_{i,j\ge0}$, by expanding each
crossing weight as $\cosh\beta(1+\sigma_u\sigma_v\tanh\beta)$.

By the Hamburger moment theorem $a_l$ for $l\ge0$ are the moments
of a positive measure supported on $[-\rho,\rho]$ for some $\rho<1$,
where the support bound follows from exponential decay of the even
moments. For a coordinate normal the shifted matrix implies support on
$[0,\rho]$ by approximating continuous functions by polynomials in
$\int u |P(u)|^2\,d\mu(u)\ge0$. Summing the Fourier series gives
\[
 S(q+\theta b)
  =\int \frac{1-u^2}{(1-u)^2+2u(1-\cos\theta)}\,d\mu(u).
\]
Thus $S$ decreases in each $|k_i|$ separately and for $0<z\le s\le\pi$
\[
 S(ze_1)\le\frac{\sin^2(s/2)}{\sin^2(z/2)}S(se_1).
\]
For a diagonal normal the integrand at $|\theta|<\pi$ is bounded by
$\sec^2(\theta/2)$ times its value at zero, since
$4|u|\le(1-u)^2$ when $u<0$. Setting $\theta$ to zero averages the two
corresponding frequencies. With $s=1/r$ perform this operation first on
coordinates $1,2$, then on $2,3$, and use coordinate monotonicity to get
\[
 S(s,0,0)\le C S(s/2,s/4,s/4)\le C S(k)\qquad (|k|\le s/4).
\]
On the last cube the product of three Fej\'er kernels of order $r$ is
at least $cr^3$. Its integral against $S$ in normalized Haar measure
is at most $\chi_T(r)$ by the triangular Fourier coefficients and
$T\ge0$. Consequently $S(s,0,0)\le C\chi_T(r)$, whence
\[
 S(k)\le C\chi_T(r)\bigl(1+(r|k|)^{-2}\bigr)\qquad(k\ne0).
\]
For the Fourier transform $W_R$ of the uniform probability on $Q_R$,
Parseval gives $\int |W_R|^2=|Q_R|^{-1}$. Also
$\int |W_R(k)|^2 |k|^{-2}\,dk=O(R^{-1})$ by splitting at $1/R$,
using $|W_R|\le1$ inside and Parseval outside. Integration yields the
variance bound. Every displacement in $Q_R$ has weight at least
$c/R^3$ in the variance, giving the bound on $\chi_T(R)$.

Reflection Cauchy--Schwarz across the midpoint plane normal to a
largest coordinate gives $T(x)\le T(|x|e_1)$. We also need the
inward reflection inequality. Let $\vartheta$ reflect across a
coordinate site or bond plane or a diagonal site plane.
For $a,b$ in the same half, $G(a-b)\ge G(a-\vartheta b)$.
To see this, we compare each spin with its mirror image in symmetric plus volumes.
We condition on the set where the two disagree, on the spins where they agree, and on the
spins of the plane. The signs of the differences on the disagreement set
form a zero-field ferromagnet, since at a bond plane the crossing bonds
give constants there. So the expected product of the two spin differences
is nonnegative. We expand it and take the limit.
Starting from $(R,0,0)$, reflect towards zero first across
$x_1-x_2=R-j$, then across $x_1-x_3=R-j-l$, to reach
$(R-j-l,j,l)$. For $1\le j,l\le R/8$ decrease the first coordinate by
a coordinate reflection to any integer in $[R/4,R/2]$. Each resulting
$T$ is at least $T(Re_1)$, so $\chi_T(R)\ge c R^3 T(Re_1)$,
with bounded $R$ covered by the displacement zero.
\end{proof}

\subsection*{The lower bounds and the reduction to the correlation length}

\begin{proof}[Proof of Proposition~\ref{prop:low-cross}]
Use $A_l$ of \cite[(1.3)--(1.4)]{Goel}. For any sufficiently small
fixed $a>0$, put $r=\lfloor t^{-\nu+a}\rfloor$. The first-excess
bound \cite[Proposition~2.10]{GoelOrd} with $a/2$ puts $Q_r$ strictly
inside the stability window. Even pairs of the free and plus states
coincide by \cite[Theorem~1]{Raoufi}. By Griffiths and stability,
$G_c(x)\le G(x)\le C A_{1\vee |x|}$ on $Q_r$, while
$m^2=t^{\nu p+o(1)}=o(A_r)$ by \cite[Theorem~1.1]{GoelOrd}. Hence
\[
 T(re_1)\ge c A_r,\qquad \chi_T(r)\asymp r^3 A_r=r^{3-p+o(1)}.
\]
We apply reflection positivity to the linear combinations of the centered spins $\sigma_{ne_1}-m$ with $n\ge0$, for the planes orthogonal
to $e_1$ through sites and through midpoints of bonds. Since $T(ne_1)$ tends to zero, this shows that $T(ne_1)=\int u^n\,d\mu_0(u)$
for a measure $\mu_0$ on $[0,1)$. We take $n$-th roots and see that $\exp(-1/\xi')$ is the largest point of the support of $\mu_0$. Thus $T(ne_1)$ is nonincreasing and at most
$T(0)\exp(-n/\xi')$. In particular $\xi'\ge c r/\log r$.
Use $\chi'\ge\chi_T(r)$ and send $a$ to zero for the two lower bounds.
For $R\ge t^{-\nu-b}$, Lemma~\ref{lem:low-ir} gives
\[
 \frac{\Var^+_\beta M_R+\sup_{|x|\ge R}T(x)}{m^2}
 \le C\frac{r A_r}{R m^2}=O\bigl(t^{b-a(p-1)+o(1)}\bigr).
\]
Choose $a(p-1)<b$. This proves the variance and crossover assertions.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:low-reduction}]
The axial bound and $T(x)\le T(|x|e_1)$ make the sum of $T$ outside
$Q_R$, $R=\lceil t^{-\nu-b}\rceil$, smaller than every power.
For $r$ as in Proposition~\ref{prop:low-cross} the sum inside is at
most $C(R/r)^2 r^3 A_r$ by Lemma~\ref{lem:low-ir}. Send $a,b$ to zero.
For the bonds we first prove a bound for local functions $f,g$. Let $c_i$ and $d_j$ be the largest absolute changes of $f$ and $g$
when we flip the spins at $i$ and $j$, divided by two, and put $\phi=\sum_ic_i\sigma_i$ and $\psi=\sum_jd_j\sigma_j$.
Then $\phi\pm f$ and $\psi\pm g$ are increasing functions, and by positive association each of $\phi\pm f$ has a nonnegative covariance
with each of $\psi\pm g$. If we add the two covariances with equal signs, we obtain $2\Cov^+_\beta(\phi,\psi)+2\Cov^+_\beta(f,g)\ge0$,
and the two with opposite signs give $2\Cov^+_\beta(\phi,\psi)-2\Cov^+_\beta(f,g)\ge0$.
This gives $|\Cov^+_\beta(f,g)|\le\sum_{i,j}c_i d_j T(i-j)$.
Apply it to the two bonds, allowing a bounded shift in distance.
\end{proof}

\subsection*{The two comparisons}

\setcounter{equation}{1}%
\begin{proof}[Proof of Lemma~\ref{lem:low-relative-join}]
Write $\rho=G_{\mathcal F}(a,b)$, $q=1-\rho^2>0$ and
$W_{ij}=\Cov_{\mathcal F}(\sigma_i\sigma_j,\sigma_a\sigma_b)=qD_{ij}/2$.
By \cite[(1.8)]{Goel} and \cite[(3.1)]{GoelOrd} the two nonnegative
masses $M_{\mathcal F}(0,a;z,b)$ and $M_{\mathcal F}(0,b;z,a)$
sum to $W_{0z}$ and differ by $q(V_0U_z-U_0V_z)/2$.
This proves the first inequality. Put $P=\sum_{f\subset Q_r}W_f$.
If $W_{0z}\le r^{-K}P$ we are done. Otherwise choose the order
$(a',b')$ of $(a,b)$ giving the larger mass
$O=M_{\mathcal F}(0,a';z,b')\ge W_{0z}/2>r^{-K}P/2$.

In a separate sufficiently large free cube $\mathcal F_0$ at $\beta'$,
\cite[Corollary~2.8]{GoelOrd} supplies ordinary marks $c,d$ at
distances comparable to $r$ with
$I=M_{\mathcal F_0}(0,c;e,d)\ge c_{\eta_0} A_r r^{-E-\eta_0}$.
Indeed the first-excess bound with $\alpha_0/2$ gives the required
fixed multiples of $r$ in the heated window. Take $C_0$ large enough
for the marks, the inner floor and $C_0>K+1$. Apply
Proposition~\ref{prop:relative-joining} of Appendix~\ref{sec:relative-joining}
to this single outer label, enlarging $D_0$ to at least one.
Its reference $G_*=G_{\beta'}+C_*A_r$ permits the inner pair to
be cut on $\mathcal F_0$ and transferred only after confinement.
We obtain
\begin{equation}\label{eq:low-aim}
 W_{0e}\ge M_{\mathcal F}(0,a';e,b')\ge c\,IO/A_r^2
       \ge c'\,r^{-E-\eta_0}O/A_r .
\end{equation}
Use $W_{0z}\le 2O$ and divide by $q/2$.
\end{proof}

In the situation of Proposition~\ref{prop:low-plane-field} we prove the following bound, and then we deduce \eqref{eq:low-field-odds} from it.
\setcounter{equation}{3}%
For $0<h\sqrt{A_l}\le1$, keep $h$ and the weights fixed. Let
$U_x,V_x$ be the means under the local tilts by $\exp(hX)$ and
$\exp(-hX)$ of the infinite plus state at $\beta'\in[\beta_-,\beta]$.
Then
\begin{align}
 \frac1{nt^{1+a}m_-}\int_{\beta_-}^{\beta}
   \sum_i (U-V)(\pi_i)\,d\beta'
 &\le C\left(\frac{h A_l}{m_-}+\frac{r^{-10}}{m_-}\right)
   \notag\\
 &\quad+C\frac{h\sqrt{A_l}}{t^{1+a}}\,
 \frac{A_r^{3/2}}{m_-^3}\,r^{E-3+4\eta_0+2\kappa}.
 \label{eq:low-average}
\end{align}

\setcounter{equation}{5}%
\begin{proof}[Proof of Proposition~\ref{prop:low-plane-field}]
Work first in a sufficiently large plus box. Represent its boundary
by a terminal $a'$ and couple another terminal $b'$ to the patches
with strengths $h\pi_i(x)$. Keep $a'$ positive when computing the
two means with $b'$ prescribed. Write $w_x=U_x-V_x\ge0$. Put
$R=\lceil C_1r\rceil$ and $P_i=Q_{10R}(z_i)\setminus Q_{5R}(z_i)$.

\paragraph{From a patch to its surrounding shell.}
We first show
\begin{equation}\label{eq:low-shell}
 w(\pi_i)\le C h A_l+
       C r^{2\kappa}|P_i|^{-1}\sum_{x\in P_i}w_x+C r^{-10}.
\end{equation}
Remove the field on patch $i$ for both signs. Its restoration
changes the two averages by at most $C h A_l$ each, by integration
of \cite[Corollary~1.3]{DSS}, the energy bound and Griffiths at
$\beta'\le\beta$. Elsewhere the response can only increase on
restoring the field by monotonicity in the applied fields.

With the patch field absent and $b'$ free, write $f=\sigma_{b'}$,
$Q=\Var f>0$. The remaining response at $x$ is
$2\Cov(f,\sigma_x)/Q$. For a set $B$ inside $Q_{12R}(z_i)$ write
$D(f,B)$ for the difference in the means of $f$ under the two
constant pins on $B$. This is the range over all assignments.
It is bounded by $C Q$. Indeed condition on the ordinary shell at
radius $16R$. Inside, the conditional kernel is the homogeneous
pinned one. Use the final, comparable-gap clause of
\cite[Theorem~2.5(iv)]{GoelOrd} on the lattice with $L=R$.
The diameter of $B$ is at most $24R$ and its distance to the
shell is at least $4R$. Thus for each shell assignment the density
on $B$ is comparable with the homogeneous marginal.
Mixing over shell assignments given either value of $f$ preserves
this comparison. Put $p=\Prob(f=1)$ and let $L$ be the ratio of
the two conditional probabilities of a given assignment on $B$
under $f=1$ and $f=-1$. Then $c\le L\le C$ and
\[
 \left|\E[f\mid\text{assignment}]-\E f\right|
 =\frac{2p(1-p)|L-1|}{pL+1-p}\le C Q,\qquad Q=4p(1-p).
\]
This also controls the difference of the two extreme posterior means.

Choose an integer radius uniformly in $[7R,8R]$ and reveal its shell
in pieces of side at most $d=\lfloor r^{1-\kappa}\rfloor$ on the
faces, assigning seams once. Enclose each piece in a cube $B$ of
radius $d$ about one of its sites. For $x\in Q_R(z_i)$ the covariance
of $f$ and $\sigma_x$ is the sum of expected products of the two
conditional-mean martingale increments, by separation at the last
reveal. Each spin increment is bounded by $C\sqrt{A_r}$ by comparison
with the two constant assignments on a closer shell. Each expected
absolute increment for $f$ is bounded by $D(f,B)$. Indeed the law of
earlier pins given the new piece all plus dominates its unconditional
law, and the reverse holds for all minus. Average the conditional
range for the actual piece before enlarging it to $B$. Thus
\[
  \Cov(f,\sigma_x)\le C\sqrt{A_r}\,\E_{\rm rad}\sum_B D(f,B).
\]
Fix a sufficiently large integer enlargement factor $L_0$ and
choose $J$ with $\kappa(J-2)>10$. Use \cite[(2.2)]{Goel} in its
heated form \cite[Proposition~2.7]{GoelOrd} with coefficient
$L_0^{-J}$, choosing the tilt accuracy and then the stability
tolerance before taking $t$ small. Set $d_j=L_0^j d$, stopping
at the first $k$ with $d_k>R/(10L_0)$. Write $B_j$ for the
concentric cubes of radii $d_j$ and $Z_{B_j}$ for their spin
averages divided by $\sqrt{A_{d_j}}$.

For clarity, at each $j<k$ compare a pin on $B_j$ with the
corresponding finite tilt first in the homogeneous reference at
$\beta'$ through the intact shell $\partial B_{j+1}$.
Here $d_{j+1}\le R/10$ and all the required fixed multiples
of $R$ lie in the heated window. The actual exterior, including
the auxiliary terminal, supplies the same positive reweighting
of the shell law in both cases, by the Markov property. After
normalization this at most doubles the log density bound. Given
the shell, the actual exterior kernel is common to both laws.
For truncating the tilt, $Z_{B_j}$ has bounded mean and
sub-Gaussian tails uniformly given that shell, by the plus-box
estimate and \cite[Corollary~1.3]{DSS} on the interior with
the shell pinned. Thus the proof of \cite[(2.2)]{Goel} applies
to $f=\sigma_{b'}$ in our graph. Iteration gives
\[
 D(f,B)\le C_J\sum_{j<k} L_0^{-Jj}\Cov(f,Z_{B_j})
                      +C L_0^{-Jk} Q .
\]
Twice each covariance divided by $Q$ is the normalized response
averaged on $B_j$, bounded using $w$ with the patch restored.
A site is covered only for a fraction $O(d_j/R)$ of the radii, with
multiplicity $O((d_j/d)^2)$ there. All enlarged cubes lie in $P_i$.
Consequently
\[
 \E_{\rm rad}\sum_B\Cov(f,Z_{B_j})/Q
 \le C (R/d)^2 \frac{\sum_{x\in P_i}w_x}{|P_i|\sqrt{A_{d_j}}}.
\]
Use $\sqrt{A_r/A_{d_j}}\le C$ and
$(R/d)^2 L_0^{-Jk}\le C(R/d)^{2-J}\le C r^{-10}$,
then average over $x$ against
$\pi_i$ and restore the field. This proves \eqref{eq:low-shell}.

\paragraph{Summing along rays.}
Let $F_N(\beta')$ denote the log ratio of the two tilted partition
functions in the finite plus box of radius $N$. If $\rho$ is the
pair of the two free terminals, then $F_N=\log((1+\rho)/(1-\rho))$.
Griffiths and differentiation of the lattice couplings, including
those to the boundary, give
\[
 0\le F_N,\qquad F_N'=\sum_f D_f\ge0,\qquad F_N\le Cnh\sqrt{A_l}.
\]
For the last bound, without the field on a given patch the absolute
mean there is at most $C\sqrt{A_r}$ by a homogeneous surrounding
shell. Restoring the patch costs at most $ChA_l$ in its weighted
mean. Integrate between the two tilts.

From each $x\in P_i$ take a random ray of steps of length $s$,
advancing outwards along a largest displacement coordinate. Choose
two slopes uniformly on $[-1/2,1/2]$, rounding cumulative transverse
displacements in units of $s$ after each advancing step, and perform
the transverse moves separately. The resulting path stays within
$Cs$ of its straight line. Accept directions missing the
$3r$-neighborhoods of all other patches. A patch at distance $D$
excludes angular measure at most $C(R/D)^2$, whose sum by
\eqref{eq:low-sparse} is at most $C C_0 C_1^2/H^2$. The conditional
cost is bounded for our choice of $H$.

For a given site at distance $D$ on the same residue lattice modulo
$s$, each slope is restricted on a visit to an interval of length
$O(s/D)$ when $D\ge s$. Thus the visit probability is at most
$C(1+D/s)^{-2}$. Summing over origins on that residue lattice near
one patch costs at most $C\sum_{j\le C R/s}(1+j)^2(1+j)^{-2}
\le C R/s$. A distant patch contributes at most
$C(R/s)^3(s/D)^2$. Split the distant centers into shells of radii
$2^j Hr/2$ about the given site. By \eqref{eq:low-sparse} the total
expected multiplicity is bounded by
\[
 C\frac{R}{s}+
 C C_0\left(\frac R s\right)^3\sum_{j\ge0}
 (1+2^j)\left(\frac{s}{2^j H r}\right)^2
 \le C(C_0,C_1)\frac r s .
\]

Truncate all rays at a finite number of advancing steps, then choose
$N$ large enough for the comparison cubes. Along every step $x,y$
we have $U_x,U_y\ge m_-$ and intact cubes of radius $2r$.
By \cite[Theorem~1.1]{GoelOrd}, $m_-\ge r^{-D_0}$ for a fixed $D_0$.
Use Lemma~\ref{lem:low-relative-join} with $K=10$ to bound
$m_-^2|V_x/U_x-V_y/U_y|$. Telescope from $w_x/U_x=1-V_x/U_x$
at each origin, average over rays and sum. Since $U_x\le C\sqrt{A_r}$
at the origins, this gives
\[
 \frac1n\sum_i\frac1{|P_i|}\sum_{x\in P_i}w_x
 \le C\frac{\sqrt{A_r}}{m_-^2}
       \frac{r/s}{n r^3}(A_r r^{E+\eta_0}+r^{-7}) F_N'
       + C\sqrt{A_r}\,\mathcal R_N ,
\]
where $\mathcal R_N$ is the mean of $|1-V/U|$ at the far endpoints.
The error term uses the $O(r^3)$ overlap of the local bond sums.
Divide by $m_-$ and average over the inverse temperature interval.
Use the bound on $F_N$ and then send $N$ to infinity. For each fixed
finite test the two infinite-volume laws are bounded local tilts of
the plus state. Hence the far-end means tend to $m_+(\beta')$ by
clustering as the ray lengths tend to infinity. Since $|V|\le U$ by
monotonicity and sign reversal, dominated convergence removes the
endpoint term. Combining with \eqref{eq:low-shell} and $r/s\le
C r^{3\eta_0}$ gives \eqref{eq:low-average}.

Finally if $h\sqrt{A_l}\le t^b$, the three terms in
\eqref{eq:low-average} tend to zero. With $q_0=\nu-\alpha_0$ their
respective exponents are bounded below, up to $o(1)$, by
\[
 b-\Delta(\alpha_0+2\kappa q_0),\quad
 10q_0-\nu\Delta,\quad
 b-a-\alpha_0(3-E+3\Delta)-q_0(4\eta_0+2\kappa).
\]
At some $\beta'$ in the interval the mean response is therefore
$o(m_-)$. By monotonicity of the means in the field, the expectation
of $X$ throughout the field interval is at least $n m_-(1-o(1))$
there. Integration in the field and monotonicity of the log ratio in
$\beta'$ give \eqref{eq:low-field-odds}. The selected $\beta'$ may
depend on the test.
\end{proof}

\subsection*{The exceptional temperatures}
If the condition \eqref{eq:low-M} is not known for all small $t$, then Proposition~\ref{prop:low-conditional} still gives the exponents outside a small set of temperatures. We state this as a theorem, although Theorem~\ref{thm:low-allt} is stronger, because its proof does not need Section~\ref{ssec:low-chessboard}.

\setcounter{theorem}{6}%
\begin{theorem}\label{thm:low-upper}
There is a set $\mathcal X\subset(0,1)$ of finite logarithmic measure, $\int_{\mathcal X}du/u<\infty$, such that as $t\downarrow0$ with $t\notin\mathcal X$,
\[
\xi'(\beta_c+t)=t^{-\nu+o(1)},\qquad \chi'(\beta_c+t)=t^{-\gamma+o(1)} .
\]
If the regularity estimate \eqref{eq:low-M} holds for every fixed $a>0$ and all small $t$, then one may take $\mathcal X=\emptyset$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:low-upper} from Proposition~\ref{prop:low-conditional}]
\emph{Exceptional sets.} Let $f=\log m$, nondecreasing. Let $E_a$ be the set of $u$ violating \eqref{eq:low-M}. For $u\in E_a\cap[t/2,t]$,
$f(u)-f(u-u^{1+a})>\log(3/2)$, while
\[
\int_{t/2}^{t}\bigl[f(u)-f(u-u^{1+a})\bigr]du\le t^{1+a}\bigl[f(t)-f(t/2-t^{1+a})\bigr]\le Ct^{1+a}\log(1/t)
\]
by monotonicity and $m(t)=t^{\nu\Delta+o(1)}$ \cite[Theorem~1.1]{GoelOrd}. Hence $|E_a\cap[t/2,t]|\le Ct^{1+a}\log(1/t)$, and summing over
dyadic $t$ gives $\int_{E_a\cap(0,\tau)}du/u\to0$ as $\tau\to0$.

\emph{Diagonalization.} Choose $b_j\downarrow0$, let $a_j$ be the parameter $a$ of Proposition~\ref{prop:low-conditional} for $b=b_j$, and choose
$t_j\downarrow0$ below the corresponding thresholds with $\int_{E_{a_j}\cap(0,t_j)}du/u\le2^{-j}$. Then $\mathcal X=\bigcup_j(E_{a_j}\cap(0,t_j))$ has finite logarithmic
measure, and for $t\notin\mathcal X$ the bound of Proposition~\ref{prop:low-conditional} holds eventually for every $j$. Inverting $y/(1+\log(2+y))$ costs
a logarithm, so $\xi'\le t^{-\nu-o(1)}$ off $\mathcal X$. The assertion on $\chi'$ follows
from the proof of Lemma~\ref{lem:low-reduction}, which is pointwise in $t$: for $t\notin\mathcal X$ the sum of $T$ outside $Q_R$,
$R=\lceil t^{-\nu-b}\rceil$, is smaller than every power of $t$, and the sum inside is at most $C(R/r)^2r^3A_r$ by Lemma~\ref{lem:low-ir}.
\end{proof}

\setcounter{theorem}{22}%
\begin{remark}[Removing the exceptional set]\label{rem:low-allt}
Only \eqref{eq:low-M} separates Theorem~\ref{thm:low-upper} from the statement for every small $t$; the logarithmic exponent of $m$ alone
allows isolated rapid increases. Section~\ref{ssec:low-chessboard} proves \eqref{eq:low-M} for every small $t$ (Proposition~\ref{prop:low-regular}),
using only the case $k=1$ of Lemma~\ref{lem:low-capacity}, so that $\mathcal X=\emptyset$ (Theorem~\ref{thm:low-allt}).
\end{remark}

\subsection*{The capacity lemma}
We now prove Lemma~\ref{lem:low-capacity}. Let $N=N(\beta,\delta)$ be the first excess scale of \cite[Definition~2.2]{GoelOrd}, as in the proof of Proposition~\ref{prop:tension-upper}.

We choose the free box $\mathbb F$ so that it is admissible in the sense of
\cite[Definition~2.4]{GoelOrd} simultaneously at every possible center in $Q_{|x|+O(r)}$, including the auxiliary
neighborhoods. Thus, at each such origin, $\mathbb F$ contains $Q_{2N}$ and the pair error on $Q_{\lfloor N/3\rfloor}$
is at most $N^{-100}$. This is possible by free exhaustion on a finite set at fixed $t,x$, as allowed in the setup of
\cite[Theorem~A.1]{GoelOrd}. Every translated application of \cite[Appendix~A]{GoelOrd} below, at a center $y$, uses
$Q_{2N}(y)\subseteq\mathbb F$ and the pair accuracy on $Q_{\lfloor N/3\rfloor}(y)$ for this one graph $\mathbb F$, which is not
changed between stacks and is chosen, at fixed $t$ and $x$, over the deterministic set of possible centers before any visited
site is chosen. The side of $\mathbb F$ may depend on $t$ and $x$; the threshold on $t$ below does not depend on $k$ or $x$.

\setcounter{theorem}{10}\setcounter{equation}{7}%
Fix one site $y_i$ in each prescribed cube and put $Y=\{y_1,\dots,y_k\}$. Write
\[
 U_v=v^3A_v,\qquad B_v=v^3A_v^2,\qquad E_v(y)=\{z:2v\le |z-y|\le6v\}.
\]
At each $y_i$ take the same stack of radii $v$, the powers of $2^{18}$ in $[l,r^{1-\kappa}]$.
Write $N_b$ for their number and $n=kN_b$ for the number of bands $(i,v)$. We use the power bounds
\cite[(1.4)]{GoelOrd} with $1<p_-<p_+<3/2$ throughout. By \cite[Remark~2.13]{GoelOrd}, taking the stability
tolerance at most $\delta(\alpha_0/2)$, every fixed multiple of $r=\lfloor t^{-\nu+\alpha_0}\rfloor$ is eventually
below $c_\star N$. In particular the translated pair bounds \cite[(2.3)]{GoelOrd} apply on all the local sets below.
They give row and squared-row sums through distance $v$ at most $CU_v,CB_v$, respectively, by dyadic summation.

\begin{lemma}[Order of choices]\label{lem:low-cap-constants}
All thresholds in the proof can be fixed before taking $t$ small, independently of $k,x$ and the choice of sites.
\end{lemma}

\begin{proof}
We give the choices explicitly. We take one absolute constant $C\ge4$ that is at least as large as the absolute input constants and as the
geometric, single-stack norm and fixed-ratio comparison constants derived below, including the constant in the conditional
density bound for one spin copy. Write $P_\star$ for the exponent in \cite[(A.2)]{GoelOrd} and
$C_{\rm cl}(M),c_1$ for the constant and positive exponent in \cite[(A.5)]{GoelOrd} with energy and loss
bound $M$. These are the only inputs here whose dependence on $M$ matters. Take $P\ge0$ without loss of
generality. With $b_\kappa=\kappa/(36\log2)$, $C_\kappa=3/b_\kappa$, the choices in order are
\begin{align*}
 &B=(2P+11)/b_\kappa,\qquad D_0=B+5,\qquad D_1=D_0+4,\\
 &\theta=1/8,\qquad s=C^{-2},\qquad C_1=1+\log2+3\log C,\\
 &H_{D_1}=3+(D_1+C_1)/s,\qquad H_*=H_{D_1}+48C^2,\qquad M=\max\{C,4H_*/\theta\},\\
 &C_M=\max\{C^4M^{2P_\star},C_{\rm cl}(M)\},\qquad
 \delta_1=C_M^{-1}e^{-4(D_0+2+C_\kappa)/\theta},\\
 &\eta=\tfrac14\bigl((\delta_1/C_M)e^{-2(D_0+2+\log2)/\theta}\bigr)^{1/c_1},
 \qquad a=C^{-1}(\eta/2)^2,\\
 &b_0=(3-2p_+)/4,\qquad
 M_2=s^{-1}\max\{4/b_0,\log(2C)+(B+2+C_1+\log2)/\theta\},\\
 &H_2=2C^4M_2/(1-2^{-(3-2p_+-b_0)}),\qquad
 K=\max\{33,\lceil(32C^4/a)^{1/p_-}\rceil\},\\
 &\epsilon=a/\max\{32C^3(K+20)^3,4C^2H_2\},\qquad c=\epsilon/C .
\end{align*}
Here $a,\eta$ are local to this proof. The estimates below establish the absolute bounds defining $C$ without
using any of these thresholds. Now take $t$ small enough that $l\ge2/\eta$,
$(K+500)r^{1-\kappa}<r/4$ and all the stated bulk conditions hold. In particular, for
$h_v=\lfloor\eta v\rfloor$, \cite[(1.4)]{GoelOrd} gives
$U_v/U_{h_v}\le C(v/h_v)^{3-p_-}\le C(2/\eta)^2$, so $aU_v\le U_{h_v}$.
\end{proof}

\begin{lemma}[Band and site counts]\label{lem:low-cap-count}
For all sufficiently small $t$, uniformly in $k\ge1$,
\[
 N_b\ge b_\kappa\log r,\qquad (Cr^2)^k\le e^{C_\kappa n},
 \qquad \tfrac43 r^{3k}e^{-Bn}\le r^{-Pk}.
\]
\end{lemma}

\begin{proof}
Since $l=\lfloor r^{1-2\kappa}\rfloor$, the interval of logarithms to base $2^{18}$ has length at least
$\kappa\log r/(18\log2)$. Rounding costs at most one radius, proving the first bound. For $r\ge C$,
$k\log(Cr^2)\le3k\log r\le C_\kappa n$. There are at most $r^3$ choices of $y_i$ per cube, and
$\frac43 r^{3k}e^{-Bn}\le r^{(4-Bb_\kappa)k}\le r^{-Pk}$ for $r\ge2$.
\end{proof}

For $J\subseteq\mathbb F$ extend $G_J$ by zero at deleted sites. Write $W_J^{zz'}$ for the law of the marked
component $\mathcal C$ in currents with sources $zz',\varnothing$, multiplied by $G_J(z,z')$,
and $W_J=W_J^{0x}$. Coincident marks designate the component of that site in two vacua. Put
$w_Y(J)=W_J(Y\subseteq\mathcal C)\le1$, with mass zero if a required site is missing.
Write $V_Q$ for uniform probability on $Q$. Use the translated loss of \cite[(5.9), (A.1)--(A.3)]{GoelOrd},
with the Appendix~A choice $\zeta=\min\{1/4,p_--1\}/8$,
\[
 R_{iu}=A_u^{-1}\sum_{b\le u}(b/u)^{3+\zeta}
      \sum_{Q\subseteq E_u(y_i),\,{\rm side}(Q)=b} V_Q V_Q^\top,
 \qquad K_u(i,J)=1+R_{iu}:(G-G_J).
\]
The grid is nested dyadic, the sides $b$ are dyadic and the colon denotes entrywise contraction.
The reference $G$ and all denominators stay fixed on deletion. Set
\[
 I_{iv}=V_{E_{v/64}(y_i)},\qquad O_{iv}=V_{E_{64v}(y_i)},\qquad
 T_{iv}(J)=G_J(I_{iv},O_{iv})/A_v .
\]

\begin{lemma}[Product of local pair bounds]\label{lem:low-cap-product}
For any subset $\mathcal S$ of bands on which $K_{v/64}(i,J)\le M$ and $K_{64v}(i,J)\le M$, one has
\begin{equation}\label{eq:low-product}
 w_Y(J)\le(Cr^2)^k\prod_{(i,v)\in\mathcal S} C_MT_{iv}(J).
\end{equation}
\end{lemma}

\begin{proof}
Take $A=Y$ for even $k$ and $A=Y\cup\{0\}$ for odd $k$. On the visit event all elements of $A$
are in the marked component and $|A|$ is even. At fixed total current the allocation count of
\cite[(2.2)--(2.3), \S2.1.2]{Huang} therefore permits the split $0x\triangle A,A$.
Indeed switching along paths pairing the elements of $A$ bijects the allocations and preserves the total,
hence the visit event. Dropping that event after switching gives
$w_Y(J)\le\langle\sigma_{0x\triangle A}\rangle_J\langle\sigma_A\rangle_J\le\langle\sigma_A\rangle_J$.

Condition outside the disjoint $Q_{r-1}(y_i)$ in $J$. The interiors are independent by nearest-neighbor
interaction, and the possible extra spin at $0$ is exterior. By monotonicity and spin reversal the absolute
conditional mean at $y_i$ is bounded by $m^J_{S_i}(y_i)$, the mean with
$S_i=J\cap\partial Q_r(y_i)$ pinned plus. Pinning the sites successively gives
\[
 w_Y(J)\le\prod_i m^J_{S_i}(y_i),\qquad
 m^J_{S_i}(y_i)\le\sum_{z\in S_i}G_J(y_i,z).
\]
Indeed the initial mean is zero and each increment is
$\Cov(\sigma_{y_i},\sigma_z)/(1+\langle\sigma_z\rangle)\le G_J(y_i,z)$ by
\cite[Corollary~1.3]{DSS} on the finite ferromagnet $J$, with preceding plus pins obtained as limits of
nonnegative fields.

Fix $i,z$ and list the selected radii at $i$ as $v_1<\cdots<v_m$. Abbreviate their tests by $I_d,O_d$
and put $O_0=\delta_{y_i}$. Apply the separator \cite[(A.2)]{GoelOrd} successively at $v_d/64,64v_d$
in this order. Consecutive cut scales have ratio at least $64$, so each incoming test lies in the inner
cube of the next cut, and $z$ lies outside every cube of eight times the cut radius. All cuts are in the
translated bulk and $J$ is a deletion of the reference graph. Thus
\[
 G_J(y_i,z)\le G_J(O_m,z)\prod_{d=1}^m
 C^2M^{2P_\star}
 \frac{G_J(O_{d-1},I_d)}{A_{v_d/64}}
 \frac{G_J(I_d,O_d)}{A_{64v_d}} .
\]
The first quotient is at most $C$ by separation and \cite[(2.3)]{GoelOrd}. The second is at most
$CT_{iv_d}(J)$ by \cite[(1.4)]{GoelOrd}. The terminal pair is at most one, also for an empty stack.
Summing over $|S_i|\le Cr^2$ and multiplying the resulting bounds proves \eqref{eq:low-product}.
\end{proof}

\begin{lemma}[Joint loss tails]\label{lem:low-cap-loss}
Let $H=\sum_i H_i$, where at each center we sum any subcollection of the matrices $R_{iu}$,
$u=v/64,v,64v$. Alternatively, use at most one diagonal matrix ${\rm diag}(\mathbf1_Q)/U_b$ per band,
where $Q$ is a grid cube of side $b\le v$ meeting $E_v(y_i)$. Then
\[
 \int e^{sH:(G-G_{\mathbb F-\mathcal C})}\,dW_{\mathbb F}\le e^{C_1n}.
\]
In particular, with $H_0=\mathbb F-\mathcal C$,
\[
 W_{\mathbb F}\left(\sum_{i,v}\sum_{u\in\{v/64,v,64v\}}K_u(i,H_0)>H_{D_1}n\right)\le e^{-D_1n}.
\]
\end{lemma}

\begin{proof}
We first verify the single-stack bounds used in the proof of \cite[(A.4)]{GoelOrd}.
For a matrix $R$ put $L_R^2={\rm tr}(RGRG)$ and $\lambda_R=\|G^{1/2}RG^{1/2}\|_{\rm op}$.
Each $R_{iu}$ has entry sum at most $C/A_u$ by summing $(b/u)^\zeta$. For its side-$b$ contribution
use the Jensen estimate of \cite[(12.2)]{Huang} with the finite bulk pair,
\[
 (b/u)^6\sum_{Q,Q'}G(V_Q,V_{Q'})^2
 \le u^{-6}\sum_{z,z'\in E_u(y_i)}G(z,z')^2\le CA_u^2 .
\]
The cubes are disjoint at fixed side and the last bound is the squared-row estimate above.
The triangle inequality for the Hilbert--Schmidt norm gives $L_{R_{iu}}=O(1)$.
A diagonal test has entry sum $1/A_b\le C/A_v$ and squared trace cost at most
$Cb^3 B_b/U_b^2=C$. In either family the tests are positive semidefinite, supported at distances
between one and seven times their respective band radii, with successive ratios at least $64$.
For radii $u<u'$ the cross trace is $O(A_{u'}/A_u)$ by the two entry sums and the intervening pair bound.
This is geometrically summable even after taking square roots, by \cite[(1.4)]{GoelOrd}.
Indeed the blocks $R_u^{1/2}GR_{u'}^{1/2}$ have squared Hilbert--Schmidt norms equal to these cross traces,
and the block matrix has the same nonzero spectrum as $G^{1/2}H_iG^{1/2}$. Summing traces and using
the block norm row sums, as in \cite[(12.12)]{Huang}, gives
$L_{H_i}^2\le CN_b$, $\lambda_{H_i}\le C$.

For independent spins $X,X'$ on $\mathbb F$ put $S=(X+X')/\sqrt2$ and
$\Psi_i(S)=H_i:G-S^\top H_iS$. Given $\mathcal C$, two independent spins $U,U'$ on $H_0$,
extended by zero, satisfy $\mathbb E[(U+U')^\top H(U+U')/2\mid\mathcal C]=H:G_{H_0}$.
Conditional Jensen and \cite[(2.9)]{Huang}, applied on the finite zero-field graph with point marks
$0,x$ and the exponential test of the spin sum, give
\[
 \int e^{sH:(G-G_{H_0})}\,dW_{\mathbb F}
 \le\mathbb E\left[\tfrac12(X_0-X'_0)(X_x-X'_x)\prod_i e^{s\Psi_i(S)}\right]
 \le2\mathbb E\prod_i e^{s\Psi_i(S)}.
\]
The endpoint insertion has thus been bounded before any factorization.

Condition both copies outside $\bigcup_i Q_{r-1}(y_i)$. The interiors factor over $i$.
Each test support lies in $Q_{r/4}(y_i)$, of diameter at most $r/2$ and distance at least $3r/4$
from the conditioning set. The last clause of \cite[Theorem~2.5(iv)]{GoelOrd} at scale $r\le c_\star N$
on the original $\beta$-dominated spin graph bounds the density of each conditional marginal by $C$
relative to its unconditional marginal. The two copies cost $C^2$ per center. For the latter marginals
the two-copy exponential estimate in the proof of Lemma~5.2(iv) in \cite[Appendix~C]{GoelOrd}
(the spin estimate preceding the application of Huang (2.9)) gives
$\mathbb E e^{s\Psi_i(S)}\le C e^{Cs^2L_{H_i}^2}$.
It applies to symmetric entrywise nonnegative matrices on a finite zero-field ferromagnet,
and $s\lambda_{H_i}\le C^{-1}$ by the bounds just proved. Consequently the joint moment is at most
\[
 2(C^3)^k e^{C^2s^2 n}
 \le \exp\{(\log2+3\log C/N_b+1)n\}\le e^{C_1n}.
\]
Finally the full loss sum includes $3n$ constant terms. Exponential Markov gives the second assertion
since $s(H_{D_1}-3)-C_1=D_1$.
\end{proof}

Fix a deterministic subset $\mathcal A$ of $q\ge\theta n$ bands and order it as $j=1,\dots,q$,
writing $j=(i,v)$ for its center and radius. Under $\mathbb P_0$ take two independent vacua on
$\mathbb F$ and independent rate-one clocks on each selected $E_v(y_i)$, flagging sites rung by
time $1/U_{h_v}$. At step $j$ expose and erase all remaining union components meeting its flags.
Write $J_j,J'_j$ for the graphs before and after the step, and $J=J'_q$.

\begin{lemma}[Reverse exposure with prescribed visits]\label{lem:low-cap-tilt}
One has
\begin{equation}\label{eq:low-tilt}
 Z=\mathbb E_0w_Y(J)=\int\mathbf1_{\{Y\subseteq\mathcal C\}}
 \exp\Bigl(-\sum_{(i,v)\in\mathcal A}\frac{|\mathcal C\cap E_v(y_i)|}{U_{h_v}}\Bigr)
 \,dW_{\mathbb F}(\mathcal C).
\end{equation}
For $Z>0$ the exposure history under the tilt $d\mathbb P_*/d\mathbb P_0=w_Y(J)/Z$ can be sampled
by first taking $\mathcal C$ from the normalized integral on the right, then fresh vacua and clocks
on $\mathbb F-\mathcal C$, with flags forbidden on $\mathcal C$.
\end{lemma}

\begin{proof}
Fix all flags, with union $\Phi$, and let $R$ be the union of vacuum components meeting $\Phi$.
Write $Z_H^0$ for the vacuum current sum on a graph $H$. For a prescribed $R\supseteq\Phi$ let
$\Phi_R$ denote the weight sum of vacuum pairs on $R$ every union component of which meets $\Phi$.
The vacant cut between $R$ and $J=\mathbb F-R$ gives weight
$\Phi_R(Z_J^0)^2/(Z_{\mathbb F}^0)^2$ for this erased set. Multiplication by $w_Y(J)$ cancels
$(Z_J^0)^2$ and inserts on $J$ a pair with boundaries $0x,\varnothing$ whose marked component contains $Y$.

Glue the two pairs across the vacant cut, matching their current colors. This is a weight-preserving
bijection onto pairs on $\mathbb F$ with boundaries $0x,\varnothing$, $Y\subseteq\mathcal C$ and
$\mathcal C\cap\Phi=\varnothing$. Indeed $R$ is recovered as the union of components meeting $\Phi$,
and the separate steps are recovered by the first flag set meeting each such component.
This is the vacant-cut calculation of \cite[(11.14), (12.3), (12.16)]{Huang}, also used in the
equality of \cite[(A.5)]{GoelOrd}. The visit indicator concerns only the marked component and the
calculation allows any deterministic flag sets. Averaging the independent clocks gives
\eqref{eq:low-tilt}. With $\mathcal C$ exposed first, the cut around it leaves two vacuum sums on its
complement, and the no-flag restriction involves only clocks on $\mathcal C$. The same bijection
with the history retained therefore gives the asserted conditional law.
\end{proof}

\begin{lemma}[Conditional extra loss]\label{lem:low-cap-extra}
If $Z\ge e^{-D_0n}$, then with $\mathbb P_*$-probability at least $7/8$,
\[
 \sum_{j=(i,v)\in\mathcal A}
 \bigl[K_v(i,J_j)+K_{v/64}(i,J)+K_{64v}(i,J)\bigr]\le H_*n .
\]
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:low-cap-tilt} the marked marginal has density at most $e^{D_0n}$ relative to
$W_{\mathbb F}$. Lemma~\ref{lem:low-cap-loss} thus bounds the probability of total loss on
$H_0=\mathbb F-\mathcal C$ exceeding $H_{D_1}n$ by $e^{-4n}$.

Condition on $\mathcal C$. For a central test $u=v$ take $S$ to be the union of all earlier flags
in $H_0$, and for either auxiliary test $u=v/64,64v$ take all flags in $H_0$.
Within a stack each relevant flag radius differs from $u$ by a factor at least $64$.
Across stacks the separation is at least $20r$ up to the cube diameters, and the supports have
radius at most $r/4$. Thus ${\rm dist}(S,E_u(y_i))>u$ in both cases.
Given $S$, let $H'_0$ be $H_0$ after erasing the vacuum components meeting $S$.
In the reverse construction this is the corresponding graph $J_j$ or $J$ with $\mathcal C$ also
deleted. Its loss bounds the actual loss from above by Griffiths' inequality.

For surviving $z,z'\in E_u(y_i)$ the fixed-flag bijection of Lemma~\ref{lem:low-cap-tilt},
now with marks $z,z'$ and no visit restriction, gives
\[
 G_{H_0}(z,z')-\mathbb E_*[G_{H'_0}(z,z')\mid\mathcal C,S]
 =W_{H_0}^{zz'}(\mathcal C'\cap S\ne\varnothing)\le CA_u .
\]
Indeed hitting the entire union $S$ requires leaving $Q_u(z)$. Apply \cite[(2.4)]{GoelOrd}
once on the finite $\beta$-dominated graph $H_0$ with $u\le N/2$, including coincident marks.
Missing rows cost zero. There is no sum over centers or flags. Since $R_{iu}$ has entry sum at most
$C/A_u$, the conditional expected additional loss is at most $C^2$ per test, hence at most
$3C^2q$ in total. Markov bounds the probability of an increase exceeding $48C^2n$ by $1/16$.
Together with $e^{-4n}<1/16$ this proves the claim.
\end{proof}

\begin{lemma}[Chronological clock bound]\label{lem:low-cap-clocks}
Let $F_j=\{K_v(i,J_j)\le M,\ T_{iv}(J'_j)\ge\delta_1\}$ for $j=(i,v)$ and
$p_\eta=C_M\eta^{c_1}/\delta_1$. Then
\[
 \mathbb P_0\left(\sum_{j=1}^q\mathbf1_{F_j}\ge q/2\right)
 \le 2^q p_\eta^{q/2}\le e^{-(D_0+2)n}.
\]
\end{lemma}

\begin{proof}
Let $\mathcal F_j$ contain the flags revealed in steps $1,\dots,j$, the erased components with
their current weights and the vacant cuts revealed in those steps. Take $\mathcal F_0$ trivial.
Conditional on $\mathcal F_{j-1}$, $J_j$ is known and the two remaining currents are independent
vacua on $J_j$. Indeed each exposed cut has zero crossing counts, and summing the unexamined
currents gives precisely the two vacuum partition sums on the remainder. This proves the assertion
inductively. The clocks of band $j$ are independent of $\mathcal F_{j-1}$, since the selected
bands are disjoint and their clocks have not been examined.

In particular $\{K_v(i,J_j)\le M\}$ is $\mathcal F_{j-1}$-measurable. On it apply
\cite[(A.5)]{GoelOrd} with $h=h_v\in[1,v]$. The tests $I_{iv},O_{iv}$ have mass at most one on
the surviving graph, lie in $Q_v(y_i)$ and outside the open $Q_{8v}(y_i)$, respectively, and have
reference energies at most $CA_v\le MA_v$ by the row bound and fixed-ratio comparisons.
The graph is a deletion of the admissible box. In particular all tests remain nonnegative on the
finite ferromagnet, as required for the two-visit inequality \cite[(2.8)]{Huang} used in that clock
estimate. Thus the conditional mean of $T_{iv}(J'_j)$ is at most $C_M\eta^{c_1}$ on the indicated
event. Markov gives $\mathbb P_0(F_j\mid\mathcal F_{j-1})\le p_\eta$.

For $j_1<\cdots<j_d$, the first $d-1$ events are measurable before step $j_d$. Conditioning there
and iterating gives $\mathbb P_0(\bigcap_{m=1}^d F_{j_m})\le p_\eta^d$.
Sum over subsets of size $\lceil q/2\rceil$, using $p_\eta<1$ and at most $2^q$ subsets.
The choice of $\eta$ gives $2^n p_\eta^{\theta n/2}\le e^{-(D_0+2)n}$.
\end{proof}

\begin{lemma}[Volume failures]\label{lem:low-cap-volume}
The $W_{\mathbb F}$-mass of $Y\subseteq\mathcal C$ and at least $\theta n$ bands with
$|\mathcal C\cap E_v(y_i)|<aU_v$ is at most $e^{-(B+2)n}$.
\end{lemma}

\begin{proof}
Suppose $Z\ge e^{-D_0n}$. By the tilt definition,
$\mathbb P_*(w_Y(J)<e^{-(D_0+1)n})\le e^{-n}$. Intersect the complementary event with
Lemma~\ref{lem:low-cap-extra}, obtaining probability at least $7/8-e^{-n}\ge1/2$.
At most $H_*n/M\le q/4$ triples have any loss above $M$.
Among the other triples fewer than $q/4$ can have $T_{iv}(J)<\delta_1$. Otherwise use just these
triples in \eqref{eq:low-product} and Lemma~\ref{lem:low-cap-count} to obtain
\[
 w_Y(J)\le e^{C_\kappa n}(C_M\delta_1)^{q/4}
 \le e^{-(D_0+2)n},
\]
a contradiction. Since $J\subseteq J'_j$, Griffiths gives $T_{iv}(J'_j)\ge T_{iv}(J)$.
Consequently at least $q/2$ of the events $F_j$ occur with tilted probability at least $1/2$.
The tilt density is at most $e^{D_0n}$, so their count has original probability at least
$\frac12e^{-D_0n}$, contradicting Lemma~\ref{lem:low-cap-clocks}.

Thus $Z<e^{-D_0n}$ for every prescribed $\mathcal A$. If all its volume tests fail, the exponential
in \eqref{eq:low-tilt} is at least $e^{-q}$ since $aU_v\le U_{h_v}$.
Taking the union over at most $2^n$ subsets gives mass at most
$2^ne^{-(D_0-1)n}\le e^{-(B+2)n}$.
\end{proof}

\begin{lemma}[Offending cubes and potential]\label{lem:low-cap-potential}
Except on $W_{\mathbb F}$-mass at most $e^{-(B+2)n}$, fewer than $\theta n$ bands fail
\[
 \max_{z\in E_v(y_i)}G(z,\mathbf1_{\mathcal C\cap E_v(y_i)})\le H_2 B_v .
\]
\end{lemma}

\begin{proof}
A band offends if some grid cube $Q$ of side $b=2^{-j}v\ge1$ meeting it satisfies
$|\mathcal C\cap Q|>M_2 2^{jb_0}U_b$. Its diagonal test has deletion loss exactly
$|\mathcal C\cap Q|/U_b$, since $G$ has unit diagonal and deleted rows are zero.
There are at most $C2^{3j}$ choices of $Q$ at depth $j$. For $d$ prescribed offending bands take
one witness cube in each and apply exponential Markov with the diagonal matrices in
Lemma~\ref{lem:low-cap-loss}. Summing over witnesses and bands bounds the mass by
\[
 e^{C_1n}\sum_{d\ge\theta n}\binom nd
 \Bigl(\sum_{j\ge0}C2^{3j}e^{-sM_22^{jb_0}}\Bigr)^d .
\]
Since $2^{jb_0}\ge1+jb_0\log2$ and $sM_2b_0\ge4$, the inner sum is at most
$2Ce^{-sM_2}\le e^{-(B+2+C_1+\log2)/\theta}$. The binomial sum therefore costs at most
$e^{-(B+2)n}$ including the prefactor.

At a non-offending band, fix $z\in E_v(y_i)$ and split $\mathcal C\cap E_v(y_i)$ by the distance to $z$.
For the dyadic shells of distances $(b/2,b]$ about $z$ with $b=2^{-j}v\le v$ (including distance zero at
$b=1$), each shell meets at most $C$ grid cubes of side $b$, each containing at most
$M_22^{jb_0}U_b$ sites of $\mathcal C$, and its pair values are at most $CA_b$ by
\cite[(1.4), (2.3)]{GoelOrd} in the translated bulk. Since $B_b/B_v\le C^2(b/v)^{3-2p_+}$, these
shells contribute at most
\[
 C^2M_2\sum_{b\le v}(v/b)^{b_0}B_b\le \frac{C^4M_2}{1-2^{-(3-2p_+-b_0)}}\,B_v .
\]
The remaining sites, at distances in $(v,12v]$, have pair values at most $CA_v$ and lie in the at most
$C$ grid cubes of side $v$ meeting $E_v(y_i)$, each containing at most $M_2U_v$ sites of $\mathcal C$;
they contribute at most $C^2M_2B_v$. The total is at most $H_2B_v$, uniformly in the viewer $z$,
proving the assertion.
\end{proof}

Call a band passing if both the volume and the potential tests hold. Lemmas~\ref{lem:low-cap-volume}
and~\ref{lem:low-cap-potential} show that, outside visit-restricted mass
$2e^{-(B+2)n}\le e^{-Bn}$, at least $(1-2\theta)n=3n/4$ bands pass.

\begin{lemma}[Transfer to the single current]\label{lem:low-cap-single}
Let $\mathcal E_Y$ be the event that $Y\subseteq D$ and all the prescribed cubes are deficient.
Then
\[
 G(0,x)\,\mathbb P_{\mathbb F}^{0x}(\mathcal E_Y)\le\tfrac43 e^{-Bn}.
\]
\end{lemma}

\begin{proof}
Add an independent vacuum to the single current. Given $D$, the first current off $D$ is a vacuum
on $\mathbb F-D$ by the vacant cut. Write $q(z,T)$ for the probability that the component of $z$
in two vacua on $\mathbb F$ meets $T$. As in item (b) of the paragraph on the capacity of a single source current in \cite[Appendix~B]{GoelOrd}, we have $\Pr(z\in\mathcal C\mid D)\le q(z,D)$. Indeed for $z\notin D$ a visit
requires hitting $D$ in the two vacua on $\mathbb F-D,\mathbb F$. On any prescribed missed
component $R$ of $z$ the internal weights are unchanged upon restoring $D$ in the first vacuum.
Its complementary partition ratio decreases, since
$Z_{\mathbb F-R}^0/Z_{\mathbb F}^0\le Z_{\mathbb F-D-R}^0/Z_{\mathbb F-D}^0$
by Griffiths applied while restoring the bonds incident to $D$. Thus the miss probability decreases.
This is the finite-graph restoration calculation also used in the proof of
\cite[Lemma~14.1]{Huang}. For $z\in D$ the claimed inequality is immediate.

Fix $D$ in $\mathcal E_Y$ and a band, and write $E=E_v(y_i)$, $T=D\cap Q_{Kv}(y_i)$.
The latter cube lies in the prescribed $3r$-neighborhood. Capacity is increasing under inclusion,
and $A_v\le CA_l$ by \cite[(1.4)]{GoelOrd}, so ${\rm cap}(T)<\epsilon/A_v$.
For $z\in E$, hitting $D\setminus T$ forces an exit from $Q_{(K-6)v}(z)$.
The coincident-mark case of \cite[(2.4)]{GoelOrd} applies on $\mathbb F$ since $(K-6)v\le N/2$,
and bounds this probability by $CA_{(K-6)v}\le4C^2K^{-p_-}A_v$.

Let $u=G\mu_T$ be the equilibrium potential, with $\mu_T={\rm cap}(T)\pi_T$ for a minimizing
probability and $\mu_\varnothing=0$. Use \cite[Theorem~A.1(3)]{GoelOrd} with its absolute threshold
$c_0$, viewer set $E$ and range $m=(K+20)v$. Both target and viewers lie in the translated
$Q_{\lfloor N/1000\rfloor}$, $m\le N/1000$ and $T\subseteq Q_m(z)$ for every viewer.
Its first bound, together with $|E|\le Cv^3$ and $B_m\le C^2(K+20)^3B_v$, gives
\begin{align*}
 \mathbb E[|\{z\in\mathcal C\cap E:u(z)<c_0\}|\mid D]
 &\le C^4K^{-p_-}U_v+CB_m\,{\rm cap}(T)\\
 &\le (C^4K^{-p_-}+C^3(K+20)^3\epsilon)U_v\le aU_v/16 .
\end{align*}
For $R=\mathcal C\cap E$, the potential test gives
$G(\mathbf1_R,\mathbf1_R)\le |R|H_2B_v$. The second bound of
\cite[Theorem~A.1(3)]{GoelOrd} applies to every such $R\subseteq E$, hence on a passing band
\[
 |\{z\in R:u(z)\ge c_0\}|
 \le C\sqrt{|R|H_2B_v\epsilon/A_v}
 \le |R|/2 ,
\]
using $B_v=A_vU_v$, $|R|\ge aU_v$ and $4C^2H_2\epsilon\le a$.
Passing therefore requires at least $aU_v/2$ low-potential viewers. Conditional Markov bounds its
probability by $1/8$.

Summing these conditional probabilities gives expected passing count at most $n/8$ on $\mathcal E_Y$.
Another conditional Markov bound gives probability at least $3/4$ that at least half the bands fail.
No independence among bands is required. Since $D\subseteq\mathcal C$, these outcomes retain the
visits to $Y$. Integrating against the single-current law multiplied by $G(0,x)$ and using the
visit-restricted exceptional mass above gives
$\frac34G(0,x)\mathbb P_{\mathbb F}^{0x}(\mathcal E_Y)\le e^{-Bn}$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:low-capacity}]
Every simultaneous visit supplies a choice of one site $y_i\in D$ in each cube. By
Lemma~\ref{lem:low-cap-single} and the site count of Lemma~\ref{lem:low-cap-count}, the required
mass is at most $\frac43r^{3k}e^{-BkN_b}\le r^{-Pk}$. All choices in
Lemma~\ref{lem:low-cap-constants} are uniform in $k$, giving $c=c(P,\kappa)$ as claimed.
\end{proof}

\begin{remark}[The cases $k=1$ and $k>1$]\label{rem:low-capacity-cases}
The case $k=1$, with a union bound over the $O((B/r)^3)$ cubes within distance $B=t^{-O(1)}$ and $P$ large, shows that outside mass $r^{-P+O(1)}$
every visited cube within distance $B$ and at distance at least $3r$ from both source sites is non-deficient (the endpoint exclusion is
necessary: if $x$ is a neighbor of $0$, then the cluster $D=\{0,x\}$ has a marked mass bounded below, and its cube is deficient); this suffices for bounds on $T$ at polynomial distances that are smaller than any power
of $t$. The general case is needed only for the exponential rate at arbitrarily large distances (Lemma~\ref{lem:low-extract}). For $k=1$ the proof uses only the form of the argument with one center. Compare the paragraph on the capacity of a single source current in \cite[Appendix~B]{GoelOrd}, where the sources are placed differently.
\end{remark}

\begin{proof}[Proof of Lemma~\ref{lem:low-extract}]
For bounded $d$ the claim holds with a large constant $C$. We follow a path in $D$ from $0$ only up to its first exit at distance
$|x|_\infty$, and we record the cubes that it visits. They form a path in the grid of cubes. We discard a bounded number
of cubes near the two endpoints before we apply Lemma~\ref{lem:low-capacity}. In this way all candidate tests lie in one deterministic finite region,
even if the full component reaches farther. Measure sets of cubes by their one-dimensional dyadic Hausdorff content, in units of the grid, and fix a small $\delta>0$.

Suppose first that the non-deficient visited cubes have content below $\delta d$. Then we can cover them by disjoint dyadic cubes of total side at most $\delta d$.
In each of these dyadic cubes we replace the part of the grid path between its first entrance and its last exit by a shortest path inside the cube. This inserts
at most $C\delta d$ new vertices in total. Then we erase the loops, and we obtain a self-avoiding grid path of some length $k'\ge cd$. All its vertices except at most $C\delta d$ are
visited deficient cubes. If $\delta$ is small, these are at least half of the vertices, and a greedy choice gives at least $c_1k'$ of them that are mutually
$20r$-separated. The number of self-avoiding grid paths of length $k'$ from the cube of $0$, together with a subset of their vertices, is at most $C^{k'}$, and for each choice
Lemma~\ref{lem:low-capacity} bounds the marked mass by $r^{-c_1Pk'}$. We sum over $k'\ge cd$, and for small $t$ the result is at most $Ce^{-cd}$.

Suppose now that the content is at least $\delta d$. Then max-flow on the dyadic tree (unit capacity at occupied leaves, side length at ancestors) selects at least the content many
leaves with at most the side in any dyadic cube; ordering them depth-first and keeping every $\lceil H\rceil$-th leaf gives at most $1+{\rm side}/H$
in every dyadic subtree, hence \eqref{eq:low-sparse} with absolute $C_0$, and a bounded coloring gives the separation.
\end{proof}

\subsection*{Free slabs}

\setcounter{equation}{11}%
\begin{proof}[Proof of Lemma~\ref{lem:low-slab}]
\emph{Scales.} By \cite[(1.3)]{Goel} there are $1<p_-\le p_+<3/2$ with
\begin{equation}\label{eq:slab-powers}
 c\,(v/u)^{p_-}\le A_u/A_v\le C(v/u)^{p_+}\qquad(1\le u\le v).
\end{equation}
Let $K\ge 3$ be a fixed integer, chosen below. By \cite[Remark~2.13]{GoelOrd} (with $\alpha=\alpha_0$ and $K'=K+6$), for small $t$ the estimates
of \cite[Theorem~2.5]{GoelOrd} apply at $\beta$ with all input radii up to $(K+6)r$, and $c_\star N(\beta,\delta)\ge(K+6)r$.

\emph{The class of laws.} Let $\mathcal L_q$ be the set of laws obtained from $\langle\cdot\rangle_S$, for graphs $S$ as in the statement, by
conditioning on an arbitrary spin assignment on an arbitrary set of sites (\emph{pinned} sites). Each such law is a $\beta$-dominated finite
graph with pins on other sites, so \cite[Theorem~2.5(iv)]{GoelOrd} applies to it. The class is closed under further conditioning.
Let $C_0'$ be the separation constant there.

\emph{Two odds bounds.} Let $\mu\in\mathcal L_q$.
\begin{enumerate}
\item[(O1)] If $y$ is unpinned and $B$ is an unpinned set every site of which is at maximum-norm distance at least $q$ from $y$, then for
every assignment $b$,
\[
 |\mu(\sigma_y\mid\sigma_B=b)-\mu(\sigma_y)|\le C\sqrt{A_q}.
\]
For $q\ge C_0'$ apply the first bound of \cite[Theorem~2.5(iv)]{GoelOrd} with inner set $\{y\}\subset Q_1(y)$, exterior set $B\subset y+O_q$
and $L=q$. The log-density is at most $C\sqrt{A_q/A_1}$, and summing over the two values of $\sigma_y$ gives the claim. For $q<C_0'$ the
claim holds trivially with $C\ge2/\min_{j\le C_0'}\sqrt{A_j}$.
\item[(O2)] Let $u\in\{1,q\}$, $B\subset Q_u(x)$ and $P\subset Q_q(z)$ be disjoint unpinned sets with $|x-z|=Kq$, and $K\ge C_0'$. Then
\[
 \Bigl|\frac{\mu(\sigma_P=p\mid\sigma_B=b)}{\mu(\sigma_P=p)}-1\Bigr|\le C_1K^{-p_-}\sqrt{A_q/A_u}
\]
for all assignments $p,b$, with $C_1$ independent of $K$. Indeed the second bound of \cite[Theorem~2.5(iv)]{GoelOrd} (with $L=Kq\le c_\star N$
and $L\ge C_0'\max(u,q)$) bounds the log-density by $CA_{Kq}/\sqrt{A_uA_q}=C(A_{Kq}/A_q)\sqrt{A_q/A_u}$. By \eqref{eq:slab-powers} this is at
most $CK^{-p_-}\sqrt{A_q/A_u}\le CK^{-p_-}$. For $K$ large it is at most one, and $|e^s-1|\le2|s|$ for $|s|\le1$.
\end{enumerate}

\emph{Influence functions.} For $n\ge0$ and $u\in\{1,q\}$ let $D_n(u)$ be the supremum of $|\mu(\sigma_y\mid\sigma_B=b)-\mu(\sigma_y)|$ over
$\mu\in\mathcal L_q$, points $x$ of the ambient strip $\{1,\dots,h\}\times\Z^2$ (not necessarily sites of $S$, and possibly pinned), unpinned
sets $B\subset Q_u(x)$, assignments $b$ and unpinned sites $y$ with $d_\parallel(x,y)\ge(2+nK)q$.
Then $D_n(u)\le2$. Since $d_\parallel(x,y)\ge2q$ and $B\subset Q_q(x)$ put each site of $B$ at maximum-norm distance at least $q$ from $y$, (O1) gives
\begin{equation}\label{eq:slab-D0}
 D_0(q)\le C\sqrt{A_q}.
\end{equation}

\emph{Separator contraction.} We claim that for $n\ge1$ and $u\in\{1,q\}$,
\begin{equation}\label{eq:slab-contract}
 D_n(u)\le C_2K^{1-p_-}\sqrt{A_q/A_u}\;D_{n-1}(q),
\end{equation}
with $C_2$ independent of $K$. Fix data $\mu,x,B,b,y$ as in the definition of $D_n(u)$. Let $R$ be the set of unpinned sites $w\in S$ whose last two
coordinates $\bar w$ satisfy $|\bar w-\bar x|_\infty=Kq$. A nearest-neighbor step changes $\bar w$ by at most one in maximum norm, and
$|\bar w-\bar x|_\infty\le u<Kq$ on $B$ while $|\bar y-\bar x|_\infty\ge(2+nK)q>Kq$. So every path from $B$ to $y$ in $S$ meets $R$ or a pinned
site. By the Markov property, $\sigma_B$ and $\sigma_y$ are conditionally independent given $\sigma_R$ under $\mu$. The set $R$ lies in the lateral
square ring of half-side $Kq$, which has $8Kq$ lateral positions. Split the ring into its four half-open sides of $2Kq$ positions each, and
each side into $K$ runs of $2q$ consecutive positions. Each run, taken through all $h\le2q+1$ layers, lies in $Q_q(z_i)$ for the point
$z_i$ of the ambient strip whose lateral coordinates are a middle position of the run (so the run is within lateral distance $q$ of it)
and whose height is $\lceil h/2\rceil$. This partitions $R$ into sets
$P_1,\dots,P_m$, $m\le4K$, with $P_i\subset Q_q(z_i)$. The height is the first coordinate, and $h\le2q+1$ gives $|x_1-z_{i,1}|\le q$; so we have $|z_i-x|=Kq$, and
$d_\parallel(z_i,y)\ge d_\parallel(x,y)-Kq\ge(2+(n-1)K)q$.

Let $\mathcal F_i$ be generated by $\sigma_{P_1},\dots,\sigma_{P_i}$ ($\mathcal F_0$ trivial) and $M_i=\mu(\sigma_y\mid\mathcal F_i)$. By conditional
independence, $\mu(\sigma_y\mid\sigma_R,\sigma_B)=M_m$, so
\begin{equation}\label{eq:slab-telescope}
 \mu(\sigma_y\mid\sigma_B=b)-\mu(\sigma_y)=\sum_{i=1}^m\mu\bigl(M_i-M_{i-1}\bigm|\sigma_B=b\bigr).
\end{equation}
Fix a realization of $\mathcal F_{i-1}$ and let $\lambda\in\mathcal L_q$ be the corresponding conditional law. Put
$h_i(p)=\lambda(\sigma_y\mid\sigma_{P_i}=p)-\lambda(\sigma_y)$. Then $\sum_p\lambda(\sigma_{P_i}=p)h_i(p)=0$, and $\|h_i\|_\infty\le D_{n-1}(q)$
by the definition of $D_{n-1}(q)$ applied to $\lambda$, the center $z_i$ and the set $P_i\subset Q_q(z_i)$. The set $B$ is unpinned under
$\lambda$ and disjoint from $P_i$. By the zero mean and (O2) in the law $\lambda$,
\begin{align*}
 \bigl|\lambda\bigl(h_i(\sigma_{P_i})\bigm|\sigma_B=b\bigr)\bigr|
 &=\Bigl|\sum_p\lambda(\sigma_{P_i}=p)\,h_i(p)\Bigl[\frac{\lambda(\sigma_{P_i}=p\mid\sigma_B=b)}{\lambda(\sigma_{P_i}=p)}-1\Bigr]\Bigr|\\
 &\le C_1K^{-p_-}\sqrt{A_q/A_u}\,D_{n-1}(q).
\end{align*}
Average over $\mathcal F_{i-1}$ given $\sigma_B=b$, and sum \eqref{eq:slab-telescope} over $m\le4K$ terms. This proves \eqref{eq:slab-contract}
with $C_2=4C_1$.

\emph{Iteration.} Fix $K\ge\max(3,C_0')$ so large that $\vartheta:=C_2K^{1-p_-}\le1/2$. This is possible because $p_->1$. Then
\eqref{eq:slab-contract} with $u=q$ and \eqref{eq:slab-D0} give $D_n(q)\le C2^{-n}\sqrt{A_q}$ for $n\ge0$. One more step with $u=1$ gives
\begin{equation}\label{eq:slab-Dn1}
 D_n(1)\le C2^{-n}A_q\qquad(n\ge1),
\end{equation}
using $A_1\asymp1$. The factor $A_q$ is the product of the two endpoint gains $\sqrt{A_q}$.

\emph{Proof of \eqref{eq:slab-decay}.} With no pins and zero field, $\langle\sigma_y\rangle_S=0$ and
$\langle\sigma_y\mid\sigma_x=+1\rangle_S=\langle\sigma_x\sigma_y\rangle_S$ by spin reversal. Take $B=\{x\}$ and
$n=\lfloor(d_\parallel(x,y)-2q)/(Kq)\rfloor$. Then \eqref{eq:slab-Dn1} gives \eqref{eq:slab-decay} with $C_0=K+2$ and $c=(\log2)/(2K)$.

\emph{Proof of \eqref{eq:slab-row}.} By Griffiths' inequality and \cite[(2.2)]{GoelOrd}, for $x\ne y$ in $S$ with $|x-y|\le N$,
$\langle\sigma_x\sigma_y\rangle_S\le G_\beta(x-y)\le CA_{|x-y|}$. The sites with $d_\parallel(x,y)<C_0q$ satisfy $|x-y|\le(K+4)q\le N$. By
\eqref{eq:slab-powers} and $p_+<3$ they contribute at most
\[
 C\sum_{1\le j\le(K+4)q}j^2A_j+1\le C_Kq^3A_q .
\]
A lateral shell $\{y\in S:d_\parallel(x,y)=j\}$ has at most $8j(2q+1)$ sites. By \eqref{eq:slab-decay} the remaining sites contribute at most
\[
 CqA_q\sum_{j\ge1}j\,e^{-cj/q}\le Cq^3A_q .
\]
Both bounds are uniform in $x$, $q$, $h$, $\Lambda$ and $t$.
\end{proof}

\setcounter{theorem}{24}%
\begin{remark}\label{rem:low-slab}
(a) The bounds pass to the infinite free slab $\{1,\dots,h\}\times\Z^2$ by free exhaustion. (b) The slab is in its high-temperature phase at
$\beta$. By \eqref{eq:slab-Dn1}, which is uniform over pins, the effect of plus versus minus boundary spins at lateral distance $L$ on a fixed
spin is at most $CqL\,A_q2^{-L/(Kq)+1}\to0$. Change the boundary pins one site at a time. Hence the plus and minus slab states coincide.
(c) Only the conditional-odds input \cite[Theorem~2.5(iv)]{GoelOrd} is used beyond Griffiths' inequality. That input allows arbitrary pins and
free boundaries in any $\beta$-dominated finite graph. This is exactly the uniformity over earlier patches used in \eqref{eq:slab-contract}.
The uniformity over pins concerns the influence bound \eqref{eq:slab-Dn1}. The two-point bounds \eqref{eq:slab-decay} and \eqref{eq:slab-row}
are stated for the unpinned zero-field law.
\end{remark}

In \eqref{eq:slab-contract} a maximizing patch can move away from
the target. Only the upper bound $Kq$ on each transverse displacement
is needed. It guarantees the remaining distance for $D_{n-1}(q)$
at every step. We use \eqref{eq:slab-row} with $h=2q$.

\subsection*{Neighboring block differences and the sign test}

\begin{proof}[Proof of Lemma~\ref{lem:low-dipole}]
Start in zero field on a periodic torus of side $N=4jq$ for
positive integers $j$ large enough for the prescribed bonds. Split the bonds
by axis and starting-coordinate parity into six matchings and
apply H\"older with six factors. Each matching tiles the torus by
rectangles of length $2q$ in the axial direction and $q$ in each
transverse direction. There are $2j$ tiles axially and $4j$ in
each transverse direction. Each tile carries a difference of two
equal-volume averages, so its field sums to zero. Use unit factors
on unused tiles.

We recall the chessboard estimate \cite{FILS78} in this geometry. If there are
$J=N^3/(2q^3)$ tiles, the expectation of a product of positive tile
functions is at most the product, over its tiles, of the $J$-th
roots of their disseminated expectations. To disseminate one function,
copy it to all tiles by successive mirror reflections. The even tile
counts ensure consistent orientations. For completeness, apply
reflection Cauchy--Schwarz in one direction to the products on whole
slices of tiles. Reflection positivity across the bond planes follows
from the expansion
$\exp(\beta \sigma_i\sigma_j)=\cosh\beta(1+\sigma_i\sigma_j\tanh\beta)$
on both seams of the torus. Identify slice functions with templates
on a common slice, reversing the orientation on alternate slices.
Normalize each template by the root of its expectation when copied
by reflection to all slices, with root order the number of slices.
Among sequences from this finite list maximizing the normalized
expectation choose one with longest cyclic constant run. If it is
nonconstant, reflect one half starting at the beginning of that run.
Both reflected halves give maximizers by Cauchy--Schwarz, and the
one containing the start of the run gives a longer run or a constant
sequence. Thus the maximum is one. Repeating the slice inequality
in the remaining two directions gives the stated estimate.

Disseminate each tile separately with its own coefficient $a$
(including the H\"older multiplier). This gives a field of magnitude $|a|/q^3$
constant on transverse planes. Its signs along successive $q$-cells
are $+,-,-,+$ repeated $j$ times, up to a shift. The constant-sign slabs
therefore have width $2q$. For $a\ne0$ vary the coupling $J_0$ on
all bonds where the sign changes, simultaneously. At every
$0\le J_0\le\beta$, reflection at the midpoint plane of any such
bond $uv$ preserves the couplings and reverses the field. Hence the
tilted means at $u,v$ are opposite. In the derivative of the log
ratio between the tilted and untilted partitions, the contribution
of this bond is
\[
  \Cov_h(\sigma_u,\sigma_v)
     +\langle\sigma_u\rangle_h\langle\sigma_v\rangle_h
     -\langle\sigma_u\sigma_v\rangle_0\le0
\]
by \cite[Corollary~1.3]{DSS}. Here the subscript $h$ denotes the
disseminated field. Removing all these bonds thus gives an upper
bound on the ratio.

At fixed $q,a$ the log ratio per tile changes by at most $Cq^3/N$
on removing the transverse periodic seams, by counting the removed
bonds in both partitions. In the resulting free slabs, integrate
the field twice from zero. The first derivative at zero vanishes.
By \cite[Corollary~1.3]{DSS}, Lemma~\ref{lem:low-slab} and
Griffiths comparison, the log ratio is at most
\[
 \frac{a^2}{2q^6}\,N^3 Cq^3 A_q .
\]
Dividing by $J$ and letting $N\to\infty$ gives the upper bound
$C a^2 A_q$ for the limiting upper log cost per tile. Only finitely
many original coefficients are nonzero. Apply the chessboard estimate
and combine the six matchings. Every subsequential torus limit is
the symmetric mixture of the two phases by translation invariance,
spin reversal and \cite[Theorem~1]{Raoufi}. Keeping the plus component costs
a factor of two.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:low-sign-first}]
Let $\lambda=\sum_i\pi_i$. For dyadic $q$ let $\lambda_q$ redistribute
the mass in each $q$-cell uniformly within it. Set
$X_q=\sigma(\lambda_q)$, so $X_1=X$. In passing from $q$ to $2q$,
transport the eight child masses in each parent $P$ to their uniform
allocation. This expresses $X_q-X_{2q}$ as a linear combination of
differences between neighboring $q$-cells. Indeed send one eighth
of the mass in each child to each sibling on a coordinate path
inside $P$. There are at most a constant number of bonds per parent
with coefficients bounded by $C\lambda(P)$.

Let $r_0$ be the largest dyadic integer at most $r$. For $q\le r_0$,
\[
    A_q\sum_{P\text{ of side }2q}\lambda(P)^2\le C n A_l .
\]
Each parent meets only boundedly many patch supports, so we can
sum the squares for the individual measures at bounded cost.
For points in a common parent the pair is at least $c A_q$
by Griffiths and \cite[(1.3)--(1.4)]{Goel}. Sum the corresponding
terms of each energy. Lemma~\ref{lem:low-dipole} thus bounds the
exponential moment of $h(X_q-X_{2q})$ by $2\exp(C h^2 V_q)$ with
$V_q=n A_l$.

For $q>r_0$ set $M=q/r_0$. Realize each difference between adjacent
$q$-cells with coefficient $a$ using bonds of the $r_0$-grid.
There are $M^2$ parallel columns each joining two strings of $M$
subcells. Send $a/M^3$ from every subcell of the first string to
its translate in the second. A bond carries at most $|a|/M^2$
and at most $2M^3$ bonds occur, with total squared cost at most
$2a^2/M$. There are only a bounded number of original differences
per parent and different parents remain disjoint. Thus
Lemma~\ref{lem:low-dipole} at $r_0$ gives the same exponential
bound with
\[
 V_q=\frac{A_{r_0}}M\sum_P\lambda(P)^2
       \le C n A_l\min(1,n/M).
\]
Indeed each parent has mass at most $C\min(n,M)$ by the counting
hypothesis, their total mass is $n$, and $A_{r_0}\le C A_l$.

On a finite initial set of scales $\mathcal I$ apply H\"older with
weights $\theta_q=\sqrt{V_q}/\sum_{s\in\mathcal I}\sqrt{V_s}$,
using the moment bound at $h/\theta_q$ in the $q$-th factor.
This pays the prefactor two only once and costs
$C h^2\sum_{q\in\mathcal I}V_q/\theta_q
 = C h^2(\sum_{q\in\mathcal I}\sqrt{V_q})^2$ in the exponent.
The sum of square roots is at most $C\sqrt{n A_l}J_n$, by the
geometric tail for $M>n$. At fixed $t$ and for a fixed finite test,
$X_q\to nm$ in second mean, since every translated $q$-cell average
has variance at most $\chi'/q^3$. Pass to the limit in the telescoping
sum using boundedness. This proves \eqref{eq:low-centered}, and
optimization for negative $h$ gives \eqref{eq:low-weak-sign}.
\end{proof}

\subsection*{Decay at a polynomial distance}

\begin{proof}[Proof of Lemma~\ref{lem:low-poly}]
Here $\alpha_0,\kappa>0$ can be chosen anew and sufficiently small
in terms of $\epsilon$. Put $l=\lfloor r^{1-2\kappa}\rfloor$ and
$d=|x|/r$. Use the single source current in the free box of
Lemma~\ref{lem:low-capacity}. Work at fixed $t,x$ with translated
admissibility at all centers in $Q_{|x|+O(r)}$.
By the case $k=1$ of Lemma~\ref{lem:low-capacity} and a union bound, the marked mass
with any visited deficient cube among the $O((1+d)^3)$ candidates
in this region away from the endpoints is at most
$C(1+d)^3r^{-P}$. Choose $P$ large in terms of $M,\theta,\nu-\alpha_0$
so this is $o(t^M)$.

Follow a path in the single-current component only up to its first
visit to distance $|x|$. In a signed coordinate attaining that
distance, choose one visited cube at each level spaced $10r$ apart
between $|x|/4$ and $3|x|/4$. Discard all selected cubes at
distance less than $3r$ from either $0$ or $x$. This removes
only $O(1)$ cubes by the level spacing, regardless of which
coordinate attains the first hit. Thus $n\asymp d$ and the centers
satisfy the counting condition of Proposition~\ref{prop:low-sign-first}.
Off the exceptional marked mass, the part of the component in
the $3r$-neighborhood of each chosen cube admits a probability
of spin energy at most $C A_l$. The same bound holds in the
homogeneous infinite graph by admissibility, with enlarged constant.

We use these tests in \eqref{eq:low-prediction}, where the clusters with a deficient cube are the exceptional ones.
By \eqref{eq:low-weak-sign} we obtain
\[
 T(x)\le o(t^M)+C\exp\left\{
       -\frac{c\,d\,m(t)^2}{A_l(1+\log r+\log(2+d))^2}\right\}.
\]
In the stated range $d\ge t^{-\epsilon-\alpha_0}$, the logarithms
are $O_\theta(\log(1/t))$, and by \cite[Theorem~1.1]{GoelOrd}
\[
    m(t)^2/A_l=t^{p[\alpha_0+2\kappa(\nu-\alpha_0)]+o(1)} .
\]
Choose $p[\alpha_0+2\kappa(\nu-\alpha_0)]<\epsilon+\alpha_0$.
This proves the claim. No exponential rate at infinite distance
is inferred from this estimate.
\end{proof}

\subsection*{The covariance bound in the proof of Proposition~\ref{prop:low-regular}}

\begin{proof}[Proof of the bound for $\Cov(\sigma_0,B_f)$]
We keep the notation of the proof of Proposition~\ref{prop:low-regular}, where $f$ is a bond at distance $j$ from zero and $v=\min(j,r)$.
For bounded $v$ enlarge the constant. Otherwise surround zero
and the bond by disjoint shells of radii a fixed small fraction
of $v$. Center the bond in the current law. The covariance is the
expectation of the product of the two shell predictions by conditional
independence. The spin prediction is bounded by $C\sqrt{A_v}$
in supremum norm by comparison with constant pins and
\cite[Theorem~2.5(i)]{GoelOrd}. The centered bond prediction has
second norm at most $C v^{-E+\epsilon_0}$ by
\cite[Proposition~2.7]{GoelOrd} applied to
\cite[Corollary~3.3]{Goel}. Indeed every coupling lies between
$\beta_c$ and $\beta_c+t$, and the requisite stability through
fixed multiples of $r$ follows from \cite[Proposition~2.10]{GoelOrd}
with $\alpha_0/2$. The conditional prediction is the same local
function in the heated free and plus laws. Its square and the
uncentered bond are even, so their expectations agree by applying
the same even reweighting to the two homogeneous laws and using
\cite[Theorem~1]{Raoufi}.
\end{proof}

\section{Longer proofs for Section~\ref{sec:tension}}\label{app:tension}
\numberedas{4}

\subsection*{The definition of the surface tension}
We compare our definition with the one in \cite[(8.5)--(8.6)]{AizIII}, which uses the boxes $(-L,L]^2\times(-K,K]$. These are split at half their height and have the boundary spins on an additional outer layer. So they differ from ours only in the side $2L+1$ of the horizontal section and by a vertical shift of one layer. For a common horizontal section, the argument of Lemma~\ref{lem:tension-height} shows that the quantity $F$ of \cite{AizIII} lies between ours at heights $K+1$ and $K$, and by Lemma~\ref{lem:tension-exists} the side of the section does not matter. So both definitions give the same $\tau$.

\begin{proof}[Proof of Lemma~\ref{lem:tension-height}]
In $\mathcal F_{L,K+1}$ add infinite couplings tying every site of the layer $x_3=K$ to $g_+$ and every site of the layer $x_3=-K$ to $g_-$;
this can only increase $\rho$. The pinned graph is $\mathcal F_{L,K}$ together with bonds whose two ends are tied to the same ghost
(between the new pinned layers and the old caps, inside the new pinned layers, and between them and lateral boundary sites of the same sign).
Each such bond contributes the same factor $e^{\beta}$ to both sectors $\sigma_{g_+}\sigma_{g_-}=\pm1$, so the pinned ghost correlation equals
$\rho_{L,K}$. The second assertion follows since the $K$-limit exists.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:tension-exists}]
The proof of Lemma~\ref{lem:tension-height} applies verbatim to these sections, so $F_K(a,b)\ge0$ is nonincreasing in $K$ and $f$ exists.
In the ghost graph of the section $\{0,\dots,a+a'\}\times\{0,\dots,b\}$ tie every site of the wall $\{x_1=a\}$ with $x_3>0$ to $g_+$ and every
site with $x_3\le0$ to $g_-$; this can only increase $F$ (Section~\ref{ssec:tension-ghosts}). Given $\sigma_{g_+}\sigma_{g_-}$, the pinned graph
consists of the ghost graphs of the sections of widths $a$ and $a'$, which share only $g_\pm$, together with bonds both of whose ends are
tied to ghosts. Such a bond tied to one ghost at both ends contributes the same factor to both sectors $\sigma_{g_+}\sigma_{g_-}=\pm1$. The
only other ones are the at most $b$ bonds of the wall joining the layers $x_3=0$ and $x_3=1$, and each of them adds $2\beta$ to $F$. Hence
\[
F_K(a+a',b)\le F_K(a,b)+F_K(a',b)+2\beta b,
\]
and likewise in the second coordinate. Thus $h(a,b)=f(a,b)+2\beta(a+b)$ is finite, nonnegative and subadditive in each coordinate separately,
so $h(a,b)/(ab)$ converges to $\inf_{a',b'}h(a',b')/(a'b')$ as $a,b\to\infty$ jointly (Fekete's lemma in two variables). Since
$2\beta(a+b)/(ab)\to0$, the same holds for $f(a,b)/(ab)$, and $\tau=\lim_Lf(2L,2L)/(2L)^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:tension-upper}]
Fix $\beta=\beta_c+t$. By Lemma~\ref{lem:tension-height} it suffices to show $F_{L,r}\le C(1+L/r)^2+8\beta(2L+1)(2r+1)$ for all $L\ge r$.

\emph{Lateral bonds.} Delete from $\Lambda_{L,r}$ every bond joining a lateral boundary site ($|x_1|=L$ or $|x_2|=L$) to a site of
$\Lambda\setminus\partial\Lambda$; there are at most $4(2L+1)(2r+1)$ of them. Deleting a bond changes each of $\log Z^+$, $\log Z^\pm$ by at most
$\beta$. After deletion the lateral boundary spins carry no bonds, so
$F_{L,r}\le F^{\rm f}+8\beta(2L+1)(2r+1)$, where $F^{\rm f}=\log Z^{++}-\log Z^{+-}$ is computed on the slab
$S=\{-L+1,\dots,L-1\}^2\times\{-r,\dots,r\}$ with free lateral faces and with the top layer $T=\{x_3=r\}$ fixed to $+$ and the bottom layer
$B=\{x_3=-r\}$ fixed to $+$ resp.\ $-$ (intra-layer bonds of $T$ and $B$ omitted).

\emph{Chain rule.} Let $\mu$ be the zero-field Ising measure on $S$ with all sites free and the same bonds. Then $Z^{+\epsilon}=Z_\mu\,\mu(\sigma_T\equiv+,\sigma_B\equiv\epsilon)$,
and $\mu(\sigma_B\equiv+)=\mu(\sigma_B\equiv-)$ by spin flip, so $F^{\rm f}=\log\mu(\sigma_T\equiv+\mid b_+)-\log\mu(\sigma_T\equiv+\mid b_-)$ with
$b_\pm=\{\sigma_B\equiv\pm\}$. Partition $T$ into $m\le C(1+L/r)^2$ patches $P_1,\dots,P_m$ of diameter at most $r$. Let $\mu_k$ be $\mu$
conditioned on $\sigma_{P_j}\equiv+$ for $j<k$, and $A_k=\{\sigma_{P_k}\equiv+\}$. Then
\[
F^{\rm f}=\sum_{k=1}^m\Bigl(\log\frac{\mu_k(A_k\mid b_+)}{\mu_k(A_k)}-\log\frac{\mu_k(A_k\mid b_-)}{\mu_k(A_k)}\Bigr).
\]
Each $\mu_k$ is the Ising measure on a finite part of the lattice with coupling $\beta$, with some bonds removed and with pins on $P_1\cup\dots\cup P_{k-1}$. The last clause of
\cite[Theorem~2.5(iv)]{GoelOrd} says the following about such measures. If one set has diameter at most of order $\ell$ and distance at least of order $\ell$ from a second set, then
fixing the spins of the second set changes the probability of each spin assignment on the first set by at most a constant factor. This holds for $\ell\le c_\star N(\beta,\delta)$, where $c_\star$ is the constant of that theorem, $\delta$ is a small tolerance, and
$N(\beta,\delta)$ is the first distance at which the pair correlations exceed the critical ones by more than about the fraction $\delta$. We apply it to the sets $P_k$ and $B$ and the scale $\ell=2r$: $P_k$ has diameter at most $r$ and distance
$2r$ from $B$, and
$2r\le c_\star N(\beta_c+t,\delta)$ for small $t$, since $N(\beta_c+t,\delta)\ge t^{-\nu+a/2}$ by \cite[Proposition~2.10, Remark~2.13]{GoelOrd}.
So $|\log(\mu_k(A_k\mid b_\pm)/\mu_k(A_k))|$ is bounded by a constant $C$ that does not depend on the pins, on the size of $B$, or on $L$.
Each summand is at most $2C$, so $F^{\rm f}\le2Cm$.

\emph{Conclusion.} Dividing by $(2L)^2$ and letting $L\to\infty$ gives $\tau(\beta_c+t)\le C'r^{-2}$, and $r\ge t^{-\nu+a}/2$.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:tension-hilbert}]
By \cite[Corollary~1.3, (1.4)]{DSS}, for every real field direction $\zeta$ the function $u\mapsto\Cov_{u\zeta}(\sigma_{g_+},\sigma_{g_-})$ is maximized at
$u=0$; differentiating twice at $0$ shows that $H_{ij}=-\mathrm{cum}(\sigma_i,\sigma_j,\sigma_{g_+},\sigma_{g_-})$ is positive semidefinite. Put
$q_i=G(i,g_+)/m_i$; expanding the cumulant gives, for $\zeta=e_i/m_i-e_j/m_j$,
$V_{ij}/(m_im_j)=\frac12\zeta^{\top}H\zeta+(q_i-q_j)^2$, a squared Hilbert distance. A coordinate path of length at most $6r$ inside
$Q_r(x)$ and Cauchy--Schwarz give \eqref{eq:tension-sumbound}. Since $2\Delta=p<3/2$ \cite[Theorem~1.1]{Goel}, $\Delta<3/4<2-2\alpha_0/\nu$, so $\nu\Delta<2(\nu-\alpha_0)$ and
$M(\beta)\ge r^{-2}$ for small $t$.
\end{proof}

\setcounter{equation}{3}%
\begin{proof}[Proof of Proposition~\ref{prop:tension-lower}]
\emph{From pairs to bonds.} Fix $L,K$ and $\beta$ in this interval. Call a site $x$ \emph{retained} if its column $(x_1,x_2)$ has distance at
least $w$ from the lateral faces and $-K+w\le x_3\le K-w-s$. Multiply \eqref{eq:tension-star} by $2/(1-\rho^2)$ and sum over retained $x$.
Every bond lies in at most $(2r+1)^3$ cubes $Q_r(x)$, every $e_1$-bond is counted once, and all $D_e\ge0$, so by \eqref{eq:tension-F}
\[
\sum_{x\ \rm retained}D_{x,x+se_3}\le\bigl(CA_rr^{E+{\eta_0}}+Cr^{-7}\bigr)F'_{L,K}\le2CA_rr^{E+{\eta_0}}F'_{L,K},
\]
using $A_rr^{E+{\eta_0}}=r^{E-p+{\eta_0}+o(1)}\ge1$ (as $p<E$).

\emph{Telescoping along columns.} By Lemma~\ref{lem:tension-masses} and $m_i\ge M(\beta)$,
$D_{x,x+se_3}\ge M(\beta)^2|g_{x+se_3}-g_x|$. Fix a retained column and a residue class $j$ mod $s$; let $z_j^-$ be the least and $z_j^+$ the
largest retained height $\equiv j$. Telescoping over the retained heights $\equiv j$ gives at least $M(\beta)^2|g(z_j^++s)-g(z_j^-)|$, where
$z_j^-\in[-K+w,-K+w+s)$ and $z_j^++s\in(K-w-s,K-w]$ (the endpoints depend on $j$ and need not be negatives of each other; each class is
telescoped between its own endpoints).

\emph{Height limit at fixed $L,t,\beta$.} At fixed width we describe the layers of the box by a transfer matrix, which is a finite matrix with strictly positive entries as long as the lateral boundary spins do not change.
In the upper half of the box the lateral and top boundary spins are plus for both boundary conditions, and the two conditions differ only below the seam at height zero. By the Perron--Frobenius theorem,
the influence of everything beyond the seam on the layers within a fixed distance of the top cap tends to zero as $K\to\infty$. So near the top cap the split and the plus laws agree asymptotically.
In the lower half the boundary spins of the split condition are minus, and in the same way the split law agrees near the bottom cap with the plus law after global spin reversal. As
$m_i\ge M(\beta)>0$, $g(z_j^++s)\to1$ and $g(z_j^-)\to-1$, for each of the finitely many endpoint sites. Hence each retained column contributes
at least $2sM(\beta)^2$ in the limit, and, since the number of retained columns is $(2L-2w+O(1))_+^2$,
\begin{equation}\label{eq:tension-pointwise}
\liminf_{L\to\infty}\liminf_{K\to\infty}\frac{F'_{L,K}(\beta)}{(2L)^2}\ \ge\ c\,\frac{s\,M(\beta)^2}{A_rr^{E+{\eta_0}}}\qquad(\beta\in[\beta_c+t/2,\beta_c+t]).
\end{equation}

\emph{Integration.} $F_{L,K}$ is $C^1$ in $\beta$, $F_{L,K}\ge0$ and $F'_{L,K}\ge0$, so
$F_{L,K}(\beta_c+t)\ge\int_{\beta_c+t/2}^{\beta_c+t}F'_{L,K}(b)\,db$. Divide by $(2L)^2$, apply Fatou's lemma in $K$ and then in $L$, and use
\eqref{eq:tension-pointwise} pointwise in $b$ together with $M(b)\ge M(\beta_c+t/2)$:
\[
\tau(\beta_c+t)\ \ge\ c\,t\,\frac{s\,M(\beta_c+t/2)^2}{A_rr^{E+{\eta_0}}} .
\]
\emph{Exponent.} With $A_r=r^{-p+o(1)}$, $s=r^{1-3{\eta_0}+o(1)}$, $M(\beta_c+t/2)^2=t^{\nu p+o(1)}$ and $r=t^{-\nu+\alpha_0+o(1)}$, the right side is
$t^{\theta+o(1)}$ with $\theta=1+\nu p-(\nu-\alpha_0)(1+p-E-4{\eta_0})$. As $\alpha_0,{\eta_0}\downarrow0$, $\theta\to1+\nu(E-1)=2/(3-E)=2\nu$.
\end{proof}

\setcounter{subsection}{4}\setcounter{equation}{4}%
\subsection{Proof of Proposition~\ref{prop:tension-local}}\label{ssec:tension-local}
Translate $x$ to the origin and write $y=se_3$ and $P=P_0$. Since $w=2r+1$, every site strictly inside $Q_{2r}$ is a site of
$\Lambda\setminus\partial\Lambda$ carrying its six bonds of coupling $\beta$. If $P=0$, Lemma~\ref{lem:tension-hilbert} gives $V_{0y}=0$; assume
$P>0$. As in the proof of Lemma~\ref{lem:tension-masses}, \cite[(1.8)]{Goel} gives
\[
V_{0y}=O_++O_-,\qquad O_\pm=M_{\mathcal F}(0,g_\pm;y,g_\mp),\qquad V_{0e_1}\ge M_{\mathcal F}(0,g_\pm;e_1,g_\mp),
\]
all masses being nonnegative.

\emph{Inner mass.} By \cite[Proposition~2.10, Remark~2.13]{GoelOrd}, $100r\le c_\star N$ uniformly on this interval for small $t$. By
\cite[(2.5) and Corollary~2.8]{GoelOrd}, for the fixed ${\eta_0}$ there are sites $c,d'$ at distances comparable to $r$ from the origin, so
$r/C_0\le|c|,|d'|\le C_0r$ for a fixed $C_0$, which we take at least $11$, and there is a large free cube $\mathcal F_0$ at
coupling $\beta$ that contains $Q_{(2C_0+4)r}$ and satisfies, after we exchange $c$ and $d'$ if necessary,
\begin{equation}\label{eq:tension-inner}
I=M_{\mathcal F_0}(0,c;e_1,d')\ge c_{\eta_0} A_rr^{-E-{\eta_0}}.
\end{equation}
Since $p+E+{\eta_0}<5<C_0$, this gives $I\ge r^{-C_0}$ for small $t$.

\emph{Joining.} Apply Proposition~\ref{prop:relative-joining} with the present $\alpha_0$ and $\eta_0$, with $\beta'=\beta$, the graph $\mathcal F$, terminals
$(a,b)=(g_\pm,g_\mp)$, and the single label $(g_\pm,g_\mp,y)$, $|y|=s\le200s$. Its hypotheses hold: the cube $Q_{2r}$ is homogeneous as
above; the two ghosts are distinct vertices outside it, and all four sign assignments to them have positive probability; for $i\in Q_r$,
$U_i=\langle\sigma_i\mid\sigma_{g_+}=\sigma_{g_-}=+1\rangle_{\mathcal F}=m_i\ge M(\beta)\ge r^{-2}$ (proof of Lemma~\ref{lem:tension-hilbert}), so
$D_0=2$; its $P$, the sum of $\Cov_{\mathcal F}(\sigma_i\sigma_j,\sigma_{g_+}\sigma_{g_-})$ over the unoriented nearest-neighbor bonds
$\{i,j\}\subset Q_r$, is precisely $P_0$; and $I\ge r^{-C_0}$ by \eqref{eq:tension-inner}. If
$O_\pm\ge r^{-11}P$, the proposition gives $M_{\mathcal F}(0,g_\pm;e_1,g_\mp)\ge c_*IO_\pm/A_r^2$, hence, by \eqref{eq:tension-inner},
\[
O_\pm\le\frac{A_r^2}{c_*I}\,V_{0e_1}\le C A_rr^{E+{\eta_0}}\,V_{0e_1}.
\]
The orientations with $O_\pm<r^{-11}P$ contribute less than $2r^{-11}P\le r^{-10}P$. Summing the two orientations proves
\eqref{eq:tension-star}, with $C$ uniform in $L,K$, in $\beta$ in this interval and in the exterior. \qed

\setcounter{theorem}{9}%
\begin{remark}[The error term]\label{rem:tension-scope}
In \eqref{eq:tension-star} we need an error that is relative to $P_x$. An absolute error for each site, summed over the $O(L^2K)$ starting points $x$, would grow with the height $K$, and in the definition of $\tau$ we let $K\to\infty$ first, for fixed $L$. The relative error is absorbed into $F'_{L,K}$. The argument along the columns does not depend on where $g$ changes its sign. The proof uses no quantitative coarse-graining and no information on $\xi'$. From the ordered side it uses only the exponent of the magnetization and the local estimates of \cite{GoelOrd}.
\end{remark}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\end{document}